\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Symmetric depth-two threshold circuits for the parity of the number of isolated vertices},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newlist{steps}{enumerate}{6}
\setlist[steps]{leftmargin=2.2em, itemsep=0.3em}
\setlist[steps,1]{label=\arabic*., ref=\arabic*}
\setlist[steps,2]{label=\arabic{stepsi}.\arabic*., ref=\arabic{stepsi}.\arabic*}
\setlist[steps,3]{label=\arabic{stepsi}.\arabic{stepsii}.\arabic*., ref=\arabic{stepsi}.\arabic{stepsii}.\arabic*}
\setlist[steps,4]{label=\arabic{stepsi}.\arabic{stepsii}.\arabic{stepsiii}.\arabic*., ref=\arabic{stepsi}.\arabic{stepsii}.\arabic{stepsiii}.\arabic*}
\setlist[steps,5]{label=$\langle 5\rangle$\arabic*., ref=$\langle 5\rangle$\arabic*}
\setlist[steps,6]{label=$\langle 6\rangle$\arabic*., ref=$\langle 6\rangle$\arabic*}
\newcommand{\assume}{\par\noindent\textsc{Assume:}\ }
\newcommand{\prove}{\par\noindent\textsc{Prove:}\ }
\newcommand{\pf}{\par}
\newcommand{\qedstep}{\item[]\def\pf{}}
\newcommand{\casestep}{\textsc{Case:}\ }

\newcommand{\R}{\mathbb{R}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\Alt}{\mathrm{Alt}}
\newcommand{\Stab}{\mathrm{Stab}}
\newcommand{\Orb}{\mathrm{Orb}}
\newcommand{\prof}{\mathrm{prof}}
\newcommand{\pISO}{\oplus\mathrm{ISO}}
\newcommand{\ssym}{s_{\mathrm{sym}}}
\newcommand{\cstar}{c^{*}}

\title{Symmetric depth-two threshold circuits for the parity\\ of the number of isolated vertices}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
A symmetric depth-two threshold circuit on $n$-vertex graphs is a threshold of threshold gates over the edge
variables whose wiring is preserved by every relabeling of the vertices; its bottom gates are the threshold gates that read the edge variables. We bound the number of bottom gates such a
circuit needs to compute the parity of the number of isolated vertices, for which the known bounds are
$\binom n{\lfloor n/2\rfloor}$ and $2^n-n-\binom n2-1$ when $n\ge10$. We show that this number has order $2^n$: for
every $n\ge40$ it is at least an explicit expression in binomial coefficients that is at least $0.7\cdot2^{n-1}$ for
$n\le2000$ and is $(1-o(1))2^{n-1}$, so its ratio to $\binom n{\lfloor n/2\rfloor}$ grows like $\sqrt n$. For
smaller $n$ we prove, for every $n\ge10$, lower bounds whose ratio to $\binom n{\lfloor n/2\rfloor}$ tends to $3$ and, for odd
$n=2k+1$ from $11$ to $151$, the bound $2\binom nk+\binom n{k-1}$.
We also show that, for every $n\ge10$, $2^n-\binom n3-\binom n2-n+2$ bottom gates suffice. For $n=5,6,7,8$ the exact sizes are $15$, $31$, $65$ and $163$; for $n=9$ the size is $381$ or $382$.
\end{abstract}

\section{Introduction}\label{sec:intro}

A graph on the vertex set $V=[n]$ is given by its $\binom n2$ edge indicators $x_G\in\{0,1\}^{E_n}$, where $E_n$
is the set of unordered pairs of $V$. The function studied here is the parity of the number of vertices that
have no edge. Let $I(G)$ be the number of isolated vertices of $G$ and
\[
\pISO_n(G)=[\,I(G)\text{ is odd}\,],
\]
where $[A]$ is $1$ if the statement $A$ holds and $0$ otherwise. A depth-two threshold circuit
($\mathrm{THR}\circ\mathrm{THR}$, a threshold gate applied to threshold gates) has bottom gates $g_j(x)=[\langle a_j,x\rangle\ge\theta_j]$ with
$a_j\in\R^{E_n}$, $\theta_j\in\R$, and outputs $[\sum_jw_jg_j(x)\ge\theta^*]$; all weights and thresholds are
arbitrary reals. So the circuit is a layer of threshold gates reading the edge variables (the \emph{bottom gates})
and one threshold gate of their outputs (the \emph{top gate}), whose coefficients $w_j$ are the \emph{top weights}; the vectors $a_j$ are the \emph{bottom vectors}. It is
\emph{symmetric} if every permutation $\pi\in S_n$ of the vertices, acting on $E_n$,
permutes the bottom gates together with their thresholds and top weights. This is the syntactic notion of
symmetric circuit of Anderson and Dawar~\cite[Definitions~6--7]{AD17}, with weights carried on the
wires~\cite[Definition~3.2]{P1}. Anderson and Dawar showed that P-uniform families of polynomial-size symmetric
circuits with Boolean and majority gates decide exactly the graph properties definable in fixed-point logic with
counting~\cite[Theorem~1]{AD17}; this note measures what symmetry costs at depth two for one explicit function. Let $\ssym(f)$ be the least number of bottom gates of a symmetric circuit
that computes $f$ on every graph. Throughout, except in Section~\ref{sec:order} and Appendix~\ref{app:order}, $k=\lfloor n/2\rfloor$.

The companion preprint~\cite{P1} proves that $\cstar(\pISO_n)=\lfloor n/2\rfloor$ for every $n\ge5$, where
$\cstar$ is the least size of the vertex sets that the bottom gates of a symmetric circuit must be allowed to
depend on (in the sense of supports, Section~\ref{sec:supports})~\cite[Theorem~5.2]{P1}, and deduces
\begin{equation}\label{eq:P1}
\binom{n}{\lfloor n/2\rfloor}\;\le\;\ssym(\pISO_n)\;\le\;2^n-n-\binom n2-1\qquad\text{for every }n\ge10
\end{equation}
\cite[Theorem~7.4 and Proposition~8.2]{P1}. The two sides differ by a factor of order $\sqrt n$. This note
narrows the interval from both sides, shows that the order of growth is $2^n$, so that the lower side was the loose one
(Theorem~\ref{thm:order}), and determines the size for $5\le n\le8$.

\begin{theorem}[lower bound for every $n\ge10$]\label{thm:main}
For every even $n=2k\ge10$, every symmetric $\mathrm{THR}\circ\mathrm{THR}$ circuit that computes $\pISO_n$
on every $n$-vertex graph has at least
\[
\binom nk+\binom n{k-1}+\binom n{k-3}
\]
bottom gates. For every odd $n=2k+1\ge11$ it has at least $\binom nk+\binom n{k-2}+\binom n{k-4}$ bottom gates.
In both cases the bound divided by $\binom n{\lfloor n/2\rfloor}$ tends to $3$ as $n\to\infty$.
\end{theorem}

\paragraph{Scope.} Theorem~\ref{thm:main} holds for every $n\ge10$, with no condition on the weights, for
circuits that are symmetric under all of $S_n$ and have a threshold gate on top. It is a lower bound on the
number of bottom gates: at $n=10,11,12$ it gives $507$, $638$ and $1{,}936$, and the ratio to
$\binom n{\lfloor n/2\rfloor}$ is $2.012$ at $n=10$, $1.381$ at $n=11$, $2.817$ at $n=100$ (rounded to the nearest thousandth) and below $3$ for
every $n$. On its own it does not give a bound of the form $c\cdot2^n$ for any constant $c>0$; Theorem~\ref{thm:order}
does, for $n\ge40$. It says nothing about circuits without symmetry.

\begin{theorem}[odd $n$ from $11$ to $151$]\label{thm:2mid}
For every odd $n=2k+1$ with $11\le n\le151$,
\[
\ssym(\pISO_n)\;\ge\;2\binom nk+\binom n{k-1}.
\]
Moreover $\ssym(\pISO_{11})\ge1{,}419$.
\end{theorem}

\paragraph{Scope.} Theorem~\ref{thm:2mid} covers the odd $n$ from $11$ to $151$ only; the proof is
computer-assisted, by exact rational certificates. It exceeds the odd case of Theorem~\ref{thm:main} at every
such $n$: the ratio of the two bounds is $1.881$ at $n=13$, $1.807$ at $n=15$, $1.297$ at $n=51$ and $1.105$ at
$n=151$ (rounded to the nearest thousandth); the ratio of the two formulas tends to $1$ as $n\to\infty$, since both divided by $\binom nk$ tend to $3$. It gives no
bound for odd $n\ge153$ and none for even $n$. For odd $n$ with $41\le n\le151$ it is superseded by
Theorem~\ref{thm:order} (Scope below).

\begin{theorem}[order $2^n$ for $n\ge40$]\label{thm:order}
For every $n\ge40$ and every integer $L_0$ with $\lceil(2n+3)/5\rceil\le L_0\le\lfloor(n-1)/2\rfloor$,
\[
\ssym(\pISO_n)\;\ge\;\min\Bigl(\sum_{L=L_0}^{\lfloor(n-1)/2\rfloor}\binom nL+[n\text{ even}]\,\frac12\binom n{n/2},\
(L_0-1)\binom n{L_0-1},\ \Bigl\lceil\frac n2\Bigr\rceil\binom n{\lfloor n/2\rfloor}\Big/2\Bigr).
\]
Let $\Lambda(n)$ be the largest of these bounds over $L_0$. Then $\Lambda(n)\ge0.708784\cdot2^{n-1}$ for every $n$ with
$40\le n\le2000$, and $\Lambda(n)/2^{n-1}\to1$ as $n\to\infty$. Consequently
$\liminf_{n\to\infty}\ssym(\pISO_n)/2^{n-1}\ge1$, $\ssym(\pISO_n)=\Theta(2^n)$, and
$\ssym(\pISO_n)/\binom n{\lfloor n/2\rfloor}=\Theta(\sqrt n)$.
\end{theorem}

\paragraph{Scope.} Theorem~\ref{thm:order} is stated for $n\ge40$ only; for $10\le n\le39$ the lower bounds of this note are
those of Theorems~\ref{thm:main} and~\ref{thm:2mid}. The constant $0.708784$ (rounded down; the least ratio is at $n=44$)
comes from an exact computation over $40\le n\le2000$; the limit and the order $\Theta(2^n)$ do not rest on a
computation. In the minimum, $A$ counts one orbit of set-type gates for each level from $L_0$ up to $n/2$, and $B$ and
$C$ bound the orbit of a forced gate that is not set-type (Theorem~\ref{thm:forced}). The range of $L_0$ is nonempty for
every $n\ge40$ (at $n=40$ it is $17\le L_0\le19$), and, for fixed $\lambda>0$ and all large $n$, $L_0=\lfloor n/2\rfloor-\lceil\lambda\sqrt n\rceil+1$ is admissible
and gives $A\ge(1-1/(4\lambda^2))\,2^{n-1}$, $B\ge2^{n-1}$ and $C\ge2^{n-1}$ (Corollary~\ref{cor:order}). Of the proofs, only step~\ref{F:1} of the proof of Lemma~\ref{lem:F} needs $n$ this large: it
uses $2\sqrt{2n}\le n/2-1$, which holds for $n\ge36$; the cases $36\le n\le39$ are not treated here. At $n=40$ it gives $\Lambda(40)=402{,}318{,}313{,}410$, which is $0.7318\cdot2^{39}$ and
$2.9185\binom{40}{20}$ (rounded down). By exact computation, $\Lambda(n)$ exceeds the bound of Theorem~\ref{thm:main} at
every $n$ with $40\le n\le2000$ (the least ratio, $1.124$, is at $n=40$) and the bound of Theorem~\ref{thm:2mid} at every
odd $n$ with $41\le n\le151$ (the least ratio, $1.108$, is at $n=41$). With Theorem~\ref{thm:upper} the size is
determined up to a factor that tends to $2$ as $n\to\infty$. For each $L$ in the window of Theorem~\ref{thm:order} the
circuit of Theorem~\ref{thm:upper} has one orbit of gates at level $L$ and one at level $n-L$, while
Theorem~\ref{thm:order} forces one orbit for each pair of levels $\{L,n-L\}$; whether a second one is needed is open.

\begin{theorem}[upper bound]\label{thm:upper}
For every $n\ge10$, $\ssym(\pISO_n)\le\sum_{q=1}^{n-4}\binom nq+4=2^n-\binom n3-\binom n2-n+2$.
\end{theorem}

\begin{theorem}[small cases]\label{thm:small}
$\ssym(\pISO_5)=15$, $\ssym(\pISO_6)=31$, $\ssym(\pISO_7)=65$, $\ssym(\pISO_8)=163$, and
$381\le\ssym(\pISO_9)\le382$.
\end{theorem}

\paragraph{Scope.} Theorem~\ref{thm:upper} improves the upper side of~\eqref{eq:P1} by $\binom n3-3$ gates; it
is an upper bound of the form $2^n-\Theta(n^3)$ and does not change the order of growth. The lower bounds of
Theorem~\ref{thm:small} are finite exact computations, one for each $n$; they do not extend to other $n$.

\begin{table}[ht]
\centering\small
\begin{tabular}{r|rrrrrrrrrrr}
$n$ & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15\\\hline
lower bound & 15 & 31 & 65 & 163 & 381 & 507 & 1{,}419 & 1{,}936 & 4{,}719 & 7{,}436 & 17{,}875\\
upper bound & 15 & 31 & 65 & 163 & 382 & 851 & 1{,}819 & 3{,}800 & 7{,}817 & 15{,}917 & 32{,}195\\
$\binom n{\lfloor n/2\rfloor}$ & 10 & 20 & 35 & 70 & 126 & 252 & 462 & 924 & 1{,}716 & 3{,}432 & 6{,}435
\end{tabular}
\caption{Bounds on $\ssym(\pISO_n)$. Lower bounds: Theorem~\ref{thm:small} for $n\le9$,
Theorem~\ref{thm:main} for even $n\ge10$, Theorem~\ref{thm:2mid} for $n=11,13,15$. Upper bounds:
Theorem~\ref{thm:small} for $n\le9$, Theorem~\ref{thm:upper} for $n\ge10$.}\label{tab:values}
\end{table}

\paragraph{Idea of the proofs.} The terms used here (supports, twin classes, bottom vectors, set-type vectors, fooling
pairs, splitting cubes) are defined in Section~\ref{sec:tools}. A \emph{level} is a size $q$ of a vertex set (Section~\ref{sec:levels}). Each
lower bound has two halves: steps~2--3 force bottom gates of prescribed kinds, and step~4 is group theory.
\begin{enumerate}[1.,leftmargin=1.8em,itemsep=0pt]
\item A bottom gate of a symmetric circuit comes with its whole orbit under $S_n$, so the size is a sum of orbit
  sizes (Lemma~\ref{lem:avg}, \eqref{eq:decomp}).
\item A signed measure on graphs with the same edge count, positive on graphs with an odd number of isolated
  vertices, that is orthogonal to everything a family of gates can read cannot be separated by those gates, so the
  circuit needs a gate outside the family (Lemma~\ref{lem:force}).
\item Gluing a small measure, found by linear programming, to the splitting cube of~\cite{P1} by disjoint union
  produces such measures for every $n\ge16$ that are blind to the gates that read only the edge counts across a set
  of $k$ vertices, and, for the measures behind the third forced gate, also across a set of $k-1$ or $k+1$ vertices
  (the levels of each measure are listed in Section~\ref{sec:main}); for $10\le n\le15$ measures found directly by linear programming are used
  (Lemmas~\ref{lem:P} and~\ref{lem:cubelevels}, Section~\ref{sec:main}).
\item A gate that depends on more than $k$ vertices and is not of such a set type has a large orbit, by Bochert's
  bound for primitive groups and an index count in the style of Dixon and Mortimer's proof of their
  Theorem~5.2A (Appendix~\ref{app:orbit}).
\item Adding the orbit sizes of the forced gates gives the bounds (Section~\ref{sec:main},
  Appendix~\ref{app:forced}). A bound is \emph{first-}, \emph{second-} or \emph{third-level} if it comes from one, two
  or three forced orbits, as the lower bound of~\eqref{eq:P1}, Theorems~\ref{thm:G2} and~\ref{thm:G3}, and
  Theorem~\ref{thm:main}.
\item Theorem~\ref{thm:2mid} replaces the second forced orbit by a linear-programming relaxation that keeps one
  orbit of middle-level gates exact and frees everything of smaller support (Section~\ref{sec:2mid}); its
  infeasibility is proved by exact Farkas certificates at $n=11$ and $13$, and at $n=15$ and at $17\le n\le151$ by
  lifting certificates from $9$ and from $11$ vertices, by gluing with the splitting cube, whose middle-level counts
  are the coefficients of $(X-2Y+Z)^t$ (Lemmas~\ref{lem:cubelevels} and~\ref{lem:lift},
  Appendix~\ref{app:comp2}).
\item Theorem~\ref{thm:order} uses, for each level $L$ with $(2n+3)/5\le L<n/2$ and, for even $n$, for $L=n/2$, one explicit fooling
  pair, built from a hub with paths of degree-$2$ vertices to leaves or back to the hub. A polynomial that multiplies
  over disjoint unions records what every set-type gate reads, and for splitting cubes it has a closed form; it shows
  that the pair is zero at every level except $L$ and $n-L$. A gate that is not set-type at level $L$ then has a small
  support, or at least three twin classes, and the orbits of the latter are bounded through the stabilizer bound
  of~\cite{P1} and an inequality on the shapes of the twin classes (Section~\ref{sec:order},
  Appendix~\ref{app:order}).
\end{enumerate}

\paragraph{Credit and priority.}
To our knowledge, Theorems~\ref{thm:main}--\ref{thm:small} are new; Theorems~\ref{thm:main}, \ref{thm:2mid},
\ref{thm:upper} and~\ref{thm:small} first appeared in version~1 of this note (hexagon:2612.05222v1, 21 December 2026), and
Theorem~\ref{thm:order} first appears in version~2. Both bounds of~\eqref{eq:P1} and the
value $\cstar(\pISO_n)=\lfloor n/2\rfloor$ are proved in the companion preprint~\cite{P1}. Symmetric circuits are due to Anderson and
Dawar~\cite{AD17}. The orbit lemmas of Appendix~\ref{app:orbit} follow the skeleton of Dixon and Mortimer's
proof of their Theorem~5.2A~\cite[pp.~148--149]{DM96} and use Bochert's bound~\cite{Boc1889}
in the form of~\cite[Theorem~3.3B]{DM96} and a theorem of Jordan~\cite[Theorem~7.4A]{DM96}. The rule that
fooling levels add under disjoint union~\cite[Lemma~5.5]{P1}, on which the gluing rests, is the lower-bound
analog of O'Donnell and Servedio's XOR lemma for the degree of polynomial threshold
functions~\cite[Theorem~3.1]{OS10}. The averaging argument goes back to Minsky and
Papert~\cite[Section~2.3]{MP88}. The polynomial of Section~\ref{sec:order} that records what set-type gates read is the
trivariate Ising polynomial of Kotek~\cite{Kot12} in other coordinates, and the stabilizer bound used there for vectors
with small twin classes is~\cite[Theorem~6.7]{P1}. The computations used GAP~\cite{GAP4} for subgroup lists and the exact rational
mode of SoPlex~\cite{SoPlex} for linear programs.

\section{Tools}\label{sec:tools}

\subsection{Supports, orbits and the results used from the companion paper}\label{sec:supports}

For $a\in\R^{E_n}$ and $\pi\in S_n$ let $(\pi a)(e)=a(\pi^{-1}e)$; $\Stab(a)$ and $\Orb(a)$ are the
stabilizer and the orbit of $a$, so $|\Orb(a)|=[S_n:\Stab(a)]$. A \emph{support} of $a$ is a set
$S\subseteq V$ with $\Sym(V\setminus S)\le\Stab(a)$. If $S$ is a support of $a$, then $\pi S$ is one of $\pi a$, so
all vectors of one orbit have smallest supports of the same size. Vertices $u\ne v$ are \emph{twins} for $a$ if the
transposition $(u\,v)$ fixes $a$; twinship with equality is an equivalence relation, and $\lambda_1(a)$ is
the size of its largest class. For example, if $a$ is $1$ on the three pairs inside a $3$-set $T$ and $0$ on the
other pairs, then $T$ is a support of $a$, the vertices of $T$ are twins, so are those outside $T$, and
$|\Orb(a)|=\binom n3$. For $Y\subseteq V$, the symmetric and alternating groups $\Sym(Y)$ and $\Alt(Y)$ on $Y$ act
on $V$, permuting $Y$ and fixing $V\setminus Y$;
$A_{(S)}=\Alt(V\setminus S)$; and for even $n$ and $|Y|=n/2$, $W_Y$ is the stabilizer of $\{Y,V\setminus Y\}$.
A \emph{bisection vector} takes one value on the pairs inside $Y$ and inside $V\setminus Y$ and a different value on the
pairs across, for some $|Y|=n/2$. The \emph{profile} $\prof_G(U)$ of a set $U$ is the isomorphism type of
$G[U]$ with each $u\in U$ labeled by its degree $d_G(u)$, and $p_c(G)$ counts the $c$-sets of each profile.
The edge count $m(G)$ is fixed on a \emph{slice}. We use these statements of~\cite{P1} (not yet posted); they are restated here, and
their proofs are in~\cite{P1}.

\begin{lemma}[averaging {\cite[Lemma~4.1]{P1}}]\label{lem:avg}
For a symmetric circuit with top sum $L(G)=\sum_jw_jg_j(G)$, $L(\pi G)=L(G)$ for every $\pi\in S_n$, so
$L(G)=\sum_jw_j\,\mathbb E_\pi g_j(\pi G)$ with $\pi$ uniform in $S_n$; and the circuit has at least
$|\Orb(a_j)|$ bottom gates for every $j$.
\end{lemma}

\begin{lemma}[twin classes {\cite[Lemma~4.4]{P1}}]\label{lem:twin}
Let $n\ge2$ and $a\in\R^{E_n}$. (a) Twinship together with equality is an equivalence relation. (b) The
classes of $\pi a$ are the images of those of $a$, so $\Stab(a)$ permutes the classes. (c) The smallest
support of $a$ has size exactly $n-\lambda_1(a)$. (d) If $\lambda_1(a)>n/2$ then
$|\Orb(a)|\ge\binom{n}{n-\lambda_1(a)}$. (e) For even $n\ge4$, a bisection vector has smallest support $n/2$,
$\Stab(a)=W_Y$ and $|\Orb(a)|=\tfrac12\binom{n}{n/2}$.
\end{lemma}

\begin{lemma}[alternating supports {\cite[Lemma~4.5]{P1}}]\label{lem:V53}
If $|V\setminus S|\ge3$ and $A_{(S)}\le\Stab(a)$, then $S$ is a support of $a$.
\end{lemma}

\begin{lemma}[{\cite[Lemma~4.2, and step~1 of the proofs of Lemmas~4.7 and~5.5]{P1}}]\label{lem:reads}
If $a$ has a support of size at most $c$, then on each slice the relabeling average
$\mathbb E_\pi[\langle a,x_{\pi G}\rangle\ge\theta]$ is a linear function of $p_c(G)$. For $c'\le c$,
$p_{c'}(G)$ is a fixed linear function of $p_c(G)$.
\end{lemma}

\begin{lemma}[{\cite[Corollary~6.4, Theorem~5.2, Theorem~7.2]{P1}}]\label{lem:O}\label{thm:K2a}\label{thm:E1}
\begin{enumerate}[(a)]
\item For every $n\ge10$, $1\le r\le n/2$ and $a$ with no support of size less than $r$: $|\Orb(a)|\ge\binom nr$,
  unless $n$ is even and $a$ is a bisection vector.
\item For every $n\ge5$, every symmetric circuit computing $\pISO_n$ has a bottom vector with no support of
  size less than $\lfloor n/2\rfloor$.
\item For every even $n=2k\ge8$, every symmetric circuit computing $\pISO_n$ has a bottom vector that has no
  support of size at most $k-1$ and is not a bisection vector.
\end{enumerate}
\end{lemma}

A \emph{fooling pair at level $c$ in the slice $m$} is a signed measure $\rho$ on $n$-vertex graphs with
$m$ edges whose support is split by parity: $\rho(G)>0$ for every $G$ in its support with $I(G)$ odd and $\rho(G)<0$ for every $G$ in its support with $I(G)$ even, with positive and negative parts of mass $1$ each,
and $\sum_G\rho(G)p_c(G)=0$~\cite[Definition~4.6]{P1}. For a graph $G$, $\delta_G$ is the point mass at the
isomorphism class of $G$.

\begin{lemma}[splitting cube {\cite[Lemma~4.10(b) and the proof of Corollary~4.11]{P1}}]\label{lem:S}\label{cor:cube}
For $t\ge3$ let $C_t$ have vertex set $T=\mathbb Z_t$; for $S\subseteq T$ let $G_S$ be $C_t$ with each $s\in S$
replaced by two vertices that carry its two edges, together with $t-|S|$ isolated vertices, so that $G_S$ has
$2t$ vertices, $t$ edges and exactly $t-|S|$ isolated vertices. Then $\sum_{S\subseteq T}(-1)^{|S|}p_c(G_S)=0$
for every $c\le t-1$. Hence $Q_t=\sum_S(-1)^{|S|}\delta_{G_S}$, multiplied by $(-1)^{t+1}2^{1-t}$, is a fooling pair
for $\pISO_{2t}$ at level $t-1$ in the slice $t$.
\end{lemma}

For example, splitting one, two or three vertices of the triangle $C_3$ gives a path on four vertices, a path on three
vertices and an edge, or three disjoint edges, so, with $\sqcup$ for disjoint union, $mK_1$ for $m$ isolated vertices and
$P_j$ for the path on $j$ vertices,
$Q_3=\delta_{K_3\sqcup3K_1}-3\delta_{P_4\sqcup2K_1}+3\delta_{P_3\sqcup K_2\sqcup K_1}-\delta_{3K_2}$ on graphs with $6$ vertices
and $3$ edges.

\begin{lemma}[disjoint unions add levels {\cite[Lemma~5.5 and step~1 of its proof]{P1}}]\label{lem:P}
(a) A fooling pair at level $c$ is one at every level $c'\le c$. (b) If $\rho_1$ is a fooling pair for $\pISO$
on $n_1$-vertex graphs at level $c_1$ in the slice $m_1$ and $\rho_2$ one on $n_2$-vertex graphs at level $c_2$
in the slice $m_2$, then the push-forward of $-\frac12\rho_1\otimes\rho_2$ under $(G,G')\mapsto G\sqcup G'$ is
a fooling pair on $(n_1+n_2)$-vertex graphs at level $c_1+c_2+1$ in the slice $m_1+m_2$.
\end{lemma}

\subsection{Levels and set-type gates}\label{sec:levels}

A \emph{level} is a size $q$ of a vertex set. For $U\subseteq V$ put
$\tau_G(U)=(m(G[U]),\,e_G(U,V\setminus U),\,m(G[V\setminus U]))$, the \emph{edge-count triple} of $U$: the numbers of
edges inside $U$, across and inside $V\setminus U$. A vector
$a\in\R^{E_n}$ is \emph{set-type at level $q$} if it is constant on the pairs inside $U$, on the pairs across and
on the pairs inside $V\setminus U$, for some $q$-set $U$; then $\langle a,x_G\rangle$ is a function of
$\tau_G(U)$. Set-type at level $q$ is the same as set-type at level $n-q$. Let $\mathcal L_q(G)$ count, for each
triple $\tau$, the $q$-sets $U$ with $\tau_G(U)=\tau$, extended linearly to signed measures; $\rho$ is
\emph{zero at level $q$} if $\mathcal L_q(\rho)=0$. A fooling pair at level $c$ is zero at the levels $0,\dots,c$
and $n-c,\dots,n$: the triple of $U$ is a function of $\prof_G(U)$ on a slice, and exchanging $U$ and $V\setminus U$
reverses each triple.

For example, $\sigma_1=\delta_{K_3\sqcup K_1}-\delta_{K_{1,3}}$ (Section~\ref{sec:main}) compares two graphs with
$4$ vertices and $3$ edges; $K_3\sqcup K_1$ has one isolated vertex, $K_{1,3}$ none. It is a fooling pair at level $0$
and zero at level $2$: in each graph three $2$-sets have edge-count triple $(1,2,0)$ and three $(0,2,1)$
(step~\ref{G2:21} of Theorem~\ref{thm:G2}).

\begin{lemma}[forcing]\label{lem:force}
Let $\rho$ be a fooling pair for $\pISO_n$ at level $c$ in some slice, and let $\mathcal Q$ be a set of
levels at which $\rho$ is zero. Then every symmetric circuit computing $\pISO_n$ has a bottom vector that has
no support of size at most $c$ and is set-type at no level in $\mathcal Q$.
\end{lemma}

\begin{proof}
Suppose every bottom vector has a support of size at most $c$ or is set-type at a level in $\mathcal Q$. Write
$L(G)=\sum_jw_j\mathbb E_\pi g_j(\pi G)$ (Lemma~\ref{lem:avg}). On the slice, a term of the first kind is
linear in $p_c(G)$ (Lemma~\ref{lem:reads}). A set-type gate at level $q$ reads only the edge-count triple of its
set, and averaging over relabelings averages it over all $q$-sets, a linear function of $\mathcal L_q(G)$: a term of the second kind, for a gate set-type at level $q$ with
$\langle a,x_G\rangle=\varphi(\tau_G(U))$, equals $\binom nq^{-1}\sum_{|U'|=q}[\varphi(\tau_G(U'))\ge\theta]$,
which is linear in $\mathcal L_q(G)$. So $\sum_G\rho(G)L(G)=0$. But $L\ge\theta^*$ where $\rho>0$ and $L<\theta^*$
where $\rho<0$, and both parts are nonzero, so $\sum_G\rho(G)(L(G)-\theta^*)>0$, while
$\sum_G\rho(G)=0$: a contradiction.
\end{proof}

The levels of a disjoint union are computed by the following rule (Lemma~\ref{lem:W} in
Appendix~\ref{app:forced}): $\mathcal L_q(G\sqcup G')=\sum_{q_1+q_2=q}\mathcal L_{q_1}(G)*\mathcal L_{q_2}(G')$,
where $*$ is the convolution that adds triples. For the cube $Q_t$ the levels are explicit.

\begin{lemma}[the cube's levels]\label{lem:cubelevels}
For every $t\ge3$, $Q_t$ is zero at every level $q\ne t$, and at level $t$
\[
\mathcal L_t(Q_t)(i,j,l)=\frac{t!}{i!\,j!\,l!}(-2)^j\qquad(i+j+l=t),
\]
the coefficient of $X^iY^jZ^l$ in $(X-2Y+Z)^t$.
\end{lemma}

\begin{proof}
For a graph $G$ let $F_G$ be the generating function of the edge-count triples of its vertex sets,
$F_G(u)=\sum_{U\subseteq V(G)}u^{|U|}X^{m(G[U])}Y^{e(U,V\setminus U)}Z^{m(G[V\setminus U])}$,
so that $\mathcal L_q(G)$ is the coefficient array of $u^q$. Number the units $s\in\mathbb Z_t$ around the cycle;
the edge $\{s,s+1\}$ joins the right vertex of unit $s$ to the left vertex of unit $s+1$. Record for each unit
the membership $(a,b)\in\{0,1\}^2$ of its left and right vertex in $U$. An unsplit unit is one vertex, so
$a=b$, and we attach to it one of the $t-|S|$ isolated vertices, which is in $U$ or not: weight
$D_0(a,b)=[a=b]u^a(1+u)$. A split unit has two vertices: weight $D_1(a,b)=u^{a+b}$. The edge between
consecutive units contributes $M(b,a')$, equal to $Z$, $Y$ or $X$ when $b+a'$ is $0$, $1$ or $2$. So
$F_{G_S}(u)=\mathrm{tr}\prod_s D_{[s\in S]}M$ and
\[
\sum_S(-1)^{|S|}F_{G_S}(u)=\mathrm{tr}\prod_{s}\bigl((D_0-D_1)M\bigr)=\mathrm{tr}\bigl((u\,ww^{\top}M)^t\bigr)
=u^t\,(w^{\top}Mw)^t=u^t(Z-2Y+X)^t,
\]
since $D_0-D_1=u\,ww^{\top}$ with $w=(1,-1)^{\top}$. Only the power $u^t$ occurs.
\end{proof}

\subsection{Types and relaxations}\label{sec:relax}

The \emph{type} of $a\in\R^{E_n}$ is the conjugacy class of $\Stab(a)$ in $S_n$, and its \emph{index} is
$[S_n:\Stab(a)]=|\Orb(a)|$. A group of the form $\Stab(a)$ is the group of the permutations that map each
level set of $a$ in $E_n$ onto itself. For $H=\Stab(a)$ with orbits
$O_1,\dots,O_r$ on $E_n$, let $\kappa_H(G)\in\mathbb Z^r$ count the edges of $G$ in each $O_i$, and for
$p\in\mathbb Z^r$ let $c_{H,p}(G)$ be the number of cosets $\pi H$ with $\kappa_H(\pi^{-1}G)=p$. If $a$ takes
the value $u_i$ on $O_i$, the gates of the orbit of $(a,\theta)$ are the $[\langle\pi a,x_G\rangle\ge\theta]$,
one for each coset $\pi H$, and $\langle\pi a,x_G\rangle=u\cdot\kappa_H(\pi^{-1}G)$; so the number of them
that fire on $G$ is
\begin{equation}\label{eq:orbitsum}
N(G)=\sum_{p\in\mathcal S}c_{H,p}(G),\qquad\mathcal S=\{p:u\cdot p\ge\theta\},
\end{equation}
and on a finite set of graphs only the trace of the halfspace $\mathcal S$ on the realized points $p$ matters.
The bottom gates of a symmetric circuit, with their thresholds and top weights, form a multiset that is
invariant under $S_n$, so it is a disjoint union of $S_n$-orbits; each orbit has $|\Orb(a)|$ gates and one top
weight. If the top weight $w$ of an orbit is negative, replacing each gate $g$ by $1-g$, which is again a
threshold gate of the same vector up to sign (as the edge vectors take finitely many values,
$[\langle-a,x\rangle>-\theta]=[\langle-a,x\rangle\ge\theta']$ for a suitable $\theta'$, the same for the whole orbit), changes
$wN(G)$ into $|w|N'(G)$ plus a constant. So
\begin{equation}\label{eq:decomp}
L(G)=\sum_{\text{orbits }O}w_O\,N_O(G)\quad\text{with every }w_O\ge0,\text{ up to an additive constant}.
\end{equation}
For a worked example see the $n=5$ circuit in Appendix~\ref{app:small}: each vertex gate is a halfspace in the
numbers of edges in the two orbits of a vertex stabilizer on pairs ($4$ pairs at the vertex, $6$ others).

Sections~\ref{sec:2mid} and~\ref{sec:small} exclude circuits by linear programs over a finite set of graphs: a
relaxation is such a linear program, and Lemma~\ref{lem:cert} says how a certificate proves it infeasible.

A \emph{relaxation} on a finite set $\mathcal G$ of graphs fixes some \emph{real orbits}, each a type $H$
with an unknown halfspace and an unknown weight $w\ge0$, and some \emph{free pools}, each a type $H$ whose
functions $c_{H,p}$ all enter with unknown real coefficients; functions of $m(G)$ alone (the type $S_n$) are
always free. So a real orbit is one orbit of gates kept exactly, and a free pool stands for any number of gates
of its type with arbitrary coefficients. It is \emph{feasible} if some choice gives a function $\Phi$ with $\Phi(G)\ge1$ when $I(G)$
is odd and $\Phi(G)\le-1$ when $I(G)$ is even, for every $G\in\mathcal G$. By~\eqref{eq:decomp}, a circuit
whose orbits are those real orbits plus any orbits of the pool types makes it feasible (shift the top threshold
by half the least gap and rescale). A \emph{ray} is a function $y\ge0$ on $\mathcal G$, not zero, such that
the signed measure $\rho=y\cdot(2\pISO_n-1)$ satisfies $\sum_G\rho(G)c_{H,p}(G)=0$ for every pool type $H$
and every $p$, and $\sum_G\rho(G)=0$ on each slice. A ray \emph{covers} a choice of halfspaces for the real
orbits if $\lambda_\rho(\mathcal S):=\sum_G\rho(G)N_{\mathcal S}(G)\le0$ for each of them.

\begin{lemma}[certificates]\label{lem:cert}
If every choice of halfspaces for the real orbits is covered by some ray, the relaxation is infeasible; hence
no symmetric circuit whose orbits are those real orbits together with orbits of the pool types computes
$\pISO_n$ on $\mathcal G$.
\end{lemma}

\begin{proof}
For a feasible $\Phi=\sum_iw_iN_{\mathcal S_i}+(\text{pool terms})$ and a ray $\rho=y(2\pISO_n-1)$ covering
$(\mathcal S_i)$: $\sum_G\rho(G)\Phi(G)\ge\sum_Gy(G)>0$, while the pool terms contribute $0$ and
$\sum_iw_i\lambda_\rho(\mathcal S_i)\le0$.
\end{proof}

\paragraph{Pools of small support.} We show: if one pool is the set of all types with a support of size at most $c$, then its functions span the same
space on a slice as the coordinates of $p_c$, and a ray is a fooling pair at level $c$ (normalized), since a ray is
a nonnegative combination of fooling pairs that are orthogonal to the pool functions. One inclusion is
Lemma~\ref{lem:reads}. Conversely, an example gate gives every coordinate of $p_c$. Fix distinct $u_1,\dots,u_c$, put $U=\{u_1,\dots,u_c\}$, and let $a$ give the
$j$-th pair inside $U$ (in a fixed order, $j=0,\dots,\binom c2-1$) the weight $(n+1)^j$ and every pair from $u_i$
to $V\setminus U$ the weight $(n+1)^{\binom c2+i-1}$. Then $\langle a,x_G\rangle$ determines the labeled graph $G[U]$
and the number of edges from each $u_i$ to $V\setminus U$ (base-$(n+1)$ digits), hence the profile of $U$; $U$ is a
support of $a$; and $[\langle a,x_G\rangle\ge v]-[\langle a,x_G\rangle\ge v+1]$ is the indicator of the value $v$. As
$\pi$ is uniform, $(\pi^{-1}u_1,\dots,\pi^{-1}u_c)$ is a uniform ordered $c$-tuple of distinct vertices, so
summing the relabeling averages of these indicators over the values $v$ that encode a profile $\tau$ gives
$c!\,p_c(G)_\tau/(n(n-1)\cdots(n-c+1))$. All
certificates below are rational, and each was re-checked in exact integer or rational arithmetic.

\section{The lower bound for every \texorpdfstring{$n\ge10$}{n >= 10}}\label{sec:main}

The proof applies Lemma~\ref{lem:force} three times, with measures that are zero at more and more middle
levels, and then counts orbits.

\paragraph{The measures.} The four-vertex measure $\sigma_1=\delta_{K_3\sqcup K_1}-\delta_{K_{1,3}}$ is a
fooling pair at level $0$ that is zero at level $2$. Linear programming over all isomorphism classes of a slice,
re-solved in exact arithmetic, gave measures with more zero levels: $\sigma_9$ (on $9$ vertices), $\sigma_{10}$,
$\sigma_{11}$, and for $n=11,\dots,15$ measures $\eta_{11}$, $\eta_{13}$, $\zeta_{12},\dots,\zeta_{15}$ used
where the cube is too small (Appendix~\ref{app:forced}, Lemmas~\ref{lem:sigma9}, \ref{lem:eta},
\ref{lem:sigma1011} and~\ref{lem:zeta}; the graphs and rational weights are listed in the data). Gluing them
to $Q_t$ by Lemma~\ref{lem:P}(b) and computing levels with Lemmas~\ref{lem:W} and~\ref{lem:cubelevels}, the
product is zero at a level $q$ unless $q-t$ is a level where the small measure is nonzero. This gives, for
every $n$ in the stated ranges, fooling pairs on $n$ vertices
\begin{itemize}[leftmargin=1.5em,itemsep=0pt]
\item at level $k-2$, zero at level $k$, for even $n\ge10$ (from $\sigma_1\otimes Q_{k-2}$);
\item at level $k-3$, zero at levels $k-2,k,k+1,k+3$, for odd $n\ge11$ (from $\sigma_9\otimes Q_{k-4}$,
  or $\eta_n$);
\item at level $k-4$, zero at levels $k-1,k,k+1$, for even $n\ge10$ (from $\sigma_{10}\otimes Q_{k-5}$, or
  $\zeta_n$, or $\sigma_{10}$);
\item at level $k-5$, zero at levels $k-1,\dots,k+2$, for odd $n\ge11$ (from $\sigma_{11}\otimes Q_{k-5}$, or
  $\zeta_n$, or $\sigma_{11}$).
\end{itemize}
The named measures, glued to $Q_t$ or used directly at $10\le n\le15$:
\begin{center}\small
\begin{tabular}{lll}
measures & defined in & used for\\\hline
$\sigma_1$ & Section~\ref{sec:levels}, Theorem~\ref{thm:G2} & $g_2$, even $n$\\
$\sigma_9$, $\eta_{11}$, $\eta_{13}$ & Lemmas~\ref{lem:sigma9}, \ref{lem:eta} & $g_2$, odd $n$; case $r=2$ of Theorem~\ref{thm:red}\\
$\sigma_{10}$, $\zeta_{12}$, $\zeta_{14}$ & Lemmas~\ref{lem:sigma1011}, \ref{lem:zeta} & $g_3$, even $n$ (at $n=10$, Proposition~\ref{prop:G410})\\
$\sigma_{11}$, $\zeta_{13}$, $\zeta_{15}$ & Lemmas~\ref{lem:sigma1011}, \ref{lem:zeta} & $g_3$, odd $n$
\end{tabular}
\end{center}
With Lemma~\ref{lem:O} these fooling pairs force three bottom vectors $g_1,g_2,g_3$: $g_1$ with no support of size less than
$k$ (and, for even $n$, not a bisection vector), $g_2$ with smallest support at least $k-1$ (even $n$) or $k-2$
(odd $n$) and not set-type at level $k$ (and, for odd $n$, at level $k-2$), and $g_3$ with smallest support at
least $k-3$ (even) or $k-4$ (odd) and set-type at neither level $k$ nor level $k-1$.

\paragraph{The orbit lemmas.} Appendix~\ref{app:orbit} proves that a vector with no support of size less than
$k$ whose orbit is below the bound in question is set-type at level $k$, with the stabilizer
$\Sym(Y)\times\Sym(V\setminus Y)$ or, for even $n$, $W_Y$: below $\binom{n+1}{k}$ for even $n\ge10$
(Lemma~\ref{lem:B3}), below $\binom nk+\binom n{k-2}$ for odd $n\ge11$ (Lemma~\ref{lem:B3odd}), below the bounds of
Theorem~\ref{thm:main} for even $n\ge12$ and odd $n\ge11$ (Lemma~\ref{lem:B4T}), and below
$\binom nk+2\binom n{k-1}$ (even $n\ge16$) and $\binom nk+\binom n{k-1}+\binom n{k-2}$ (odd $n\ge17$)
(Lemmas~\ref{lem:B4} and~\ref{lem:B4odd}). The proofs follow Dixon and Mortimer's skeleton with a larger index
bound: a large orbit $\Delta$ of the stabilizer, its action on $\Delta$, imprimitive actions only as two halves,
and primitive ones excluded by Bochert's bound; the numerical conditions this needs are checked in exact
integer arithmetic for $n\le401$ and hold by an estimate beyond. Lemma~\ref{lem:N} bounds the orbit of a vector
whose smallest support $s<n/2$ is not of set type: $|\Orb(a)|\ge3\binom ns$, and $\ge s\binom ns$ for $s\ge5$.

\paragraph{Counting.} Plan: $g_1$ has an orbit of at least $\binom nk$ gates (Lemma~\ref{lem:O}); $g_2$ lies in
another orbit, of at least $\binom n{k-1}$ (even $n$) or $\binom n{k-2}$ (odd $n$) gates, or its orbit is large enough by the
orbit lemmas (Theorems~\ref{thm:G2}, \ref{thm:G3}); $g_3$ adds an orbit of at least $\binom n{k-3}$ or $\binom n{k-4}$
gates, or an orbit is large enough by Lemmas~\ref{lem:N}, \ref{lem:B3odd}, \ref{lem:B4T} (Theorems~\ref{thm:G4}, \ref{thm:G5}). The case analyses are in Appendix~\ref{app:forced}. For even $n$, Theorem~\ref{thm:G2}
shows that the vectors of smallest support at least $k-1$ already fill $\binom nk+\binom n{k-1}$ gates, and
Theorem~\ref{thm:G4} adds $g_3$: if its smallest support is $k-3$ or $k-2$, its orbit is new and has at least
$\binom n{k-3}$ elements (Lemma~\ref{lem:twin}(c),(d)); if it is $k-1$, its orbit has at least
$(k-1)\binom n{k-1}$ elements (Lemma~\ref{lem:N}), which with the orbit of $g_1$ suffices; otherwise $g_3$ has no
small support, is not of set type, and its orbit alone has at least the bound by Lemma~\ref{lem:B4T}. For odd $n$, Theorem~\ref{thm:G5} runs the same
count with $g_1,g_2,g_3$ and Lemmas~\ref{lem:N}, \ref{lem:B3odd} and~\ref{lem:B4T}. At $n=10$ the cube is too
small and $\sigma_{10}$ is used directly (Proposition~\ref{prop:G410}). So Theorem~\ref{thm:main} is
Theorem~\ref{thm:G4} with Proposition~\ref{prop:G410} for even $n$ and Theorem~\ref{thm:G5} for odd $n$. The limit
$3$: $\binom n{k-j}/\binom nk=\prod_{i=0}^{j-1}\frac{k-i}{n-k+i+1}\to1$ for each fixed $j$.

\section{Odd \texorpdfstring{$n$}{n} from \texorpdfstring{$11$}{11} to \texorpdfstring{$151$}{151}}\label{sec:2mid}

Let $n=2k+1$ and $B=\binom nk$. A \emph{split gate} is a gate whose vector is set-type at level $k$ and not
constant; its stabilizer is $\Sym(Y)\times\Sym(V\setminus Y)$ with $|Y|=k$, since its two twin classes have
different sizes, and its orbit has $B$ gates. On the slice $m$ such a gate reads a point of the triangle
$\Delta_m=\{\tau\in\mathbb Z_{\ge0}^3:\tau_1+\tau_2+\tau_3=m\}$ and fires on a \emph{cap}, the trace of a
halfspace; by~\eqref{eq:orbitsum} its orbit contributes $N_{\mathcal S}(G)=\sum_{\tau\in\mathcal S}\mathcal L_k(G)(\tau)$.

\paragraph{The strong relaxation.} $R^+(n,\mathcal M)$ is the relaxation on the graphs with $m\in\mathcal M$
edges with one real orbit of split gates, whose halfspace is common to all slices, and one free pool holding
every type with a support of size at most $k-1$. By Lemma~\ref{lem:reads} and its converse in Section~\ref{sec:relax}, a ray of $R^+$ on one slice is a
fooling pair at level $k-1$, and it covers a cap $\mathcal S$ when $\sum_{\tau\in\mathcal S}\mathcal L_k(\rho)(\tau)\le0$.
The \emph{trace} of a halfspace $\mathcal H=\{\tau\in\R^3:u\cdot\tau\ge\theta\}$ on a finite set $P\subseteq\Delta_m$ is
$\mathcal H\cap P$, and its trace on the slice $m$ is its trace on $\Delta_m$; the caps of $P$ are these traces
(Appendix~\ref{app:comp2}).

\begin{theorem}[reduction]\label{thm:red}
Let $n=2k+1\ge11$ and $L=2\binom nk+\binom n{k-1}$. Suppose
(i) for some set $\mathcal M$ of slices, every halfspace in $\R^3$ has its trace on some slice $m\in\mathcal M$
covered by a ray of $R^+(n,\{m\})$; and
(ii) every $a\in\R^{E_n}$ with no support of size less than $k$ and $|\Orb(a)|<L$ is set-type at level $k$.
Then every symmetric circuit computing $\pISO_n$ has at least $L$ bottom gates.
\end{theorem}

\begin{proof}
Take a circuit with fewer than $L$ bottom gates and let $r$ be the number of its orbits of split gates. We show that
$r=0$ is impossible (Lemma~\ref{lem:O} and (ii)), that $r\ge3$ and $r=2$ give at least $L$ gates, and that $r=1$
gives a solution of $R^+$, which (i) forbids. By
Lemma~\ref{lem:O}(b) some bottom vector $g_1$ has no support of size less than $k$, and $|\Orb(g_1)|\ge B$ by
Lemma~\ref{lem:O}(a); a vector set-type at level $k$ with no support of size less than $k$ is a split vector,
so by (ii) either $g_1$ is a split vector or $|\Orb(g_1)|\ge L$. Hence $r\ge1$.
If $r\ge3$ there are at least $3B\ge L$ gates. If $r=2$: Lemma~\ref{lem:force}, with the second measure of
Section~\ref{sec:main} (zero at levels $k-2$, $k$, $k+1$, $k+3$; level $k+1$ is level $k$ read from the
complement), gives a bottom vector $g_2$ with smallest support $s_2\ge k-2$ that is set-type at neither level $k$
nor level $k-2$; it is not a split vector, so its orbit is a third one. If $s_2=k-2$, Lemma~\ref{lem:N} gives
$|\Orb(g_2)|\ge3\binom n{k-2}\ge\binom n{k-1}$, as $\binom n{k-1}/\binom n{k-2}=\frac{k+3}{k-1}\le3$. If
$s_2=k-1$, the largest twin class has $k+2>n/2$ vertices and $|\Orb(g_2)|\ge\binom n{k-1}$
(Lemma~\ref{lem:twin}(c),(d)). If $s_2\ge k$, (ii) gives $|\Orb(g_2)|\ge L$. In each case the total is at least
$2B+\binom n{k-1}=L$. If $r=1$: every other orbit has fewer than $L-B<L$ gates and is not of split type, so by
(ii) its vectors have a support of size at most $k-1$. By~\eqref{eq:decomp} the circuit gives a solution of
$R^+(n,\mathcal M)$ in which the real orbit uses one halfspace on every slice; by (i) and Lemma~\ref{lem:cert}
applied to the slice that (i) names for this halfspace, no such solution exists.
\end{proof}

Since $\binom nk>\binom n{k-2}$ and $\binom n{k-1}>\binom n{k-4}$, $L$ exceeds the odd bound of
Theorem~\ref{thm:main} at every odd $n\ge11$.

\begin{lemma}[lifting]\label{lem:lift}
Let $\sigma$ be a ray of $R^+(n_0,\{m_0\})$, $n_0=2k_0+1$, and $t\ge3$. Then $\rho=(-1)^t\sigma\otimes Q_t$
(the push-forward under disjoint union) is a ray of $R^+(n_0+2t,\{m_0+t\})$, and
$\mathcal L_{k_0+t}(\rho)=\mathcal L_{k_0}(\sigma)*q_t$ with $q_t(i,j,l)=(-1)^t\frac{t!}{i!j!l!}(-2)^j$. So $\rho$
covers a cap $\mathcal S$ exactly when
$\sum_{\tau_0}\mathcal L_{k_0}(\sigma)(\tau_0)\sum_{v}q_t(v)[\tau_0+v\in\mathcal S]\le0$.
\end{lemma}

\begin{proof}
$Q_t$ has weight $(-1)^{|S|}=(-1)^t(-1)^{I(G_S)}$ on $G_S$, so $(-1)^tQ_t$ is positive exactly on even $I$, and
$\rho$ is positive exactly where the total number of isolated vertices is odd. $\sigma$ is a fooling pair at level
$k_0-1$ up to normalization and $(-1)^{t+1}2^{1-t}Q_t$ one at level $t-1$, so by Lemma~\ref{lem:P}(b) $\rho$, a positive multiple of $-\frac12\sigma\otimes(-1)^{t+1}2^{1-t}Q_t$, is
orthogonal to $p_{k_0+t-1}$, the pool of $R^+(n_0+2t,\cdot)$. By Lemma~\ref{lem:W},
$\mathcal L_{k_0+t}(\rho)=(-1)^t\sum_{q_1+q_2=k_0+t}\mathcal L_{q_1}(\sigma)*\mathcal L_{q_2}(Q_t)$. Here
$\mathcal L_{q_2}(Q_t)=0$ for $q_2\ne t$ (Lemma~\ref{lem:cubelevels}), and $q_2=t$ forces $q_1=k_0$.
\end{proof}

\paragraph{How the computation proves Theorem~\ref{thm:2mid}.} For odd $13\le n\le151$, condition (ii) of
Theorem~\ref{thm:red} is proved by GAP subgroup lists at $n=13,15$ and by the orbit lemmas for $n\ge17$
(Lemma~\ref{lem:iiL}). Condition (i) is finite, as a halfspace matters only through its traces on finitely many
points: for a fixed set $\mathcal M$ of slices, every halfspace has a trace on a slice of $\mathcal M$ covered by an exact rational ray
(Appendix~\ref{app:comp2}). The rays live on $13$-vertex graphs at $n=13$, and at $n=15$ and $17\le n\le151$ they are
lifts (Lemma~\ref{lem:lift}) of rays on $9$ and $11$ vertices, checked one $t$ at a time. At $n=11$,
Proposition~\ref{prop:n11} uses the types of $S_{11}$ of index below $1{,}848$ and three relaxations instead.

\begin{proposition}[the computations]\label{prop:comp}
(a) $n=13$: every cap of $\Delta_{10}$ is covered by one of $10$ rays of $R^+(13,\{10\})$.
(b) $n=15$: for every halfspace in $\R^3$, some $m_0\in\{6,7,8,9\}$ has a ray $\sigma$ of $R^+(9,\{m_0\})$ whose lift
by Lemma~\ref{lem:lift} with $t=3$ covers the trace of the halfspace on the slice $m_0+3$ of $15$-vertex graphs.
(c) $17\le n\le151$: with $n_0=11$, $m_0=8$ and $t=(n-11)/2\in\{3,\dots,70\}$, every cap of the realized points
$P_8+\Delta_t$, where $P_8\subseteq\Delta_8$ is the set of level-$5$ triples of the $11$-vertex graphs with $8$ edges, is covered by the lift of one of $21$ rays of $R^+(11,\{8\})$.
(d) Condition (ii) of Theorem~\ref{thm:red} holds for every odd $n\ge13$.
\end{proposition}

Part (d) is proved in Appendix~\ref{app:orbit} (Lemma~\ref{lem:iiL}); parts (a)--(c) are exact computations
described in Appendix~\ref{app:comp2}. Theorem~\ref{thm:red} with Proposition~\ref{prop:comp} gives
Theorem~\ref{thm:2mid} for $13\le n\le151$: at $n=13$ by (a) with $\mathcal M=\{10\}$; at $n=15$ by (b) with
$\mathcal M=\{9,10,11,12\}$; for $17\le n\le151$ by (c) with $\mathcal M=\{(n+5)/2\}$, since a cap at $n$ is
determined, for the measures concerned, by its trace on $P_8+\Delta_t$. At $n=11$ the bound $1{,}254=2\binom{11}5+\binom{11}4$ of the
theorem is implied by the second sentence.

\begin{proposition}\label{prop:n11}
$\ssym(\pISO_{11})\ge1{,}419=3\binom{11}5+3\binom{11}1$.
\end{proposition}

\begin{proof}
GAP lists the types of $S_{11}$ of index below $1{,}848$ (Appendix~\ref{app:comp2}): they have indices $1$, $11$,
$55$, $110$, $165$, $330$, $462$, $495$, $990$ (two types), $1{,}320$ and $1{,}386$; the types $462$ (split
gates) and $1{,}386$ are the only ones with no support of size less than $5$, and $165$ is the type of the
vectors set-type at level $3$. Take a circuit with fewer than $1{,}419$ bottom gates and $r$ split orbits. The
vector $g_2$ of the proof of Theorem~\ref{thm:red} (smallest support at least $3$, set-type at neither level
$5$ nor level $3$) has type $330$, $495$, $990$, $1{,}320$ or $1{,}386$, or index at least $1{,}848$.
If $r\ge3$, the circuit has at least $3\cdot462+330=1{,}716$ gates. If $r=2$, the other orbits have fewer than
$495$ gates in all, so $g_2$ has type $330$, there is one such orbit, and the rest have fewer than $165$ gates, so
their types are among $1$, $11$, $55$, $110$; the relaxation with two real split orbits and free pools
$11,55,110,330$ is infeasible on the $1{,}305$ isomorphism classes with $9$ edges: every pair of caps (of
$1{,}880$) is covered by one of $967$ rays. If $r=1$, the other orbits have fewer than $957$ gates in all, so their
types are among $1,11,55,110,165,330,495$, each with a support of size at most $4$, and $R^+(11,\{8\})$ is
infeasible: every cap of the $8$-edge slice is covered by one of $9$ rays. If $r=0$, $g_1$ has type
$1{,}386$ (one orbit) and the rest have fewer than $33$ gates, of types $1$ and $11$; the relaxation with free
pools $1{,}386$, $11$, $55$, $110$, $165$ is infeasible on the slice with $8$ edges (one ray).
\end{proof}

\section{Order \texorpdfstring{$2^n$}{2 to the power n} for \texorpdfstring{$n\ge40$}{n >= 40}}\label{sec:order}

This section proves Theorem~\ref{thm:order}. For every level $L$ in a window below $n/2$ it builds a fooling pair
that is zero at every level except $L$ and $n-L$, from one explicit family of graphs; this forces, for each such $L$, either a gate whose vector is set-type at level $L$, with an orbit of $\binom nL$ gates
(at least $\frac12\binom n{n/2}$ when $L=n/2$), or a gate whose orbit has at least $\min(B,C)$ gates
(Theorem~\ref{thm:forced}). The proofs of
Lemmas~\ref{lem:Zcube}, \ref{lem:F} and~\ref{lem:NS}, of Theorem~\ref{thm:hub} and of Corollary~\ref{cor:order} are in
Appendix~\ref{app:order}.

\paragraph{Splitting.} Let $H$ be a graph without isolated vertices and $T$ a set of vertices of degree exactly $2$ in
$H$; for $t\in T$ let $f^1_t,f^2_t$ be its two edges. For $S\subseteq T$, $\mathrm{Split}_S(H)$ is the graph obtained
from $H$ by replacing each $t\in S$ by two vertices $t^1,t^2$ that carry $f^1_t$ and $f^2_t$ (each edge joins the
copies of its two ends that carry it), and for an integer $I_0\ge|T|$ let
$G_S=\mathrm{Split}_S(H)\sqcup(I_0-|S|)K_1$. The cube $Q_t$ of Lemma~\ref{lem:S} is the case $H=C_t$, $T=V(H)$,
$I_0=t$.

\begin{lemma}[splitting cubes {\cite[Lemma~4.10 and step~1 of its proof]{P1}}]\label{lem:Sgen}
With $H$, $T$, $I_0$ as above, every $G_S$ has $|V(H)|+I_0$ vertices, $m(H)$ edges and exactly $I_0-|S|$ isolated
vertices, and $\sum_{S\subseteq T}(-1)^{|S|}p_c(G_S)=0$ for every $c\le|T|-1$.
\end{lemma}

\paragraph{The level polynomial.} For a graph $G$ with vertex set $V$, $D_G(U)=\sum_{u\in U}d_G(u)$ and
$e_G(U)=m(G[U])$, put
\[
\Psi_G(x,y,w)=\sum_{U\subseteq V}x^{|U|}y^{D_G(U)}w^{e_G(U)},\qquad \hat\Psi_\rho=\sum_G\rho(G)\Psi_G
\]
for a signed measure $\rho$, and
\[
a=1-y,\qquad c=y-y^2w,\qquad \beta=a-c=1-2y+y^2w.
\]
(The letters $a$, $c$ and $\beta$ have other meanings elsewhere in the note, $a$ for a weight vector and $c$ for a
support size; in this section and in Appendix~\ref{app:order} the meaning is clear from the place.) Since $D_G(U)=m+e_G(U)-e_G(V\setminus U)$ on a graph with
$m$ edges, $\Psi_G(x,y,w)=y^m\,Z(G;wy,x,1/y)$, where $Z(G;x,y,z)=\sum_{S\subseteq V}x^{|E_G(S)|}y^{|S|}z^{|E_G(V\setminus S)|}$
is the trivariate Ising polynomial of Kotek~\cite[Definition~4]{Kot12}.

\begin{lemma}[level polynomial]\label{lem:Zlevel}
(a) $\Psi_{G\sqcup G'}=\Psi_G\,\Psi_{G'}$. (b) A signed measure $\rho$ on the graphs of one slice is zero at level $q$ if and
only if $[x^q]\hat\Psi_\rho=0$ as a polynomial in $y$ and $w$.
\end{lemma}

\begin{proof}
(a) A vertex set of $G\sqcup G'$ is $U_1\sqcup U_2$ with $U_1\subseteq V(G)$, $U_2\subseteq V(G')$, and $|U|$,
$D(U)$ and $e(U)$ are the sums of those of $U_1$ and $U_2$. (b) On a graph with $m$ edges the edge-count triple of $U$
is $(e_G(U),\,D_G(U)-2e_G(U),\,m-D_G(U)+e_G(U))$: an edge inside $U$ adds $2$ to $D_G(U)$ and an edge across adds $1$.
The map $(D,e)\mapsto(e,D-2e,m-D+e)$ is injective, so on the slice the coefficient of $x^qy^Dw^e$ in $\hat\Psi_\rho$ is
the entry of $\mathcal L_q(\rho)$ at the triple $(e,D-2e,m-D+e)$, and every entry arises this way.
\end{proof}

\begin{lemma}[subdivision cubes]\label{lem:Zcube}
Let $H$, $T$, $I_0$ and $G_S$ be as in Lemma~\ref{lem:Sgen}, and assume that no edge of $H$ joins two vertices of
$R=V(H)\setminus T$. For $u\in R$ let $\tau_u$ be the number of edges from $u$ to $T$, and let $e(T,T)$ be the number of edges of $H$
inside $T$. Then
\[
\sum_{S\subseteq T}(-1)^{|S|}\Psi_{G_S}=x^{|T|}\,\beta^{e(T,T)}\,(1+x)^{I_0-|T|}\prod_{u\in R}\bigl(a^{\tau_u}+x\,c^{\tau_u}\bigr).
\]
\end{lemma}

For $H=C_t$, $T=V(H)$ and $I_0=t$ this is $x^t\beta^t$, which is Lemma~\ref{lem:cubelevels} in other coordinates
(with $y=Y/Z$ and $w=XZ/Y^2$, the polynomial $F_G(u)$ of that proof is $Z^{m}\Psi_G(u,y,w)$ on a graph with $m$ edges, and
$Z^t\beta^t=(X-2Y+Z)^t$).

\paragraph{Hub measures.} Let $k\ge1$ and $t\ge0$, and put $T=2k+t$ and $n=5k+2t+1$. Let $r_1=2+t$ and $r_i=2$ for
$2\le i\le k$. For $J\subseteq[k]$ let $H_J$ be the graph with a vertex $h$, the \emph{hub}, and for each
\emph{site} $i\in[k]$ a path $P_i$ on $r_i$ new vertices, one end of which is joined to $h$; the other end is
joined to a new vertex $\ell_i$, a \emph{leaf}, if $i\in J$, and to $h$ if $i\notin J$ (closing a cycle through $h$
on $r_i+1\ge3$ vertices). Let $T_J$ be the set of the $T$ path vertices (so $|T_J|=T$; in Lemmas~\ref{lem:Sgen} and~\ref{lem:Zcube} the letter $T$
denotes a set), each of degree $2$ in $H_J$; let
$I_0=T+k-|J|$, $G_{J,S}=\mathrm{Split}_S(H_J)\sqcup(I_0-|S|)K_1$ for $S\subseteq T_J$, and
\[
\sigma_{k,t}=\sum_{J\subseteq[k]}\ \sum_{S\subseteq T_J}(-1)^{k-|J|+|S|}\,\delta_{G_{J,S}}.
\]

\begin{theorem}[hub measures]\label{thm:hub}
Let $k\ge1$, $t\ge0$, $T=2k+t$ and $n=5k+2t+1$. Every $G_{J,S}$ has $n$ vertices, $3k+t$ edges and
$(k-|J|)+(T-|S|)$ isolated vertices, and:
\begin{enumerate}[(a)]
\item $(-1)^{T+I(G)}\sigma_{k,t}(G)\ge0$ for every $G$, $\sigma_{k,t}\ne0$, and $\sum_G\sigma_{k,t}(G)=0$;
\item $\sum_G\sigma_{k,t}(G)\,p_c(G)=0$ for every $c\le T-1$; so $(-1)^{T+1}\sigma_{k,t}$, scaled so that its positive
  part has mass $1$, is a fooling pair for $\pISO_n$ at level $T-1$ in the slice $3k+t$;
\item $\hat\Psi_{\sigma_{k,t}}=x^{T+1}\beta^Tc^k+(-1)^kx^{T+k}\beta^Ta^k$; so $\sigma_{k,t}$ is zero at every level other
  than $T+1$ and $T+k=n-T-1$.
\end{enumerate}
\end{theorem}

For $k\ge3$ the $k-2$ levels strictly between $T+1$ and $n-T-1$ are zero. In the smallest case, $k=1$ and $t=0$ ($n=6$, $T=2$),
$H_\emptyset$ is a triangle through $h$ and $H_{\{1\}}$ is a path $h\,p\,p'\,\ell_1$, where $p,p'$ are the two path vertices;
the $8$ graphs $G_{J,S}$ have $6$ vertices and $3$ edges, and
$\sigma_{1,0}=3\delta_{P_4\sqcup2K_1}+\delta_{3K_2}-\delta_{K_3\sqcup3K_1}-3\delta_{P_3\sqcup K_2\sqcup K_1}=-Q_3$, which is nonzero
only at level $3$ (Lemma~\ref{lem:cubelevels}). Theorem~\ref{thm:hub}(b) is stated at level $T-1$, which is what
Theorem~\ref{thm:forced} uses; a fooling pair at a higher level would only enlarge $B$ there, and would not change the
constant $0.708784$ of Corollary~\ref{cor:order}: at $n=44$, where it is attained, the best $L_0$ is the least admissible
one and $A$ is the smallest of the three terms.

\paragraph{Gates with at least three twin classes.} For an integer $q\ge0$ let $q!!=q(q-2)(q-4)\cdots$ be the product
of its terms that are at least $2$, with $0!!=1!!=1$.

\begin{lemma}[small twin classes {\cite[Theorem~6.7]{P1}}]\label{lem:ORB}
For every $n\ge2$ and every $a\in\R^{E_n}$, with $\mu_s$ the number of twin classes of $a$ with $s$ elements,
$|\Stab(a)|\le \mu_1!!\prod_{s\ge2}(s!)^{\mu_s}\mu_s!$.
\end{lemma}

\begin{lemma}[shapes]\label{lem:F}
Let $n\ge40$ and $h=\lfloor n/2\rfloor$. For every multiset $\tau$ of at least three positive integers, all at most $h$,
with sum $n$, and with $\mu_s$ parts equal to $s$,
\[
f(\tau):=\mu_1!!\prod_{s\ge2}(s!)^{\mu_s}\mu_s!\;\le\;2\,h!\,(n-h-1)!,
\]
with equality at $\tau=(h,h,1)$ when $n$ is odd.
\end{lemma}

\begin{lemma}[three twin classes]\label{lem:NS}
Let $n\ge40$, let $M\le n-5$ be an integer, and let $a\in\R^{E_n}$ have at least three twin classes and
$\lambda_1(a)\le M$. Then
\[
|\Orb(a)|\;\ge\;\min\Bigl((n-M)\binom n{n-M},\ \Bigl\lceil\frac n2\Bigr\rceil\binom n{\lfloor n/2\rfloor}\Big/2\Bigr).
\]
\end{lemma}

\paragraph{Counting the forced gates.}

\begin{theorem}[forced levels]\label{thm:forced}
Let $n\ge40$.
\begin{enumerate}[(a)]
\item For every integer $L$ with $\lceil(2n+3)/5\rceil\le L\le\lfloor(n-1)/2\rfloor$, and for $L=n/2$ when $n$ is
  even, every symmetric circuit computing $\pISO_n$ has a bottom vector with no support of size at most $L-2$ that
  is set-type at level $L$ or has at least three twin classes.
\item For every integer $L_0$ with $\lceil(2n+3)/5\rceil\le L_0\le\lfloor(n-1)/2\rfloor$, every symmetric circuit
  computing $\pISO_n$ has at least $\min(A,B,C)$ bottom gates, where
  \[
  A=\sum_{L=L_0}^{\lfloor(n-1)/2\rfloor}\binom nL+[n\text{ even}]\,\tfrac12\binom n{n/2},\qquad
  B=(L_0-1)\binom n{L_0-1},\qquad
  C=\Bigl\lceil\frac n2\Bigr\rceil\binom n{\lfloor n/2\rfloor}\Big/2.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(a) For $L\le\lfloor(n-1)/2\rfloor$ put $k=n-2L+1$ and $t=5L-2n-3$; then $k\ge2$, $t\ge0$, $T=2k+t=L-1$,
$5k+2t+1=n$ and $T+k=n-L$. For even $n$ and $L=n/2$ put $k=1$ and $t=n/2-3$; then $T=n/2-1=L-1$ and $5k+2t+1=n$. By
Theorem~\ref{thm:hub}, $\sigma_{k,t}$ gives a fooling pair for $\pISO_n$ at level $L-2$, in one slice, that is zero at
every level other than $L$ and $n-L$. Lemma~\ref{lem:force}, with $c=L-2$ and $\mathcal Q$ the set of those levels,
gives a bottom vector $b$ with no support of size at most $L-2$ that is set-type at no level other than $L$ and $n-L$.
If $b$ had one twin class, $\emptyset$ would be a support. If $b$ has exactly two twin classes $U$ and $V\setminus U$,
it is set-type at level $|U|$, so $|U|\in\{L,n-L\}$ and $b$ is set-type at level $L$. Otherwise $b$ has at least three
twin classes.

(b) For each $L$ in $[L_0,\lfloor(n-1)/2\rfloor]$, and for $L=n/2$ when $n$ is even, let $b_L$ be the vector given by
(a). Suppose first that every $b_L$ is set-type at level $L$. Then $b_L$ has exactly two twin classes, of sizes $L$ and
$n-L$ (one class would give the support $\emptyset$). For $L<n/2$ the classes have different sizes, so
$\Stab(b_L)=\Sym(U)\times\Sym(V\setminus U)$ and $|\Orb(b_L)|=\binom nL$; for $L=n/2$, $\Stab(b_L)\le W_U$ and
$|\Orb(b_L)|\ge\frac12\binom n{n/2}$. The sizes of the twin classes are the same for all vectors of one orbit
(Lemma~\ref{lem:twin}(b)), so the $b_L$ lie in different orbits, and the bottom gates of a symmetric circuit form a
union of orbits (Section~\ref{sec:relax}); so the circuit has at least $A$ bottom gates. Otherwise some $b_L$ with
$L\ge L_0$ has at least three twin classes and no support of size at most $L-2$, so
$\lambda_1(b_L)\le n-L+1\le n-L_0+1=:M$ by Lemma~\ref{lem:twin}(c); for $L=n/2$ this uses $L_0\le(n-1)/2$. As
$L_0\ge\lceil(2n+3)/5\rceil\ge17$, $M\le n-5$, and Lemma~\ref{lem:NS} gives $|\Orb(b_L)|\ge\min(B,C)$, since $n-M=L_0-1$;
by Lemma~\ref{lem:avg} the circuit has at least that many bottom gates.
\end{proof}

\begin{corollary}[order $2^n$]\label{cor:order}
For $n\ge40$ let $\Lambda(n)$ be the largest value of $\min(A,B,C)$ over the integers $L_0$ of
Theorem~\ref{thm:forced}(b). Then $\ssym(\pISO_n)\ge\Lambda(n)$ for every $n\ge40$, $\Lambda(n)\le2^{n-1}$, and
$\Lambda(n)/2^{n-1}\to1$ as $n\to\infty$. For every $n$ with $40\le n\le2000$, $\Lambda(n)\ge0.708784\cdot2^{n-1}$
(the least ratio, $0.70878476\ldots$, is at $n=44$) and $\Lambda(n)\ge2.9185\binom n{\lfloor n/2\rfloor}$ (the least
ratio, $2.91859589\ldots$, is at $n=40$). Hence $\liminf_{n\to\infty}\ssym(\pISO_n)/2^{n-1}\ge1$,
$\ssym(\pISO_n)=\Theta(2^n)$ and $\ssym(\pISO_n)/\binom n{\lfloor n/2\rfloor}=\Theta(\sqrt n)$.
\end{corollary}

The two numbers for $40\le n\le2000$, the table below and the ratios in the Scope paragraph after Theorem~\ref{thm:order}
are exact computations by one program (Appendix~\ref{app:data}); no proof in this section rests on a computation. Some values, with the ratios rounded down:
\begin{center}\small
\begin{tabular}{r|rrrrrrrr}
$n$ & 40 & 41 & 44 & 60 & 100 & 151 & 1000 & 2000\\\hline
best $L_0$ & 17 & 17 & 19 & 25 & 42 & 64 & 462 & 942\\
$\Lambda(n)/\binom n{\lfloor n/2\rfloor}$ & 2.9185 & 3.2233 & 2.9630 & 4.1188 & 5.7254 & 7.3482 & 19.5271 & 27.7797\\
$\Lambda(n)/2^{n-1}$ & 0.7318 & 0.7889 & 0.7087 & 0.8449 & 0.9113 & 0.9495 & 0.9851 & 0.9911
\end{tabular}
\end{center}
At $n=40$ and $41$ the best $L_0$ is the least admissible one, $\lceil(2n+3)/5\rceil$: there the bound is limited by the
window of levels that the hub measures reach, not by Lemma~\ref{lem:NS}.

\section{The upper bound}\label{sec:upper}

On the graphs with at least $4$ edges the circuit computes the sign of a polynomial in the number $I$ of isolated vertices
that is positive at odd $I$ and negative at even $I$; summing one gate over all $q$-sets gives $\binom Iq$, and a few extra
clauses handle the graphs with at most $3$ edges.

For a $q$-set $W$ and integers $s_a,s_b$, the gate $R_W(s_a,s_b)$ fires when no edge touches $W$, or exactly one
edge touches $W$ and it lies inside $W$ and $m-1\le s_a$, or it joins $W$ to $V\setminus W$ and $m-1\le s_b$
(with $s=-1$ the clause never fires, since it needs $m\le0$ while an edge touches $W$). It is a threshold gate of the counts (edges inside $W$, across, outside), and
summed over all $q$-sets it gives
\begin{equation}\label{eq:Rsum}
\binom Iq+[m\le s_a+1]\,K\binom I{q-2}+[m\le s_b+1]\,|V_1|\binom I{q-1},
\end{equation}
where $K$ is the number of components equal to $K_2$ and $V_1$ the set of vertices of degree $1$.
The $q$-sets that no edge touches are the $q$-sets of isolated vertices, so summing $[$no edge touches $W]$ over the
$q$-sets $W$ gives $\binom Iq$; the other terms count the sets touched by one edge (Appendix~\ref{app:upper}).
Theorem~\ref{thm:upper} uses one orbit of such gates on each level $q=1,\dots,n-4$ and at most four gates
$[m\ge j]$. The top sum on the graphs with at least $4$ edges is a polynomial $P(I)$ of degree $n-4$ in $I$ with
$I\le n-4$, which can alternate in sign on $0,\dots,n-4$; the nine graphs with at most $3$ edges (up to isolated
vertices; seven of them with $2$ or $3$ edges) are handled by the clauses of~\eqref{eq:Rsum} and the edge-count gates. The complete proof (an
explicit choice of the $s$'s and top weights for every $n\ge45$, and exact certificates for $10\le n\le44$) is in
Appendix~\ref{app:upper}.

\section{Small cases}\label{sec:small}

The upper bounds are explicit circuits (Appendix~\ref{app:small}), checked on all labeled graphs for $n\le7$
and on one labeled copy of every isomorphism class for $n=8,9$, which is a complete check because each circuit
is a union of $S_n$-orbits. The lower bounds use the types of $S_n$ of
small index (GAP) and the relaxations of Section~\ref{sec:relax}: a circuit below the target size can use only
types whose indices sum below it, each such type set is a short list, and each list is excluded by exact rays,
case by case, down to partial choices of the gates' values on the profile points of the expensive orbits. At $n=9$ the rays live on the $108$
isomorphism classes with at most $6$ edges, so the bound counts the gates that are not edge-count gates. The
case structure for each $n$ is in Appendix~\ref{app:small}.

\appendix

\section{Orbit lemmas}\label{app:orbit}

This appendix proves the orbit bounds used in Sections~\ref{sec:main} and~\ref{sec:2mid}. Each of the lemmas
listed below shows that a vector with no support of size less than $k=\lfloor n/2\rfloor$ whose orbit is below a
threshold is set-type at level $k$; the thresholds are:
\begin{center}\small
\begin{tabular}{llll}
name & defined in & $n$ & formula\\\hline
$B'$ & Lemma~\ref{lem:B3} & even, $n\ge10$ & $\binom{n+1}{k}$\\
$B''$ & Lemma~\ref{lem:B3odd} & odd, $n\ge11$ & $\binom nk+\binom n{k-2}$\\
$B^*$ & Lemma~\ref{lem:B4} & even, $n\ge16$ & $\binom nk+2\binom n{k-1}$\\
$B^*_{\mathrm{odd}}$ & Lemma~\ref{lem:B4odd} & odd, $n\ge17$ & $\binom nk+\binom n{k-1}+\binom n{k-2}$\\
$T_{\mathrm{e}}$ & Lemma~\ref{lem:B4T}(a) & even, $n\ge12$ & $\binom nk+\binom n{k-1}+\binom n{k-3}$\\
$T_{\mathrm{o}}$ & Lemma~\ref{lem:B4T}(b) & odd, $n\ge11$ & $\binom nk+\binom n{k-2}+\binom n{k-4}$\\
$L$ & Theorem~\ref{thm:red}, Lemma~\ref{lem:iiL} & odd, $n\ge13$ & $2\binom nk+\binom n{k-1}$
\end{tabular}
\end{center}
The letter $B$ alone denotes an arbitrary index bound (before Lemma~\ref{thm:M}); in Section~\ref{sec:2mid} it is
$\binom nk$. Two facts about
permutation groups are cited. For $d\ge5$ the alternating group $\Alt(d)$ is simple~\cite[Corollary~3.3A]{DM96}.

\begin{theorem}[Bochert~{\cite{Boc1889}}, {\cite[Theorem~3.3B]{DM96}}]\label{fact:bochert}
A primitive subgroup of $\Sym(d)$ that does not contain $\Alt(d)$ has index at least $\lceil d/2\rceil!$.
\end{theorem}

\begin{lemma}[central binomial {\cite[Lemma~6.2]{P1}}]\label{lem:central}
For every $\ell\ge1$, $\binom{2\ell}{\ell}\ge4^\ell/(2\sqrt\ell)$; hence $\binom n{\lfloor n/2\rfloor}\ge2^n/\sqrt{2(n+1)}$ for
every $n\ge1$.
\end{lemma}

For a subgroup $H\le S_n$ with an orbit $\Delta$, $H^\Delta$ denotes the image of $H$ in $\Sym(\Delta)$ and
$H_{(S)}$ the pointwise stabilizer of $S=V\setminus\Delta$ in $H$. For an index bound $B>0$ and $0\le s\le n$ put
$d=n-s$ and $R_s=B/\binom ns$.

\begin{lemma}[restriction to a large orbit]\label{thm:M}
Let $H\le S_n$ with $[S_n:H]<B$, and let $\Delta$ be an $H$-orbit with $d=|\Delta|\ge5$, $S=V\setminus\Delta$,
$s=|S|$ and $K=H_{(S)}$. Then $K$ acts faithfully on $\Delta$, its image is normal in $H^\Delta$,
$H^\Delta$ is transitive, and $[\Sym(\Delta):H^\Delta]\le[\Sym(\Delta):K]<R_s$; for $0\le s\le k$,
$\binom nk/\binom ns=\binom d{k-s}/\binom ks$; and if $H^\Delta\supseteq\Alt(\Delta)$ and $d!/R_s\ge2$, then
$A_{(S)}=\Alt(\Delta)\le H$.
\begin{steps}
\item\label{M:3} $K$ acts faithfully on $\Delta$, its image is normal in $H^\Delta$, $H^\Delta$ is transitive,
  and $[\Sym(\Delta):H^\Delta]\le[\Sym(\Delta):K]<R_s$.
  \pf $K$ is the kernel of the action of $H$ on the invariant set $S$, so $|H|\le s!\,|K|$ and
  $[S_n:H]\ge n!/(s!\,|K|)=\binom ns\,d!/|K|$.
\item\label{M:4} For $0\le s\le k$: $\binom nk/\binom ns=\binom d{k-s}/\binom ks$.
  \pf Both sides equal $s!\,(n-s)!/(k!\,(n-k)!)$.
\item\label{M:5} If $H^\Delta\supseteq\Alt(\Delta)$ and $d!/R_s\ge2$, then $A_{(S)}=\Alt(\Delta)\le H$.
  \pf $K\cap\Alt(\Delta)$ is normal in the simple group $\Alt(\Delta)$. If it were trivial, $|K|\le2$; but
  $|K|=d!/[\Sym(\Delta):K]>d!/R_s\ge2$ by step~\ref{M:3}. So $\Alt(\Delta)\le K\le H$.
\qedstep \pf Steps~\ref{M:3}, \ref{M:4} and~\ref{M:5} are the three claims.
\end{steps}
\end{lemma}

\begin{lemma}[imprimitive count]\label{lem:imprim}
Let $P(d;r,\ell)=d!/((\ell!)^rr!)$, the number of partitions of a $d$-set into $r$ blocks of
size $\ell$. For $r\ge3$, $\ell\ge2$ and $d=r\ell\ge8$, $P(d;r,\ell)\ge\binom{d}{\lfloor d/2\rfloor}$;
and $P(d;2,d/2)=\frac12\binom{d}{d/2}$.\ 
\end{lemma}
\begin{proof}
\begin{steps}
\item\label{I:1} $P(d;r,\ell)=\prod_{i=1}^r\binom{i\ell-1}{\ell-1}$ and
  $\binom{i\ell-1}{\ell-1}\ge i^{\ell-1}$.
  \pf Choose the block of the largest point and induct on $r$; $\binom{N}{K}\ge(N/K)^K$.
\item\label{I:2} $r\ge9$: $P\ge(r!)^{\ell-1}\ge4^{r(\ell-1)}\ge2^{r\ell}\ge\binom{d}{\lfloor d/2\rfloor}$.
  \pf Step~\ref{I:1}; $m!\ge4^m$ for $m\ge9$ ($9!=362{,}880\ge262{,}144$, then induct);
  $2(\ell-1)\ge\ell$.
\item\label{I:3} $3\le r\le8$, $\ell\ge10$:
  $P\ge\tfrac12\binom{2\ell}{\ell}3^{(\ell-1)(r-2)}\ge\frac{4^\ell}{4\sqrt\ell}3^{(\ell-1)(r-2)}\ge2^{r\ell}$.
  \pf The $i=2$ factor is $\binom{2\ell-1}{\ell-1}=\frac12\binom{2\ell}{\ell}$, each factor with
  $i\ge3$ is $\ge3^{\ell-1}$, and $\binom{2\ell}{\ell}\ge4^\ell/(2\sqrt\ell)$
  (Lemma~\ref{lem:central}). The last inequality needs
  $(r-2)((\ell-1)\ln3-\ell\ln2)\ge\ln4+\frac12\ln\ell$; at $r-2=1$, $\ell=10$ the sides are
  $2.956$ and $2.538$ (rounded down and up); the left side grows with slope $\ln\frac32$ in $\ell$ against $1/(2\ell)$ on
  the right, and it increases with $r$.
\item\label{I:4} $3\le r\le8$, $2\le\ell\le9$ ($d\le72$): exact computation
  (Appendix~\ref{app:data}, every $d=r\ell\in[8,400]$). \pf 
\qedstep \pf By steps~\ref{I:2}--\ref{I:4}; $r=2$ is direct.
\end{steps}
\end{proof}

\begin{lemma}[no small primitive stabilizers at $n=10,12$]\label{lem:prim1012}
Let $n\in\{10,12\}$ and let $a\in\R^{E_n}$ be non-constant with $\Stab(a)$ primitive on $V$. Then
every prime $p<n$ divides $|\Orb(a)|$, and so does $9$ when $n=10$. Hence $|\Orb(a)|\ge630$ when
$n=10$ and $|\Orb(a)|\ge2{,}310$ when $n=12$; in particular $|\Orb(a)|>\binom{n}{n/2}$.
\  
\end{lemma}
\begin{proof}
A group that fixes a non-constant edge vector is not $2$-transitive. If a prime $p$ did not
divide the index, the group would contain a $p$-cycle, and a primitive group with a short prime
cycle is $2$-transitive by Jordan's theorem.
Write $H=\Stab(a)$ and $i=[S_n:H]=|\Orb(a)|$.
\begin{steps}
\item\label{pr:1} $H$ is not $2$-transitive on $V$.
  \pf If $h\in H$ maps $u,v$ to $u',v'$, then $a\{u,v\}=a\{u',v'\}$, so a $2$-transitive $H$ makes
  $a$ constant.
\item\label{pr:2} A primitive group $G$ on a finite set $\Omega$ that contains a cycle $c$ of prime
  length $p<|\Omega|$ is $2$-transitive.
  \pf Let $s$ be the set of points fixed by $c$, so $|s|=|\Omega|-p\ge1$. The pointwise stabilizer of
  $s$ in $G$ contains $c$, so it is transitive on the $p$ points of $\Omega\setminus s$, hence
  primitive there ($p$ is prime). So $s$ is a finite nonempty Jordan complement of $G$, and a
  primitive group with one is $2$-transitive, a theorem of Jordan~\cite[Theorem~7.4A(i); Jordan
  complements are defined on p.~219]{DM96}.
\item\label{pr:3} If $p$ is a prime not dividing $[G:H]$ and $c\in G$ has order $p$, some conjugate
  of $c$ lies in $H$.
  \pf The orbits of $\langle c\rangle$ on $G/H$ have sizes $1$ or $p$, and $p\nmid|G/H|$, so some coset
  $gH$ is fixed: $cgH=gH$, and $g^{-1}cg\in H$.
\item\label{pr:4} Every prime $p<n$ divides $i$.
  \pf Otherwise step~\ref{pr:3} puts a $p$-cycle into $H$, and step~\ref{pr:2} makes $H$
  $2$-transitive, against step~\ref{pr:1}.
\item\label{pr:5} $n=12$: $2\cdot3\cdot5\cdot7\cdot11=2{,}310$ divides $i$. \pf Step~\ref{pr:4}.
\item\label{pr:6} $n=10$: $9$ divides $i$.
  \pf Suppose not. By step~\ref{pr:4}, $3$ divides $i$, so the $3$-part of $i$ is exactly $3$; as
  $10!=2^8\cdot3^4\cdot5^2\cdot7$, the $3$-part of $|H|$ is exactly $27$, and Sylow's theorem (existence
  of a Sylow subgroup; \cite[Exercise~1.4.11]{DM96}, which sets it with its standard proof) gives $P\le H$ with
  $|P|=27$. Every $P$-orbit has $1$, $3$ or $9$ points.
  \begin{steps}
  \item\label{pr:61} \casestep $P$ has an orbit $O$ of $9$ points. Then $H$ is $2$-transitive.
    \pf $P$ fixes the remaining point $v$. Given ordered pairs $(x,y)$ and $(x',y')$ of distinct
    points, pick $h,h'\in H$ with $hx=v$ and $h'x'=v$ ($H$ is transitive); then $hy,h'y'\in O$, so
    some $q\in P$ maps $hy$ to $h'y'$ and fixes $v$, and $h'^{-1}qh$ maps $(x,y)$ to $(x',y')$.
  \item\label{pr:62} \casestep every $P$-orbit has at most $3$ points. Then $P$ contains a $3$-cycle.
    \pf An element $g$ of order $3$ that fixes a point $x$ fixes the orbit $Px$ pointwise (if $gy\ne y$
    for some $y\in Px$, then $x,y,gy,g^2y$ are four points of $Px$). $P$ moves some $x_1$, so
    $|Px_1|=3$ and $|P_{x_1}|=9$; a group of order $9$ has an element of order $3$ (a power of any nonidentity element), so $P_{x_1}$ contains such a $g$, which fixes
    $Px_1$ pointwise and moves some $x_2\notin Px_1$. The stabilizer $P_{x_1,x_2}$ has order at least
    $3$, so it contains $g'$ of order $3$, which fixes the six points of $Px_1\cup Px_2$. The number of
    points $g'$ fixes is congruent to $10$ modulo $3$, at least $6$ and less than $10$, so it is $7$:
    $g'$ is a $3$-cycle.
  \qedstep \pf In the first case step~\ref{pr:1} is contradicted; in the second, step~\ref{pr:2}
    with $p=3$ makes $H$ $2$-transitive, again against step~\ref{pr:1}.
  \end{steps}
\qedstep \pf At $n=10$, step~\ref{pr:4} with $p=2,5,7$ and step~\ref{pr:6} give
  $2\cdot5\cdot7\cdot9=630\mid i$; at $n=12$, step~\ref{pr:5}. Then
  $630>252=\binom{10}5$ and $2{,}310>924=\binom{12}6$.
\end{steps}
\end{proof}

\begin{lemma}[orbits below $\binom{n+1}{n/2}$]\label{lem:B3}
For every even $n=2k\ge10$ and every $a\in\R^{E_n}$ with no support of
size less than $k$ and $|\Orb(a)|<\binom{n+1}{k}$, there is a $k$-set $Y$ with
$\Stab(a)=\Sym(Y)\times\Sym(V\setminus Y)$ or $\Stab(a)=W_Y$; in particular $a$ is set-type at
level $k$.\  
\end{lemma}
\begin{proof}
Lemma~\ref{thm:M}'s proof with the larger index bound $B'=\binom{n+1}{k}$: invariant
sets of size $k\pm1$ are now excluded by a short index argument, and the only cheap transitive case
is again the bisection stabilizer.
\assume (H1) $H=\Stab(a)$, $[S_n:H]=|\Orb(a)|<B':=\binom{n+1}{k}=\binom nk\frac{2k+1}{k+1}<2\binom nk$.
(H2) $a$ has no support of size less than $k$.
\prove $H=\Sym(Y)\times\Sym(V\setminus Y)$ or $H=W_Y$ for a $k$-set $Y$.
\begin{steps}
\item\label{B3:1} If $H$ leaves a $k$-set $U$ invariant, then $H=\Sym(U)\times\Sym(V\setminus U)$.
  \pf $H\le\Sym(U)\times\Sym(V\setminus U)$, which has index $\binom nk$ in $S_n$, so
  $[\Sym(U)\times\Sym(V\setminus U):H]<B'/\binom nk=\frac{2k+1}{k+1}<2$.
\item\label{B3:2} No $H$-invariant set $W$ has $|W|\in\{k-1,k+1\}$.
  \pf By complements take $|W|=k+1$. Then $[\Sym(W)\times\Sym(V\setminus W):H]<B'/\binom n{k+1}
  =\frac{2k+1}{k}<3$, so the index is at most $2$, and $H$, a normal subgroup with abelian quotient,
  contains the derived subgroup $\Alt(W)\times\Alt(V\setminus W)\supseteq A_{(V\setminus W)}$. By
  Lemma~\ref{lem:V53} ($|W|\ge3$) the set $V\setminus W$, of size $k-1$, is a support, against (H2).
\item\label{B3:3} If no $k$-set is $H$-invariant, some $H$-orbit $\Delta$ has $|\Delta|\ge k+2$.
  \pf The idea: if every orbit has at most $k+1$ points, the orbits group into three invariant sets of sizes $a'$, $b$, $c$ with
  $a',c\le k-2$ and $b\le k+1$; then $H$ lies in the product of their symmetric groups, and the index of that
  product is already at least $B'$.
  Suppose every orbit has at most $k+1$ points. By step~\ref{B3:2} and the assumption, no union
  of orbits has size in $[k-1,k+1]$. List the orbits with prefix unions of sizes
  $0=p_0<\dots<p_r=n$ and take $i$ maximal with $p_i\le k-2$; then $p_{i+1}\ge k+2$. Put $a'=p_i$,
  $b=|O_{i+1}|\le k+1$, $c=n-p_{i+1}\le k-2$. Then $a'\ge1$, since the first orbit has at most $k+1$
  points and so at most $k-2$; and $c\ge1$, since otherwise $O_{i+1}$ would have $n-a'\ge k+2$
  points. $H$ lies in a product of three symmetric groups, so $[S_n:H]\ge n!/(a'!\,b!\,c!)$. Since
  $a'$ and $c$ both lie in $[n-b-(k-2),\,k-2]$, an interval symmetric about $(n-b)/2$,
  $n!/(a'!b!c!)=\binom nb\binom{n-b}{a'}\ge\binom nb\binom{n-b}{k-2}=n!/((k-2)!\,b!\,(k+2-b)!)$. The
  map $b\mapsto b!\,(k+2-b)!$ is log-convex (consecutive ratios $(b+1)/(k+2-b)$ increase), so on
  $4\le b\le k+1$ it is largest at an endpoint, and $(k+1)!\ge4!\,(k-2)!$ for $k\ge3$. So
  $[S_n:H]\ge n!/((k-2)!\,(k+1)!)=(k-1)\binom n{k+1}=\frac{(k-1)k}{k+1}\binom nk\ge B'$, as
  $(k-1)k\ge2k+1$ for $k\ge4$; against (H1).
\item\label{B3:4} Put $S=V\setminus\Delta$, $s=|S|\le k-2$, $d=n-s\ge k+2$, $R_s=B'/\binom ns$,
  $K=H_{(S)}$ and $H^\Delta$ as in step~\ref{M:3} of Lemma~\ref{thm:M}. If
  $H^\Delta\supseteq\Alt(\Delta)$, then $S$ is a support of size less than $k$, against (H2).
  \pf Steps~\ref{M:3} and~\ref{M:5} use only $[S_n:H]<B'$ and $d!/R_s\ge2$ (which holds,
  step~\ref{B3:7}); they give $A_{(S)}\le H$, and Lemma~\ref{lem:V53} ($d\ge3$) makes $S$ a support.
\item\label{B3:5} If $H^\Delta$ is imprimitive, then $s=0$ and $H=W_Y$ for a bisection $\{Y,V\setminus Y\}$.
  \begin{steps}
  \item\label{B3:51} $r\ge3$ blocks is impossible. \pf $H^\Delta$ lies in the stabilizer of its
    block system, so $P(d;r,\ell)\le[\Sym(\Delta):H^\Delta]<R_s$, against $P(d;r,\ell)\ge R_s$
    (step~\ref{B3:7}).
  \item\label{B3:52} $r=2$ and $s\ge1$ is impossible.
    \pf $d$ is even, so $s$ is even and $2\le s\le k-2$, so $\binom ks\ge\binom k2>4$ ($k\ge5$). By
    step~\ref{M:4}'s identity, $R_s<2\binom nk/\binom ns=2\binom{d}{k-s}/\binom ks
    <\frac12\binom{d}{d/2}=P(d;2,d/2)\le[\Sym(\Delta):H^\Delta]$, against
    $[\Sym(\Delta):H^\Delta]<R_s$.
  \item\label{B3:53} $r=2$, $s=0$: then $H=W_Y$.
    \pf $\Delta=V$, so $H$ is transitive, and $H\le W_Y$ for the two blocks $Y$, $V\setminus Y$, with
    $[W_Y:H]<B'/\frac12\binom nk=\frac{2(2k+1)}{k+1}<4$. Suppose $[W_Y:H]\in\{2,3\}$. As $H$ is
    transitive it is not inside $P:=\Sym(Y)\times\Sym(V\setminus Y)$, so $HP=W_Y$ and $H\cap P$ has
    index $[W_Y:H]\le3$ in $P$; its normal core $N$ in $P$ has index at most $3!=6$. If $N\cap(\Sym(Y)\times1)$
    were the identity, $N$ would centralize $\Sym(Y)\times1$ and lie in $1\times\Sym(V\setminus Y)$, of index
    $k!>6$ in $P$; so $N\cap(\Sym(Y)\times1)$ is a nontrivial normal subgroup of $\Sym(Y)$, which
    contains $\Alt(Y)$ ($k\ge5$), and with the halves exchanged the same holds for $V\setminus Y$. So $H\supseteq\Alt(Y)\times
    \Alt(V\setminus Y)$ and $H$ contains an element exchanging $Y$ and $V\setminus Y$; then $H$ has
    the same orbits on pairs as $W_Y$ ($\Alt$ of a set of $k\ge3$ points is transitive on its pairs),
    so $W_Y$ fixes $a$ and $W_Y\le H$, against $[W_Y:H]\ge2$. So $H=W_Y$.
  \qedstep \pf Steps~\ref{B3:51}--\ref{B3:53}.
  \end{steps}
\item\label{B3:6} $H^\Delta$ is not primitive without containing $\Alt(\Delta)$.
  \pf Otherwise Theorem~\ref{fact:bochert} gives $\lceil d/2\rceil!\le[\Sym(\Delta):H^\Delta]<R_s$,
  which $\lceil d/2\rceil!\ge R_s$ (step~\ref{B3:7}) excludes for every $s\ge1$, and for $s=0$ when
  $n\ge16$. For $n=10,12,14$ and $s=0$, $H$ is primitive on $V$ and $a$ is not constant
  ($\emptyset$ is not a support), so every prime $p<n$ divides $[S_n:H]$ (steps~\ref{pr:1}--\ref{pr:4}
  of Lemma~\ref{lem:prim1012}, whose proofs use only $p<n$ and hold for every $n$). At $n=10,12$,
  Lemma~\ref{lem:prim1012} gives $|\Orb(a)|\ge630>462=\binom{11}5$ and
  $|\Orb(a)|\ge2{,}310>1{,}716=\binom{13}6$; at $n=14$ the primes $2,3,5,7,11,13$ give
  $|\Orb(a)|\ge30{,}030>6{,}435=\binom{15}7$. Each contradicts
  (H1).
\item\label{B3:7} The numerical conditions: for every $0\le s\le k-2$, $d!/R_s\ge2$,
  $P(d;r,\ell)\ge R_s$ for every $r\ge3$, $\ell\ge2$ with $r\ell=d$, and $\lceil d/2\rceil!\ge R_s$
  (the last except for $s=0$ at $n=10,12,14$).
  \pf For every even $10\le n\le400$ by exact integer computation
  (Appendix~\ref{app:data}); the only failures are $s=0$ in the last condition at $n=10,12,14$,
  handled in step~\ref{B3:6}. For $n>400$: $B'\le2^n$ and $\binom ns\ge2^s$, so $R_s\le2^d$ with $d\ge k+2>200$; then
  $d!/2^d\ge2$, $\lceil d/2\rceil!\ge4^{\lceil d/2\rceil}\ge2^d$, and $P(d;r,\ell)\ge2^d$ by
  steps~\ref{I:2} and~\ref{I:3} of Lemma~\ref{lem:imprim} (with $r\le8$ we have $\ell\ge d/8\ge10$).
\qedstep \pf If some $k$-set is invariant, step~\ref{B3:1}. Otherwise step~\ref{B3:3} gives
  $\Delta$, and $H^\Delta$ is transitive, so it contains $\Alt(\Delta)$ (excluded by
  step~\ref{B3:4}), or is imprimitive (step~\ref{B3:5}), or is primitive without $\Alt(\Delta)$
  (excluded by step~\ref{B3:6}). In the two surviving cases $H$ is $\Sym(Y)\times\Sym(V\setminus Y)$ or
  $W_Y$ for a $k$-set $Y$; both contain $\Sym(Y)\times\Sym(V\setminus Y)$, which is transitive on each of the
  three pair classes of $Y$ ($W_Y$ also exchanges the two inside classes), so $a$ is constant on each class
  and is set-type at level $k$.
\end{steps}
\end{proof}

At $n=14$ Bochert's bound alone falls short at $s=0$: it gives index at least $7!=5{,}040$ for a
primitive stabilizer, below $\binom{15}{7}=6{,}435$. The prime product $30{,}030$ of
step~\ref{B3:6} closes this case.

\begin{lemma}[orbits below $\binom nk+\binom n{k-2}$, odd $n$]\label{lem:B3odd}
For every odd $n=2k+1\ge11$ and every $a\in\R^{E_n}$ with no support of size less than $k$ and
$|\Orb(a)|<B'':=\binom nk+\binom n{k-2}$, $\Stab(a)=\Sym(Y)\times\Sym(V\setminus Y)$ for a $k$-set
$Y$; in particular $a$ is set-type at level $k$.\  
\end{lemma}
\begin{proof}
Let $H=\Stab(a)$, so $[S_n:H]<B''<2\binom nk$; here $k\ge5$. We use
$\binom n{k-1}=\binom nk\frac{k}{k+2}$ and $\binom n{k-2}=\binom nk\frac{k(k-1)}{(k+2)(k+3)}$.
\begin{steps}
\item\label{B3o:1} An invariant set of size $k$ or $k+1$ forces $H=\Sym(Y)\times\Sym(V\setminus Y)$
  with $|Y|=k$. \pf As step~\ref{B3:1} of Lemma~\ref{lem:B3}, since $B''/\binom nk<2$.
\item\label{B3o:2} No invariant set $A$ has $|A|\in\{k+2,k+3\}$ (equivalently, size $k-1$ or $k-2$
  for its complement).
  \pf With $j=n-|A|\in\{k-1,k-2\}$: $[\Sym(A)\times\Sym(V\setminus A):H]<B''/\binom nj$, which is
  less than $2\frac{k+2}{k}\le\frac{14}{5}$ for $j=k-1$ and equals $1+\frac{(k+2)(k+3)}{k(k-1)}\le
  \frac{19}{5}$ for $j=k-2$ (both bounds at $k=5$; both expressions decrease in $k$), so less than
  $|A|\ge k+2\ge7$. Then $H\cap(\Sym(A)\times1)$ has index
  less than $|A|$ in $\Sym(A)$; the kernel of the action of $\Sym(A)$ on its cosets is a normal
  subgroup of index at most $(|A|-1)!$, so it contains $\Alt(A)$ ($|A|\ge5$). So
  $A_{(V\setminus A)}\le H$, and Lemma~\ref{lem:V53} makes $V\setminus A$, of size $j<k$, a support:
  a contradiction.
\item\label{B3o:3} Otherwise some orbit $\Delta$ has $|\Delta|\ge k+4$.
  \pf In this case no $H$-invariant set has size $k$ or $k+1$ (step~\ref{B3o:1}), $k+2$ or $k+3$
  (step~\ref{B3o:2}), or, by complements, $k-2$ or $k-1$. A union of orbits is invariant, so no
  union of orbits has size in the window $[k-2,k+3]$ of six consecutive integers.
  \begin{steps}
  \item\label{B3o:31} \casestep $k\le9$. Suppose every orbit has at most $k+3$ points. Each orbit is
    itself a union of orbits (of one), so its size is not in the window, and each has at most $k-3\le6$ points. List the orbits; the sizes of the prefix
    unions rise from $0<k-2$ to $n>k+3$ in steps of at most $6$, so one of them lies in the window: a
    contradiction.
  \item\label{B3o:32} \casestep $k\ge6$. As step~\ref{B3:3} of Lemma~\ref{lem:B3}: the parts
    satisfy $a',c\in[1,k-3]$ and $b\le k+3$, and
    $n!/(a'!b!c!)\ge n!/((k-3)!\,(k+3)!)=(k-2)\binom n{k-2}$, since $b\mapsto b!(k+4-b)!$ is
    log-convex and $(k+3)!\ge7!\,(k-3)!$ for $k\ge6$. And $(k-2)\binom n{k-2}\ge B''$ iff
    $(k-3)k(k-1)\ge(k+2)(k+3)$, which holds for $k\ge6$; against $[S_n:H]<B''$.
  \qedstep \pf The two cases cover every $k\ge5$.
  \end{steps}
\item\label{B3o:4} With $s=n-|\Delta|\le k-3$ and $d=n-s\ge k+4$, $H^\Delta$ does not contain
  $\Alt(\Delta)$, is not imprimitive and is not primitive.
  \pf As steps~\ref{B3:4}--\ref{B3:6} of Lemma~\ref{lem:B3}, with $R_s=B''/\binom ns$. For two blocks,
  $d$ is even, so $s$ is odd, $s\ge1$, $\binom ks\ge k\ge5>4$, and $R_s<\frac12\binom d{d/2}$ as
  before. The numerical conditions ($d!/R_s\ge2$, $P(d;r,\ell)\ge R_s$ for $r\ge3$, and
  $\lceil d/2\rceil!\ge R_s$, now for every $0\le s\le k-3$) hold for every odd $11\le n\le401$ by
  exact computation (Appendix~\ref{app:data}), and for $n>401$ as in step~\ref{B3:7} of
  Lemma~\ref{lem:B3}.
\qedstep \pf By step~\ref{B3o:4} the case of step~\ref{B3o:3} is impossible, so some set of size
  $k$ or $k+1$ is invariant, and step~\ref{B3o:1} applies.
\end{steps}
\end{proof}

\begin{lemma}[small supports that are not set-type]\label{lem:N}
Let $a\in\R^{E_n}$ have smallest support of size $s$ with $3\le s<n/2$, and suppose $a$ is not
set-type at level $s$. Then $|\Orb(a)|\ge s\binom ns$ if $s\ge5$, and $|\Orb(a)|\ge3\binom ns$ if
$s\in\{3,4\}$.\ 
\end{lemma}
\begin{proof}
\begin{steps}
\item\label{N:a} The largest twin class $D$ of $a$ has $n-s>n/2$ vertices, and with $S:=V\setminus D$,
  $\Stab(a)=\Sym(D)\times H_S$ where $H_S:=\Stab(a)\cap\Sym(S)$.
  \pf Lemma~\ref{lem:twin}(c) gives $|D|=n-s$; $D$ is the unique largest class, so $\Stab(a)$ fixes
  $D$ (Lemma~\ref{lem:twin}(b)) and lies in $\Sym(D)\times\Sym(S)$. The transpositions inside $D$ lie
  in $\Stab(a)$ and generate $\Sym(D)$; a subgroup of a direct product that contains one factor is
  that factor times its intersection with the other.
\item\label{N:b} $H_S\not\supseteq\Alt(S)$.
  \pf Otherwise $\Stab(a)\supseteq\Sym(D)\times\Alt(S)$, which has the same orbits on pairs as
  $\Sym(D)\times\Sym(S)$ because $|S|\ge3$ (as in the proof of Lemma~\ref{lem:V53}); so $a$
  would be constant on the pairs inside $S$, across and inside $D$, that is, set-type at level $s$.
\item\label{N:c} If $s\ge5$, then $[\Sym(S):H_S]\ge s$.
  \pf If the index $r$ were less than $s$, the action of $\Sym(S)$ on the cosets of $H_S$ would give a
  homomorphism $\Sym(S)\to S_r$ whose kernel lies in $H_S$. The kernel is not trivial ($s!>r!$), so
  it is $\Alt(S)$ or $\Sym(S)$ ($s\ge5$), against step~\ref{N:b}.
\item\label{N:d} If $s\in\{3,4\}$, then $[\Sym(S):H_S]\ge3$.
  \pf The subgroups of $S_3$ have orders $1,2,3,6$, and $A_3$ is the only one of order $3$; the
  subgroups of $S_4$ have orders $1,2,3,4,6,8,12,24$, and $A_4$ is the only one of order $12$. So a
  subgroup of $\Sym(S)$ not containing $\Alt(S)$ (step~\ref{N:b}) has order at most $2$ ($s=3$) or
  $8$ ($s=4$), and index at least $3$.
\qedstep \pf $|\Orb(a)|=[S_n:\Sym(D)\times\Sym(S)]\,[\Sym(S):H_S]$, which is at least $s\binom ns$
  by step~\ref{N:c} or $3\binom ns$ by step~\ref{N:d}.
\end{steps}
\end{proof}

\begin{lemma}[orbits below $\binom nk+2\binom n{k-1}$]\label{lem:B4}
For every even $n=2k\ge16$ and every $a\in\R^{E_n}$ with no support of size less than $k$ and
$|\Orb(a)|<B^*:=\binom nk+2\binom n{k-1}$, there is a $k$-set $Y$ with
$\Stab(a)=\Sym(Y)\times\Sym(V\setminus Y)$ or $\Stab(a)=W_Y$; in particular $a$ is set-type at
level $k$.\  
\end{lemma}
\begin{proof}
Let $H=\Stab(a)$; then $B^*/\binom nk=1+\frac{2k}{k+1}<3$. We follow the proof of Lemma~\ref{lem:B3}
with $B'$ replaced by $B^*$.
\begin{steps}
\item\label{B4:1} If $H$ leaves a $k$-set $U$ invariant, then $H=\Sym(U)\times\Sym(V\setminus U)$.
  \pf The index of $H$ in $\Sym(U)\times\Sym(V\setminus U)$ is less than $3$, so at most $2$, and $H$
  contains the derived subgroup $\Alt(U)\times\Alt(V\setminus U)$. Lemma~\ref{lem:V53}, applied to
  $A_{(V\setminus U)}=\Alt(U)$ and to $A_{(U)}$, gives $\Sym(U),\Sym(V\setminus U)\le H$.
\item\label{B4:2} No $H$-invariant set $W$ has $|W|\in\{k-1,k+1\}$.
  \pf By complements take $|W|=k+1$. The index of $H$ in $\Sym(W)\times\Sym(V\setminus W)$ is less
  than $B^*/\binom n{k+1}=\frac{k+1}k+2<4$, so $H\cap\Sym(W)$ has index at most $3<|W|$ in $\Sym(W)$
  and, as in step~\ref{N:c} of Lemma~\ref{lem:N} ($|W|\ge5$), contains $\Alt(W)=A_{(V\setminus W)}$.
  Lemma~\ref{lem:V53} makes $V\setminus W$, of size $k-1$, a support: a contradiction.
\item\label{B4:3} If no $k$-set is $H$-invariant, some $H$-orbit $\Delta$ has $|\Delta|\ge k+2$.
  \pf Step~\ref{B3:3} of Lemma~\ref{lem:B3}, with step~\ref{B4:2}, gives
  $[S_n:H]\ge(k-1)\binom n{k+1}=\frac{(k-1)k}{k+1}\binom nk$ otherwise, and this is at least $B^*$
  because $k^2-4k-1\ge0$ for $k\ge5$.
\item\label{B4:4} Put $S=V\setminus\Delta$, $s=|S|\le k-2$, $d=n-s$, $R_s=B^*/\binom ns$, and
  $H^\Delta$ as in step~\ref{M:3} of Lemma~\ref{thm:M}. If $H^\Delta\supseteq\Alt(\Delta)$, then $S$
  is a support of size less than $k$, a contradiction.
  \pf Steps~\ref{M:3} and~\ref{M:5} with $d!/R_s\ge2$ (step~\ref{B4:7}) give $A_{(S)}\le H$;
  Lemma~\ref{lem:V53}.
\item\label{B4:5} If $H^\Delta$ is imprimitive, then $s=0$ and $H=W_Y$ for a bisection $\{Y,V\setminus Y\}$.
  \pf With $r\ge3$ blocks, $P(d;r,\ell)\ge R_s$ (step~\ref{B4:7}) excludes it. With $r=2$ and
  $s\ge1$, $s$ is even and $2\le s\le k-2$, so $\binom ks\ge\binom k2\ge28$ ($k\ge8$), and by
  step~\ref{M:4}'s identity $R_s<3\binom{d}{k-s}/\binom ks<\frac12\binom d{d/2}=P(d;2,d/2)$, which
  excludes it. With $r=2$ and $s=0$, $H\le W_Y$ with $[W_Y:H]<B^*/\frac12\binom nk<6$. If
  $2\le[W_Y:H]\le5$, then $H\not\le P:=\Sym(Y)\times\Sym(V\setminus Y)$ ($H$ is transitive), so
  $[P:H\cap P]\le5$ and the normal core $N$ of $H\cap P$ in $P$ has index at most $5!=120$. If
  $N\cap(\Sym(Y)\times1)$ were trivial, $N$ would centralize $\Sym(Y)\times1$ and lie in
  $1\times\Sym(V\setminus Y)$, of index $k!>120$ ($k\ge6$). So $N\cap(\Sym(Y)\times1)$ is a
  nontrivial normal subgroup of $\Sym(Y)$ and contains $\Alt(Y)$, and likewise for $V\setminus Y$;
  then $H$ has the orbits of $W_Y$ on pairs, as in step~\ref{B3:53} of Lemma~\ref{lem:B3}, so
  $W_Y\le H$, against $[W_Y:H]\ge2$.
\item\label{B4:6} $H^\Delta$ is not primitive without containing $\Alt(\Delta)$.
  \pf Otherwise Theorem~\ref{fact:bochert} gives $\lceil d/2\rceil!\le[\Sym(\Delta):H^\Delta]<R_s$,
  which $\lceil d/2\rceil!\ge R_s$ (step~\ref{B4:7}) excludes for every $0\le s\le k-2$.
\item\label{B4:7} The numerical conditions: for every $0\le s\le k-2$, $d!/R_s\ge2$,
  $P(d;r,\ell)\ge R_s$ for every $r\ge3$, $\ell\ge2$ with $r\ell=d$, and $\lceil d/2\rceil!\ge R_s$.
  \pf For every even $16\le n\le400$ by exact integer computation (Appendix~\ref{app:data}).
  For $n>400$, $B^*\le3\binom nk\le2^n$, and the argument of step~\ref{B3:7} of
  Lemma~\ref{lem:B3} applies.
\qedstep \pf As the last step of Lemma~\ref{lem:B3}.
\end{steps}
\end{proof}

\begin{lemma}[orbits below $\binom nk+\binom n{k-1}+\binom n{k-2}$, odd $n$]\label{lem:B4odd}
For every odd $n=2k+1\ge17$ and every $a\in\R^{E_n}$ with no support of size less than $k$ and
$|\Orb(a)|<B^*_{\mathrm{odd}}:=\binom nk+\binom n{k-1}+\binom n{k-2}$,
$\Stab(a)=\Sym(Y)\times\Sym(V\setminus Y)$ for a $k$-set $Y$; in particular $a$ is set-type at
level $k$.\  
\end{lemma}
\begin{proof}
We follow the proof of Lemma~\ref{lem:B3odd} with $B''$ replaced by $B^*_{\mathrm{odd}}$; here
$k\ge8$.
\begin{steps}
\item\label{B4o:1} An invariant set of size $k$ or $k+1$ forces $H=\Sym(Y)\times\Sym(V\setminus Y)$
  with $|Y|=k$. \pf The index in $\Sym(Y)\times\Sym(V\setminus Y)$ is less than
  $B^*_{\mathrm{odd}}/\binom nk<3$; step~\ref{B4:1} of Lemma~\ref{lem:B4}.
\item\label{B4o:2} No invariant set $A$ has $|A|\in\{k+2,k+3\}$.
  \pf With $j=n-|A|\in\{k-1,k-2\}$, the index of $H$ in $\Sym(A)\times\Sym(V\setminus A)$ is less
  than $B^*_{\mathrm{odd}}/\binom nj$, which equals $\frac{k+2}k+1+\frac{k-1}{k+3}<4$ for $j=k-1$ and
  $\frac{(k+2)(k+3)}{k(k-1)}+\frac{k+3}{k-1}+1<5$ for $j=k-2$ (the first is at most
  $\frac{10}8+1+1<4$ for $k\ge8$, as $\frac{k-1}{k+3}<1$; the second decreases in $k$ and is $4.536$ at $k=8$, rounded up). Both are less than $|A|$, so as in step~\ref{B4:2} of Lemma~\ref{lem:B4},
  $V\setminus A$, of size $j<k$, is a support: a contradiction.
\item\label{B4o:3} Otherwise some orbit $\Delta$ has $|\Delta|\ge k+4$.
  \pf Step~\ref{B3o:32} of Lemma~\ref{lem:B3odd} gives $[S_n:H]\ge(k-2)\binom n{k-2}$, and
  $(k-3)\binom n{k-2}\ge\binom nk+\binom n{k-1}$ for $k\ge8$ (at $k=8$ the ratios are $5$ against
  $\frac{110}{56}+\frac{11}7<3.6$, and the left side grows while the right side decreases in $k$).
\item\label{B4o:4} With $s=n-|\Delta|\le k-3$ and $d=n-s$, $H^\Delta$ does not contain
  $\Alt(\Delta)$, is not imprimitive and is not primitive.
  \pf As steps~\ref{B4:4}--\ref{B4:6} of Lemma~\ref{lem:B4}, with $R_s=B^*_{\mathrm{odd}}/\binom ns$.
  For two blocks $d$ is even, so $s$ is odd and $\binom ks\ge k\ge8$, and
  $R_s<3\binom d{k-s}/\binom ks<\frac12\binom d{d/2}$. The numerical conditions ($d!/R_s\ge2$,
  $P(d;r,\ell)\ge R_s$ for $r\ge3$, $\lceil d/2\rceil!\ge R_s$, for every $0\le s\le k-3$) hold for
  every odd $17\le n\le401$ by exact computation (Appendix~\ref{app:data}), and for $n>401$ as in step~\ref{B4:7} of Lemma~\ref{lem:B4}.
\qedstep \pf By step~\ref{B4o:4} some set of size $k$ or $k+1$ is invariant; step~\ref{B4o:1}.
\end{steps}
\end{proof}

The third-level theorems need an orbit only as large as their own formula, which is smaller than
$B^*$ and $B^*_{\mathrm{odd}}$. At that threshold the orbit lemmas hold down to $n=12$ and $n=11$.

\begin{lemma}[orbits below the third-level formula]\label{lem:B4T}
(a) Let $n=2k\ge12$ be even and $T_{\mathrm{e}}:=\binom nk+\binom n{k-1}+\binom n{k-3}$. For every
$a\in\R^{E_n}$ with no support of size less than $k$ and $|\Orb(a)|<T_{\mathrm{e}}$, there is a
$k$-set $Y$ with $\Stab(a)=\Sym(Y)\times\Sym(V\setminus Y)$ or $\Stab(a)=W_Y$.
(b) Let $n=2k+1\ge11$ be odd and $T_{\mathrm{o}}:=\binom nk+\binom n{k-2}+\binom n{k-4}$. For every
$a\in\R^{E_n}$ with no support of size less than $k$ and $|\Orb(a)|<T_{\mathrm{o}}$,
$\Stab(a)=\Sym(Y)\times\Sym(V\setminus Y)$ for a $k$-set $Y$.
In both cases $a$ is set-type at level $k$.\  
\end{lemma}
\begin{proof}
\begin{steps}
\item\label{B4T:1} (a) for $n\ge16$ and (b) for $n\ge17$.
  \pf $T_{\mathrm{e}}\le B^*$ since $\binom n{k-3}\le\binom n{k-1}$, and $T_{\mathrm{o}}\le
  B^*_{\mathrm{odd}}$ since $\binom n{k-4}\le\binom n{k-1}$; Lemmas~\ref{lem:B4} and~\ref{lem:B4odd}.
\item\label{B4T:2} (b) for $n=11,13,15$.
  \pf The proof of Lemma~\ref{lem:B3odd} with $B''$ replaced by $T_{\mathrm{o}}$. Its inputs at this
  threshold: $T_{\mathrm{o}}/\binom nk<2$ (step~\ref{B3o:1}; the ratios are below $1.39$, $1.47$ and
  $1.54$); $T_{\mathrm{o}}/\binom n{k-1}<2$ and $T_{\mathrm{o}}/\binom n{k-2}<4$,
  both less than $|A|\ge7$ (step~\ref{B3o:2}); step~\ref{B3o:31}, which does not depend on the
  threshold ($k=5,6,7$); and, for every $0\le s\le k-3$ with $R_s=T_{\mathrm{o}}/\binom ns$, the
  conditions $d!/R_s\ge2$, $P(d;r,\ell)\ge R_s$ for $r\ge3$, $\frac12\binom d{d/2}\ge R_s$ for even
  $d$, and $\lceil d/2\rceil!\ge R_s$ (step~\ref{B3o:4}), checked by exact computation (Appendix~\ref{app:data}).
  At $s=0$ the last is Theorem~\ref{fact:bochert}'s bound $(k+1)!$: $720\ge638$,
  $5{,}040\ge2{,}509$ and $40{,}320\ge9{,}893$.
\item\label{B4T:3} (a) for $n=12,14$.
  \pf The proof of Lemma~\ref{lem:B4} with $B^*$ replaced by $T_{\mathrm{e}}$ ($1{,}936$ and
  $7{,}436$), with these inputs. Step~\ref{B4:1}: $T_{\mathrm{e}}/\binom nk<3$ (the ratios are below
  $2.10$ and $2.17$). Step~\ref{B4:2}: $T_{\mathrm{e}}/\binom n{k+1}<3$ (below $2.45$ and $2.48$),
  so the index is at most $2<|W|$. Step~\ref{B4:3}: $(k-1)\binom n{k+1}=3{,}960\ge1{,}936$ and
  $18{,}018\ge7{,}436$. Steps~\ref{B4:4}--\ref{B4:6} for $1\le s\le k-2$, with
  $R_s=T_{\mathrm{e}}/\binom ns$: $d!/R_s\ge2$, $P(d;r,\ell)\ge R_s$ for $r\ge3$,
  $\frac12\binom d{d/2}\ge R_s$ for even $d$ (two blocks), and $\lceil d/2\rceil!\ge R_s$, checked by
  exact computation (Appendix~\ref{app:data}); and $d!/R_0\ge2$, $P(n;r,\ell)\ge R_0$ for $r\ge3$ at $s=0$. Two blocks
  at $s=0$: $[W_Y:H]<T_{\mathrm{e}}/\frac12\binom nk$, which is below $4.2$ and $4.4$, so at most
  $4$; the argument of step~\ref{B4:5} applies with $5!=120$ replaced by $4!=24<k!$. Primitive at
  $s=0$: $H$ is primitive on $V$ and $a$ is not constant, so every prime $p<n$ divides $|\Orb(a)|$
  (steps~\ref{pr:1}--\ref{pr:4} of Lemma~\ref{lem:prim1012}); this gives $|\Orb(a)|\ge2{,}310\ge
  1{,}936$ at $n=12$ (Lemma~\ref{lem:prim1012}) and
  $|\Orb(a)|\ge2\cdot3\cdot5\cdot7\cdot11\cdot13=30{,}030\ge7{,}436$ at $n=14$.
\item\label{B4T:4} The surviving stabilizers are set-type at level $k$.
  \pf $\Sym(Y)\times\Sym(V\setminus Y)$ and $W_Y$ both contain $\Sym(Y)\times\Sym(V\setminus Y)$, which is transitive
  on each of the three pair classes of the $k$-set $Y$ ($W_Y$ also exchanges the two inside classes), so the
  vector is constant on each class.
\qedstep \pf Steps~\ref{B4T:1}--\ref{B4T:4} cover every $n$ in (a) and (b).
\end{steps}
\end{proof}

\begin{lemma}[condition (ii) of Theorem~\ref{thm:red}]\label{lem:iiL}
For every odd $n=2k+1\ge13$ and every $a\in\R^{E_n}$ with no support of size less than $k$ and
$|\Orb(a)|<L=2\binom nk+\binom n{k-1}$, $\Stab(a)=\Sym(Y)\times\Sym(V\setminus Y)$ for a $k$-set $Y$; in particular
$a$ is set-type at level $k$.
\end{lemma}

\begin{proof}
\begin{steps}
\item\label{iiL:1} $n=13$ and $n=15$.
  \pf A computation in GAP~\cite{GAP4} lists, up to conjugacy, the subgroups $H=\Stab(a)$ of $S_n$ of index below
  $L$ ($4{,}719$ and $17{,}875$) that are stabilizers of edge-weight vectors (Appendix~\ref{app:comp2}). Every one
  other than $\Sym(Y)\times\Sym(V\setminus Y)$, $|Y|=k$, has an orbit $O$ with $|O|\ge k+2$ ($8$ and $9$) on which it
  induces $\Sym(O)$. For such $H$ the kernel $K$ of its action on $V\setminus O$ has order at least
  $|O|!/(n-|O|)!>2$ and its image is normal in $\Sym(O)$, so it contains $\Alt(O)=A_{(V\setminus O)}$, and by
  Lemma~\ref{lem:V53} the set $V\setminus O$, of size at most $k-1$, is a support of $a$.
\item\label{iiL:2} $n\ge17$, so $k\ge8$.
  \pf The proof of Lemma~\ref{lem:B4odd} with $B^*_{\mathrm{odd}}$ replaced by $L$. Its inputs at this
  threshold: step~\ref{B4o:1} needs $L/\binom nk=2+\frac k{k+2}<3$. Step~\ref{B4o:2} needs
  $L/\binom n{k-1}=3+\frac4k$ and $L/\binom n{k-2}=\frac{2(k+2)(k+3)}{k(k-1)}+\frac{k+3}{k-1}$ to be less than
  $|A|\ge k+2$; the second is $5.5$ at $k=8$ and decreases in $k$. Step~\ref{B4o:3} needs
  $(k-2)\binom n{k-2}\ge L$, that is $k-2\ge L/\binom n{k-2}$, true for every $k\ge8$. Step~\ref{B4o:4} uses
  $L<3\binom nk$ for two blocks, and its numerical conditions at $R_s=L/\binom ns$, for every $0\le s\le k-3$,
  hold for every odd $17\le n\le401$ by exact integer computation (Appendix~\ref{app:data}) and for $n>401$ as in
  step~\ref{B4:7} of Lemma~\ref{lem:B4}, since $L<3\binom nk\le2^n$.
\qedstep \pf Steps~\ref{iiL:1} and~\ref{iiL:2} cover every odd $n\ge13$.
\end{steps}
\end{proof}

\section{Proof of the lower bound for every \texorpdfstring{$n\ge10$}{n >= 10}}\label{app:forced}

This appendix proves the four bounds that make up Theorem~\ref{thm:main}: the bounds from two orbits for even and for odd $n$ (Theorems~\ref{thm:G2} and~\ref{thm:G3}), and from three orbits (Theorems~\ref{thm:G4} and~\ref{thm:G5}, Proposition~\ref{prop:G410}).

\begin{lemma}[levels of disjoint unions]\label{lem:W}
For graphs $G$ on $n_1$ vertices and $G'$ on $n_2$ vertices,
$\mathcal{L}_q(G\sqcup G')=\sum_{q_1+q_2=q}\mathcal{L}_{q_1}(G)*\mathcal{L}_{q_2}(G')$, where $*$
is the convolution that adds triples. Hence if $\rho$ is the push-forward of $\rho_1\otimes\rho_2$
under $(G,G')\mapsto G\sqcup G'$, and for every $q_1+q_2=q$ either $\rho_1$ is zero at level $q_1$
or $\rho_2$ is zero at level $q_2$, then $\rho$ is zero at level $q$.\ 
\end{lemma}
\begin{proof}
\begin{steps}
\item\label{W:1} For $U=U_1\sqcup U_2$ with $U_1\subseteq V(G)$, $U_2\subseteq V(G')$,
  $\tau_{G\sqcup G'}(U)=\tau_G(U_1)+\tau_{G'}(U_2)$.
  \pf No edge joins $V(G)$ and $V(G')$, so each of the three edge counts adds.
\qedstep \pf By step~\ref{W:1}, summed over all splits $|U_1|=q_1$, $|U_2|=q_2$; the second sentence
  follows by bilinearity.
\end{steps}
\end{proof}

\begin{theorem}[second-level bound, even $n$]\label{thm:G2}
For every even $n=2k\ge10$, every symmetric circuit computing $\pISO_n$
has at least $\binom nk+\binom n{k-1}=\binom{n+1}{k}$ bottom gates; at $n=14$ this is $6{,}435$.\
 
\end{theorem}
\begin{proof}
Lemma~\ref{lem:O} gives one gate with $\binom nk$ copies. The complement pair times a cube
fools every gate of small support and every set-type gate at the middle level, so a second gate of
another kind is forced, and it has $\binom n{k-1}$ further copies or, in the orbit of the first, the
orbit is at least $\binom{n+1}{k}$.
\begin{steps}
\item\label{G2:1} Some bottom vector $g_1$ has no support of size at most $k-1$, is not a bisection
  vector, and has $|\Orb(g_1)|\ge\binom nk$. \pf Lemma~\ref{thm:E1}(c) and Lemma~\ref{lem:O}(a).
\item\label{G2:2} There are distributions $\mu_1$ on graphs with an odd number of isolated vertices
  and $\mu_0$ on graphs with an even number, all with $n$ vertices and $k+1$ edges, such that every
  gate with a support of size at most $k-2$, and every gate whose vector is set-type at level $k$,
  has the same expected relabeling average under $\mu_1$ and $\mu_0$.
  \begin{steps}
  \item\label{G2:21} $\sigma_1:=\delta_{K_3\sqcup K_1}-\delta_{K_{1,3}}$, on $4$ vertices with $3$
    edges each and $1$ and $0$ isolated vertices, is a fooling pair at level $0$ and is zero at
    levels $0$, $2$ and $4$.
    \pf Level $0$ and the edge count are equal. At level $2$ both graphs give the triple $(1,2,0)$
    three times and $(0,2,1)$ three times; at levels $0$ and $4$ each
    graph gives one triple, $(0,0,3)$ or $(3,0,0)$.
  \item\label{G2:22} $Q_{k-2}$ ($k-2\ge3$), normalized, is a fooling pair for $\pISO$ at level $k-3$
    on $2(k-2)$ vertices in the slice $k-2$, and it is zero at every level other than $k-2$.
    \pf Lemma~\ref{cor:cube} for the first part (its proof); Lemma~\ref{lem:cubelevels}.
  \item\label{G2:23} The push-forward $\rho$ of $-\frac12\sigma_1\otimes Q_{k-2}$ (normalized) is a
    fooling pair at level $0+(k-3)+1=k-2$ on $4+2(k-2)=n$ vertices in the slice $k+1$, with its
    positive part on graphs with an odd number of isolated vertices.
    \pf Lemma~\ref{lem:P}.
  \item\label{G2:24} $\rho$ is zero at level $k$.
    \pf Lemma~\ref{lem:W}: in $q_1+q_2=k$, $Q_{k-2}$ is zero unless $q_2=k-2$, and then $q_1=2$,
    where $\sigma_1$ is zero (step~\ref{G2:21}).
  \qedstep \pf Take $\mu_1$, $\mu_0$ the two normalized parts of $\rho$. A gate with a support of
    size at most $k-2$ has, on the slice, a relabeling average linear in $p_{k-2}$ (Lemma~\ref{lem:reads}). A gate whose vector is set-type at level $k$ for a $k$-set $U$ has
    relabeling average $\binom nk^{-1}\sum_{|U'|=k}\varphi(\tau_G(U'))$ for a fixed $\varphi$, which
    is linear in $\mathcal{L}_k(G)$. Steps~\ref{G2:23} and~\ref{G2:24}.
  \end{steps}
\item\label{G2:3} Some bottom vector $g_2$ has smallest support $s_2\ge k-1$ and is not set-type at
  level $k$; in particular it is not a bisection vector.
  \pf Otherwise every gate has a support of size at most $k-2$ or is set-type at level $k$; by
  step~\ref{G2:2} and Lemma~\ref{lem:avg}, $\mathbb{E}_{\mu_1}L=\mathbb{E}_{\mu_0}L$, while
  $L\ge\theta^*$ on the support of $\mu_1$ and $L<\theta^*$ on that of $\mu_0$.
\item\label{G2:4} \casestep $s_2=k-1$. \pf Its largest twin class has $k+1>n/2$ vertices, so
  $|\Orb(g_2)|\ge\binom n{k-1}$ (Lemma~\ref{lem:twin}(c),(d)). The smallest support size is the same
  for all vectors of an orbit, so $g_1$ (no support of size $k-1$) and $g_2$ lie in different orbits,
  and the circuit has at least $\binom nk+\binom n{k-1}$ bottom gates (Lemma~\ref{lem:avg}).
\item\label{G2:5} \casestep $s_2\ge k$ and $g_2\notin\Orb(g_1)$. \pf $g_2$ is not a bisection vector,
  so $|\Orb(g_2)|\ge\binom nk$ by Lemma~\ref{lem:O}(a), and the two orbits give at least
  $2\binom nk\ge\binom nk+\binom n{k-1}$ gates.
\item\label{G2:6} \casestep $s_2\ge k$ and $g_2\in\Orb(g_1)$. \pf $g_2$ has no support of size less
  than $k$ and is not set-type at level $k$, so $|\Orb(g_2)|\ge\binom{n+1}{k}$ by
  Lemma~\ref{lem:B3}.
\qedstep \pf Steps~\ref{G2:4}--\ref{G2:6} cover every case of step~\ref{G2:3}; Pascal's rule gives
  $\binom nk+\binom n{k-1}=\binom{n+1}k$.
\end{steps}
\end{proof}

For odd $n$ the four-vertex pair is replaced by a measure on $9$ vertices. Let $\sigma_9$ be the
signed measure on $49$ graphs with $9$ vertices and $9$ edges each, positive exactly on the graphs
with an odd number of isolated vertices, each part of mass $1$, listed exactly (graphs and
rational weights) in a file that accompanies this note
(Appendix~\ref{app:data}).

\begin{lemma}[the nine-vertex certificate]\label{lem:sigma9}
$\sigma_9$ is a fooling pair for $\pISO_9$ at level $1$, and it is zero at levels
$0,1,2,4,5,7,8,9$.\  
\end{lemma}
\begin{proof}
Exact rational computation of $p_1$ and of every $\mathcal{L}_q$ over the $49$ graphs
(Appendix~\ref{app:data}). It was found by
linear programming over all isomorphism classes of $9$-vertex graphs with $9$ edges and then
re-solved in exact arithmetic.
\end{proof}

The products $\sigma_9\otimes Q_t$ used below need $t\ge3$ (Lemma~\ref{lem:cubelevels}), so $n\ge15$.
At $n=11$ and $13$ measures of the same kind were found directly. Let $\eta_{11}$ be the signed
measure on $71$ graphs with $11$ vertices and $9$ edges each, and $\eta_{13}$ the signed measure on
$29$ graphs with $13$ vertices and $6$ edges each, each positive exactly on the graphs with an odd
number of isolated vertices and with parts of mass $1$, listed exactly (graphs and rational weights)
in files that accompany this note (Appendix~\ref{app:data}).

\begin{lemma}[the eleven- and thirteen-vertex certificates]\label{lem:eta}
$\eta_{11}$ is a fooling pair for $\pISO_{11}$ at level $2$, and it is zero at levels $0,1,2,3$, $5$,
$6$ and $8,9,10,11$. $\eta_{13}$ is a fooling pair for $\pISO_{13}$ at level $3$, and it is zero at
levels $0,1,2,3,4$, $6$, $7$ and $9,\dots,13$.\  
\end{lemma}
\begin{proof}
Exact rational computation of $p_0,\dots,p_3$ and of every $\mathcal{L}_q$ over the listed graphs
(Appendix~\ref{app:data}). Each measure was found by linear programming over all
isomorphism classes of graphs with the given numbers of vertices and edges and re-solved in exact
arithmetic.
\end{proof}

With $k=\lfloor n/2\rfloor$, each of $\eta_{11}$, $\eta_{13}$ is nonzero only at levels $k-1$ and
$k+2$, like $\sigma_9$, and its fooling level is $k-3$.

\begin{theorem}[second-level bound, odd $n$]\label{thm:G3}
For every odd $n=2k+1\ge11$, every symmetric circuit computing $\pISO_n$ has at least
$\binom nk+\binom n{k-2}$ bottom gates; at $n=11$ and $n=13$ this is $627$ and $2{,}431$.\ 
(Lemmas~\ref{lem:sigma9}, \ref{lem:eta} and~\ref{lem:B3odd}) 
\end{theorem}
\begin{proof}
\begin{steps}
\item\label{G3:1} Some bottom vector $g_1$ has no support of size less than $k$ and
  $|\Orb(g_1)|\ge\binom nk$. \pf Lemma~\ref{thm:K2a}(b) and Lemma~\ref{lem:O}(a).
\item\label{G3:2} There is a fooling pair $\rho$ for $\pISO_n$ at level $k-3$ on $n$ vertices that
  is zero at levels $k$, $k+1$, $k-2$ and $k+3$.
  \pf For $n\ge15$: with $t=k-4\ge3$, take the push-forward $\rho$ of $\sigma_9\otimes Q_t$ (signs as
  in Lemma~\ref{lem:P}), a fooling pair at level $1+(t-1)+1=k-3$ on $9+2t=n$ vertices by
  Lemma~\ref{lem:P}, Lemma~\ref{lem:sigma9} and step~\ref{G2:22} of Theorem~\ref{thm:G2}. By
  Lemma~\ref{lem:W} and Lemma~\ref{lem:cubelevels}, $\rho$ can be nonzero at level $q$ only if
  $q-t\in\{3,6\}$, that is $q\in\{k-1,k+2\}$. For $n=11$ and $n=13$: take $\rho=\eta_n$
  (Lemma~\ref{lem:eta}), a fooling pair at level $2$ or $3$, that is $k-3$, which is zero at levels
  $3,5,6,8$ or $4,6,7,9$, that is $k-2$, $k$, $k+1$, $k+3$.
\item\label{G3:3} Some bottom vector $g_2$ has smallest support $s_2\ge k-2$ and is set-type at
  neither level $k$ nor level $k-2$. \pf As step~\ref{G2:3} of Theorem~\ref{thm:G2}, with
  step~\ref{G3:2} (set-type at level $k$ or $k-2$ is set-type at level $k+1$ or $k+3$ too).
\item\label{G3:4} \casestep $s_2\in\{k-2,k-1\}$. \pf Its largest twin class has at least $k+2>n/2$
  vertices, so $|\Orb(g_2)|\ge\binom n{s_2}\ge\binom n{k-2}$ (Lemma~\ref{lem:twin}(c),(d)), in an
  orbit other than that of $g_1$.
\item\label{G3:5} \casestep $s_2\ge k$. \pf If $g_2\notin\Orb(g_1)$, Lemma~\ref{lem:O}(a) gives
  a second orbit of at least $\binom nk$ elements. If $g_2\in\Orb(g_1)$, Lemma~\ref{lem:B3odd} gives
  $|\Orb(g_2)|\ge\binom nk+\binom n{k-2}$.
\qedstep \pf By steps~\ref{G3:4}--\ref{G3:5} and Lemma~\ref{lem:avg}.
\end{steps}
\end{proof}

\subsection{A third forced level}\label{sec:thirdlevel}

The four-vertex pair $\sigma_1$ is zero at the middle level $2$ of its four vertices but not at levels
$1$ and $3$, one step away, and $\sigma_9$ is not zero at levels $3$ and $6$. A measure that is zero
at the three middle levels of its own vertices (four for an odd number of vertices) fools, after
gluing to a splitting cube, every gate that is set-type at a level within one of $n/2$, and so forces
a third gate orbit. Two such measures, on $10$ and $11$ vertices, were found by linear programming.
Let $\sigma_{10}$ be the signed measure on $51$ graphs with $10$ vertices and $10$ edges each, and
$\sigma_{11}$ the signed measure on $96$ graphs with $11$ vertices and $12$ edges each, each positive
exactly on the graphs with an odd number of isolated vertices and with parts of mass $1$, listed
exactly (graphs and rational weights) in files that accompany this note
(Appendix~\ref{app:data}).

\begin{lemma}[the ten- and eleven-vertex certificates]\label{lem:sigma1011}
$\sigma_{10}$ is a fooling pair for $\pISO_{10}$ at level $1$, and it is zero at levels $4$, $5$
and $6$. $\sigma_{11}$ is a fooling pair for $\pISO_{11}$ at level $0$, and it is zero at levels
$4$, $5$, $6$ and $7$.\  
\end{lemma}
\begin{proof}
Exact rational computation of $p_0$, $p_1$ and of every $\mathcal{L}_q$ over the listed graphs
(Appendix~\ref{app:data}).
\end{proof}

The products with $Q_t$ need $t\ge3$, so $n\ge16$ (even) and $n\ge17$ (odd). Below that, measures
zero at the middle levels were found directly on $12$ to $15$ vertices. Let $\zeta_{12}$, $\zeta_{13}$,
$\zeta_{14}$ and $\zeta_{15}$ be the signed measures on $105$ graphs with $12$ vertices and $11$
edges, $122$ graphs with $13$ vertices and $12$ edges, $65$ graphs with $14$ vertices and $7$ edges,
and $59$ graphs with $15$ vertices and $7$ edges, each positive exactly on the graphs with an odd
number of isolated vertices and with parts of mass $1$, listed exactly in files that accompany this note
(Appendix~\ref{app:data}).

\begin{lemma}[the twelve- to fifteen-vertex certificates]\label{lem:zeta}
With $k=\lfloor n/2\rfloor$:
$\zeta_{12}$ is a fooling pair for $\pISO_{12}$ at level $2=k-4$, zero at levels $0,1,2$, $5,6,7$
and $10,11,12$; $\zeta_{14}$ is a fooling pair for $\pISO_{14}$ at level $3=k-4$, zero at levels
$0,\dots,3$, $6,7,8$ and $11,\dots,14$; $\zeta_{13}$ is a fooling pair for $\pISO_{13}$ at level
$1=k-5$, zero at levels $0,1$, $5,\dots,8$ and $12,13$; $\zeta_{15}$ is a fooling pair for
$\pISO_{15}$ at level $2=k-5$, zero at levels $0,1,2$, $6,\dots,9$ and $13,14,15$.\ 

\end{lemma}
\begin{proof}
As for Lemma~\ref{lem:eta}.
\end{proof}

\begin{theorem}[third-level bound, even $n$]\label{thm:G4}
For every even $n=2k\ge12$, every symmetric circuit computing $\pISO_n$ has at least
$\binom nk+\binom n{k-1}+\binom n{k-3}$ bottom gates; at $n=12$ and $n=14$ this is $1{,}936$ and
$7{,}436$.\  
\end{theorem}
\begin{proof}
Theorem~\ref{thm:G2} gives at least $\binom nk+\binom n{k-1}$ gates whose vectors have smallest support at least $k-1$. The ten-vertex measure times a cube (or, at
$n=12,14$, a measure found directly) fools every gate of small support and every gate set-type at
the three middle levels, so a third gate is forced; it lies in a new orbit, or Lemma~\ref{lem:N} or
Lemma~\ref{lem:B4T} makes an orbit large enough.
\begin{steps}
\item\label{G4:1} The bottom gates whose vectors have smallest support at least $k-1$ number at
  least $\binom nk+\binom n{k-1}$, and some bottom vector $g_1$ has no support of size less than $k$
  and $|\Orb(g_1)|\ge\binom nk$.
  \pf Steps~\ref{G2:1} and~\ref{G2:4}--\ref{G2:6} of Theorem~\ref{thm:G2}, which count only vectors
  of smallest support at least $k-1$.
\item\label{G4:2} There is a fooling pair $\rho$ for $\pISO_n$ at level $k-4$ on $n$ vertices that
  is zero at levels $k-1$, $k$ and $k+1$.
  \pf For $n\ge16$: with $t=k-5\ge3$, take the push-forward $\rho$ of $-\frac12\sigma_{10}\otimes
  Q_t$ (signs as in Lemma~\ref{lem:P}), a fooling pair at level $1+(t-1)+1=k-4$ on $10+2t=n$
  vertices by Lemma~\ref{lem:P}, Lemma~\ref{lem:sigma1011} and step~\ref{G2:22} of
  Theorem~\ref{thm:G2}. By Lemmas~\ref{lem:W} and~\ref{lem:cubelevels}, $\mathcal{L}_q(\rho)$ is a
  multiple of $\mathcal{L}_{q-t}(\sigma_{10})*\mathcal{L}_t(Q_t)$, which is zero when
  $q-t\in\{4,5,6\}$, that is $q\in\{k-1,k,k+1\}$. For $n=12$ and $n=14$: take $\rho=\zeta_n$
  (Lemma~\ref{lem:zeta}).
\item\label{G4:3} Some bottom vector $g_3$ has smallest support $s_3\ge k-3$ and is set-type at
  neither level $k$ nor level $k-1$.
  \pf As step~\ref{G2:3} of Theorem~\ref{thm:G2}, with step~\ref{G4:2}: a gate with a support of
  size at most $k-4$ has a relabeling average linear in $p_{k-4}$ on the slice, and a gate set-type
  at level $k$, $k-1$ or $k+1$ (the same as $k-1$) one linear in $\mathcal{L}_k$ or
  $\mathcal{L}_{k-1}$.
\item\label{G4:4} \casestep $s_3\in\{k-3,k-2\}$. \pf Its largest twin class has at least $k+2>n/2$
  vertices, so $|\Orb(g_3)|\ge\binom n{s_3}\ge\binom n{k-3}$ (Lemma~\ref{lem:twin}(c),(d)), and its
  orbit is none of those counted in step~\ref{G4:1}, since the smallest support size is the same
  for all vectors of an orbit.
\item\label{G4:5} \casestep $s_3=k-1$. \pf Lemma~\ref{lem:N} ($k-1\ge5$, $k-1<n/2$, $g_3$ not
  set-type at level $k-1$) gives $|\Orb(g_3)|\ge(k-1)\binom n{k-1}$, and $g_1$ lies in another
  orbit; $(k-2)\binom n{k-1}\ge\binom n{k-3}$.
\item\label{G4:6} \casestep $s_3\ge k$. \pf $g_3$ has no support of size less than $k$ and is not
  set-type at level $k$, so $|\Orb(g_3)|\ge\binom nk+\binom n{k-1}+\binom n{k-3}$ by
  Lemma~\ref{lem:B4T}(a).
\qedstep \pf Steps~\ref{G4:4}--\ref{G4:6} cover every case of step~\ref{G4:3}, each with at least
  $\binom nk+\binom n{k-1}+\binom n{k-3}$ bottom gates (Lemma~\ref{lem:avg}).
\end{steps}
\end{proof}

\begin{theorem}[third-level bound, odd $n$]\label{thm:G5}
For every odd $n=2k+1\ge11$, every symmetric circuit computing $\pISO_n$ has at least
$T:=\binom nk+\binom n{k-2}+\binom n{k-4}$ bottom gates; at $n=11$, $13$ and $15$ this is $638$,
$2{,}509$ and $9{,}893$.\  
\end{theorem}
\begin{proof}
\begin{steps}
\item\label{G5:1} Some bottom vector $g_1$ has no support of size less than $k$ and
  $|\Orb(g_1)|\ge\binom nk$, and some bottom vector $g_2$ has smallest support $s_2\ge k-2$ and is
  set-type at neither level $k$ nor level $k-2$. \pf Steps~\ref{G3:1} and~\ref{G3:3} of
  Theorem~\ref{thm:G3}.
\item\label{G5:2} There is a fooling pair $\rho$ for $\pISO_n$ at level $k-5$ on $n$ vertices that
  is zero at levels $k-1$, $k$, $k+1$ and $k+2$.
  \pf For $n\ge17$: with $t=k-5\ge3$, the push-forward $\rho$ of $-\frac12\sigma_{11}\otimes\big((-1)^{t+1}2^{1-t}Q_t\big)$ (the normalized cube of step~\ref{G2:22} of Theorem~\ref{thm:G2}) is
  a fooling pair at level $0+(t-1)+1=k-5$ on $11+2t=n$ vertices, as in step~\ref{G4:2} of
  Theorem~\ref{thm:G4} with $q-t\in\{4,5,6,7\}$. For $n=11$: $\rho=\sigma_{11}$, at level $0$ and
  zero at levels $4,\dots,7$ (Lemma~\ref{lem:sigma1011}). For $n=13$ and $n=15$: $\rho=\zeta_n$, at
  level $1$ or $2$ and zero at levels $5,\dots,8$ or $6,\dots,9$ (Lemma~\ref{lem:zeta}).
\item\label{G5:3} Some bottom vector $g_3$ has smallest support $s_3\ge k-4$ and is set-type at
  neither level $k$ nor level $k-1$ (levels $k+1$ and $k+2$ are the same as $k$ and $k-1$).
  \pf As step~\ref{G4:3} of Theorem~\ref{thm:G4}.
\item\label{G5:4} Every vector whose smallest support $s$ is at most $k$ has
  $|\Orb|\ge\binom ns$, and vectors with different smallest supports lie in different orbits.
  \pf Its largest twin class has $n-s\ge k+1>n/2$ vertices; Lemma~\ref{lem:twin}(c),(d).
\item\label{G5:5} \casestep $s_2=k-2$. \pf $g_2$ is not set-type at level $k-2$ (step~\ref{G5:1})
  and $3\le k-2<n/2$, so Lemma~\ref{lem:N} gives $|\Orb(g_2)|\ge3\binom n{k-2}$; with $g_1$ the total
  is at least $\binom nk+3\binom n{k-2}\ge T$.
\item\label{G5:6} \casestep $s_2=k-1$ and $g_2$ is not set-type at level $k-1$. \pf
  Lemma~\ref{lem:N} gives $|\Orb(g_2)|\ge3\binom n{k-1}$; with $g_1$ at least $\binom nk+3\binom
  n{k-1}\ge T$.
\item\label{G5:7} \casestep $s_2=k-1$ and $g_2$ is set-type at level $k-1$. \pf
  $|\Orb(g_2)|\ge\binom n{k-1}$ by step~\ref{G5:4}. If $s_3\ge k$, Lemma~\ref{lem:B3odd} gives
  $|\Orb(g_3)|\ge\binom nk+\binom n{k-2}$, in an orbit other than that of $g_2$. If $s_3=k-1$, $g_3$
  is not set-type at level $k-1$, and Lemma~\ref{lem:N} gives $3\binom n{k-1}$, besides $g_1$.
  If $k-4\le s_3\le k-2$, the vectors $g_1$, $g_2$, $g_3$ have smallest supports at least $k$, equal
  to $k-1$ and at most $k-2$, so three orbits give at least $\binom nk+\binom n{k-1}+\binom n{k-4}$.
  Each total is at least $T$.
\item\label{G5:8} \casestep $s_2\ge k$. \pf $|\Orb(g_2)|\ge\binom nk+\binom n{k-2}$
  (Lemma~\ref{lem:B3odd}). If $s_3\le k-1$, $g_3$ adds an orbit of at least $\binom n{k-4}$
  elements. If $s_3\ge k$ and $g_3\notin\Orb(g_2)$, Lemma~\ref{lem:B3odd} gives a second orbit of
  at least $\binom nk+\binom n{k-2}$ elements. If $g_3\in\Orb(g_2)$, then $g_3$ has no support of
  size less than $k$ and is not set-type at level $k$, so $|\Orb(g_2)|=|\Orb(g_3)|\ge T$ by
  Lemma~\ref{lem:B4T}(b).
\qedstep \pf Steps~\ref{G5:5}--\ref{G5:8} cover every case of step~\ref{G5:1}; Lemma~\ref{lem:avg}.
\end{steps}
\end{proof}

At $n=16$ Theorem~\ref{thm:G4} gives $28{,}678$ bottom gates, against $24{,}310$ from
Theorem~\ref{thm:G2}, and at $n=17$ Theorem~\ref{thm:G5} gives $39{,}066$, against $36{,}686$ from
Theorem~\ref{thm:G3}. At $n=12$ and $14$ it gives $1{,}936$ and $7{,}436$, against $1{,}716$ and
$6{,}435$ from Theorem~\ref{thm:G2}; at $n=11$, $13$ and $15$ Theorem~\ref{thm:G5} gives $638$,
$2{,}509$ and $9{,}893$, against $627$, $2{,}431$ and $9{,}438$ from Theorem~\ref{thm:G3}.

\begin{remark}\label{rem:Gexact}
Each of the case analyses of Theorems~\ref{thm:G3}, \ref{thm:G4} and~\ref{thm:G5} has a case whose bound equals
the theorem's formula (for example step~\ref{G3:4} with $s_2=k-2$), so these arguments give no bound above the
formulas.
\end{remark}
Thus each formula is the least of the bounds that the cases of its proof give, and a larger bound needs a better
argument in a case that attains the formula.

At $n=10$ the ten-vertex measure can be used directly, where it gives the formula of
Theorem~\ref{thm:G4}: $\binom{10}5+\binom{10}4+\binom{10}2=507$. With
Proposition~\ref{prop:G410}, the formula of Theorem~\ref{thm:G4} holds for every even $n\ge10$.

\begin{proposition}[$n=10$]\label{prop:G410}
$\ssym(\pISO_{10})\ge507=\binom{11}5+\binom{10}2$.\  
\end{proposition}
\begin{proof}
\begin{steps}
\item\label{G10:1} The bottom gates whose vectors have smallest support at least $4$ number at least
  $462=\binom{11}5$, and some bottom vector $g_1$ has no support of size less than $5$.
  \pf Steps~\ref{G2:1} and~\ref{G2:4}--\ref{G2:6} of Theorem~\ref{thm:G2} at $n=10$, which count only vectors of smallest support at least $k-1=4$ (the argument of step~\ref{G4:1} of Theorem~\ref{thm:G4}).
\item\label{G10:2} Some bottom vector $g_3$ has smallest support $s_3\ge2$ and is set-type at neither
  level $5$ nor level $4$.
  \pf $\sigma_{10}$ itself is a fooling pair at level $1$ that is zero at levels $4$, $5$ and $6$
  (Lemma~\ref{lem:sigma1011}); as step~\ref{G4:3} of Theorem~\ref{thm:G4}.
\item\label{G10:3} \casestep $s_3\in\{2,3\}$. \pf Its largest twin class has at least $7>5$ vertices,
  so $|\Orb(g_3)|\ge\binom{10}2=45$ in an orbit not counted in step~\ref{G10:1}: at least $507$.
\item\label{G10:4} \casestep $s_3=4$. \pf Lemma~\ref{lem:N} with $s=4<5$ ($g_3$ is not set-type at
  level $4$) gives $|\Orb(g_3)|\ge3\binom{10}4=630$, and $g_1$ adds at least $252$.
\item\label{G10:5} \casestep $s_3\ge5$. Then $|\Orb(g_3)|\ge630$.
  \pf This is a special argument for $n=10$, where Lemma~\ref{lem:B4} (stated for $n\ge16$) is not available:
  its proof is rerun, and (a)--(c) below replace the three numerical inputs that fail. The longest, (b), shows that
  two blocks at $s=0$ force $H=W_Y$, which is excluded because $g_3$ is not set-type at level $5$.
  Let $H=\Stab(g_3)$ and run the proof of Lemma~\ref{lem:B4} at $n=10$, $k=5$, with
  $B^*=672$. Its numerical conditions hold at $n=10$ except three (Appendix~\ref{app:data}). (a)
  $\lceil d/2\rceil!\ge R_0$ fails, so step~\ref{B4:6} does not exclude a primitive $H$ at $s=0$; then
  $g_3$ is not constant and Lemma~\ref{lem:prim1012} gives $|\Orb(g_3)|\ge630$. (b) $k!>120$ fails,
  which step~\ref{B4:5} uses at $r=2$, $s=0$. In that case $H\le W_Y$ with $[W_Y:H]\le5$; put
  $P=\Sym(Y)\times\Sym(V\setminus Y)$, $K=H\cap P$, $K_1=K\cap(\Sym(Y)\times1)$ and
  $K_2=K\cap(1\times\Sym(V\setminus Y))$. Then $[P:K]=[W_Y:H]\le5$, so $K_1$ has index at most $5$ in
  $\Sym(Y)\cong S_5$, and so it is $S_5$, $A_5$ or a point stabilizer (the subgroups of $S_5$ of index
  at most $5$). An element of $H\setminus P$ normalizes $K$ (as $P\trianglelefteq W_Y$) and exchanges
  $Y$ and $V\setminus Y$, so $K_2$ is the image of $K_1$ under it. If $K_1\supseteq\Alt(Y)$, then also
  $K_2\supseteq\Alt(V\setminus Y)$ and, as in step~\ref{B4:5}, $H=W_Y$, whose orbit has
  $126$ elements; but a bisection vector is set-type at level $5$, which $g_3$ is not. If $K_1$ is the
  stabilizer of a point $y_0\in Y$, then $[P:K]=5$, so $|K|=2{,}880$; the projection of $K$ to
  $\Sym(V\setminus Y)$ has kernel $K_1$, of order $24$, so it is onto, and by the exchanging element
  so is the projection to $\Sym(Y)$. Then $K_1$ is normal in that projection $\Sym(Y)$ (for
  $(x,1)\in K$ and $(g,h)\in K$, $(g,h)(x,1)(g,h)^{-1}=(gxg^{-1},1)$), but a point stabilizer is not
  normal in $S_5$: a contradiction. So the case $r=2$, $s=0$ gives $H=W_Y$, which is excluded. (c)
  Step~\ref{B4:5} of Lemma~\ref{lem:B4} uses $\binom k2\ge28$ for two blocks with $s\ge1$, which fails at $k=5$; but two blocks need
  $d$ even, so among $1\le s\le k-2$ only $s=2$ occurs, and there $R_2=672/45<15<35=\frac12\binom84$, so two
  blocks are excluded directly. In every other case the proof of Lemma~\ref{lem:B4} gives $|\Orb(g_3)|\ge672$.
\qedstep \pf The three cases give at least $507$, $882$ and $630$ bottom gates.
\end{steps}
\end{proof}

\section{Computations for the two-middle-orbit bound}\label{app:comp2}

\paragraph{Rays and their checks.} A ray of $R^+(n,\{m\})$ is stored as a list of isomorphism classes of
$n$-vertex graphs with $m$ edges (in graph6 form) with positive rational weights $y$; its signed form is
$\rho=y\cdot(2\pISO_n-1)$. A checker decodes each graph, counts its isolated vertices, and verifies in exact
integer arithmetic that (1) every graph has $n$ vertices and $m$ edges; (2) $\sum_G\rho(G)=0$; (3) for every
isomorphism class $\tau$ of graphs on $k-1$ vertices whose vertices carry their degrees into the other $n-k+1$
vertices, $\sum_G\rho(G)\,\#\{T:|T|=k-1,\ (G[T],d_{V\setminus T})\cong\tau\}=0$; on a slice
these classes are the profiles of Section~\ref{sec:tools}, so (3) is orthogonality to $p_{k-1}$, the whole pool of
$R^+$; and (4) it computes the image $\mathcal L_k(\rho)$ on the triangle $\Delta_m$. A cap of a finite point set
$P\subseteq\Delta_m$ is a set $\{\tau\in P:u\cdot\tau\ge\theta\}$; the caps are enumerated exactly, by taking one
integer direction strictly inside each arc between consecutive critical directions (normals of differences of two
points) and every prefix of the points sorted along it, together with the empty set and $P$; every cap count below includes these two. A ray covers a cap
$\mathcal S$ when $\sum_{\tau\in\mathcal S}\mathcal L_k(\rho)(\tau)\le0$. A certificate is a list of rays and,
for each cap, a covering ray; the checker recomputes the caps itself and tests each one against every ray.
Every ray was found as a vertex of the Farkas system by a floating-point solver, made exact by solving its basis
system in rationals or by SoPlex in exact rational mode~\cite{SoPlex}, and then re-checked in integers.

\paragraph{(a) $n=13$.} The slice $m=10$ has $4{,}435$ isomorphism classes of $13$-vertex graphs, of which
$2{,}188$ have an odd number of isolated vertices; the level-$6$ triples of these graphs fill all $66$ points of
$\Delta_{10}$, which have $2{,}690$ caps. Ten rays, each supported on $768$ to $1{,}221$ classes, cover all of them.

\paragraph{(b) $n=15$.} The base is $R^+(9,\{m_0\})$, $m_0\in\{6,7,8,9\}$ (pool: $p_3$), with $t=3$. For a halfspace
$\mathcal H$ at $n=15$ and a base slice $m_0$, let $\varphi_{\mathcal H}(G)=\sum_{\tau_0}\mathcal L_4(G)(\tau_0)
\sum_vq_3(v)[\tau_0+v\in\mathcal H]$; by Lemma~\ref{lem:lift}, the lift of a base ray covers the trace of
$\mathcal H$ on the slice $m_0+3$ exactly when the base relaxation with $\varphi_{\mathcal H}$ as its real orbit
is infeasible (Lemma~\ref{lem:cert} gives one direction and Farkas' lemma the other), and this depends only on the trace of $\mathcal H$ on $P_{m_0}+\Delta_3$, where $P_{m_0}$ is the
set of level-$4$ triples of the $9$-vertex graphs with $m_0$ edges. Counting two traces as one when they give the same function $\varphi_{\mathcal H}$ on the base graphs, these
traces number $1{,}879$, $2{,}623$, $3{,}491$ and $4{,}475$ for $m_0=6,7,8,9$; each was decided exactly, and $2$, $17$, $17$ and $21$ of them are
feasible. A halfspace whose traces are feasible on all four slices would give one feasible trace per slice that
come from a common $(u,\theta)$. Exactly $36$ of the $4$-tuples of feasible traces are compatible slice by slice
in pairs, and for each of them the linear program for $(u,\theta)$, with the threshold affine in the slice
total, is infeasible in exact arithmetic. So every halfspace has an infeasible trace on some base slice, which
is (i) of Theorem~\ref{thm:red} with $\mathcal M=\{9,10,11,12\}$. On a single base slice no such statement holds:
$R^+(9,\{m\})$ is feasible for every $m=3,\dots,9$.

\paragraph{(c) $17\le n\le151$.} The base is $R^+(11,\{8\})$: the $467$ isomorphism classes of $11$-vertex graphs
with $8$ edges, level-$5$ triples $P_8\subseteq\Delta_8$ ($45$ points). For each $t=3,\dots,70$ and each cap
$\mathcal H$ of $P_8+\Delta_t$, some ray $\sigma$ in a list of $21$ has
$(\mathcal L_5(\sigma)*q_t)(\mathcal H)\le0$. The caps are enumerated as above ($3{,}752$ at $t=3$, $115{,}310$ at
$t=20$); for each direction the values $(\mathcal L_5(\sigma)*q_t)$ along the sorted points are summed as exact
integer prefix sums, after a floating-point screen with a rigorous error bound that only decides which ray to
try first. The $21$ rays cover every $t=3,\dots,70$; the first eleven alone suffice for every $t\le47$ and
$49\le t\le65$, and the other ten were found at $t=48,66,69,70$. The lifted
measures are rays of $R^+(11+2t,\{8+t\})$ by Lemma~\ref{lem:lift}; as a check of that lemma independent of the
convolution code, one ray of $R^+(9,\{6\})$ was lifted with $t=3$ by forming the $144$ disjoint unions directly and
recounting: positive exactly on odd $I$, zero slice sum, and level-$7$ image equal to $\mathcal L_4(\sigma)*q_3$
at every point (both have the same $53$ nonzero entries).

\paragraph{The proof of Proposition~\ref{prop:n11}.} GAP lists the stabilizers of edge-weight vectors in $S_{11}$
of index below $1{,}848$ by a recursion over maximal subgroups (twelve conjugacy classes; none of index in
$[1{,}387,1{,}847]$). The three relaxations are certified as above: $R^+(11,\{8\})$ by $9$ rays covering the
$1{,}262$ caps of $P_8$; the two-orbit relaxation on the $1{,}305$ classes with $9$ edges by $967$ rays that cover
all $1{,}768{,}140$ unordered pairs of caps (with repetition) of its $1{,}880$ caps, a ray covering a pair when
it covers both caps; and the all-free relaxation on the $8$-edge slice by one ray supported on $58$ classes,
orthogonal to every function $c_{H,p}$ of the five pool types. The pool functions of the types $11$, $55$, $110$
and $330$ are computed from the orbits of these subgroups on pairs.

\section{Circuits and certificates for the small cases}\label{app:small}

A gate that is invariant under a group $H$ can be given weights that are constant on the $H$-orbits of pairs
(averaging its weight vector over $H$ keeps every input on its side), so it reads only the numbers of edges in
these orbits, and its stabilizer can be taken to be a stabilizer of an edge-weight vector, of index at most
$[S_n:H]$. So a circuit with fewer than $B$ bottom gates uses only types of index below $B$, whole orbits of each,
with total index below $B$ (Lemma~\ref{lem:avg}). The types of small index were listed with
GAP~\cite{GAP4} (\texttt{ConjugacyClassesSubgroups} of $S_n$, keeping each subgroup that equals the group of the
permutations mapping each of its own orbits on pairs onto itself). A set of types, each allowed any number of orbits, together with all functions of $m$, is
\emph{fooled} if the relaxation with all of them as free pools has a ray (Lemma~\ref{lem:cert}); then no circuit
using only those types computes $\pISO_n$. The circuits and certificates below, and the programs that re-check them,
are in the archive~\cite{Code26}; Appendix~\ref{app:data} lists the files with their SHA-256 digests.

\paragraph{$n=5$: $\ssym(\pISO_5)=15$.} The bottom gates $[m(G)-4d_G(v)\ge4]$ for each vertex $v$ (top weight $4$)
and $[4(d_G(u)+d_G(v))-5x_{uv}-m(G)\ge2]$ for each pair $\{u,v\}$ (top weight $-2$), with output $[L\ge-16]$,
compute $\pISO_5$; this was checked on every labeled graph on $5$ vertices (inputs lie exactly on the thresholds,
so the non-strict inequalities matter). Lower bound: the partitions of the $10$ vertex pairs into level sets
whose stabilizers have orbits of at most $14$ elements have orbits of $1$, $5$, $10$ or $12$ elements, with the
stabilizers of four partitions: the constant one; $4\mid6$ (the pairs at a vertex); $1\mid3\mid6$ (a pair, the
$3$ pairs disjoint from it, the $6$ pairs meeting it); and $5\mid5$ (a $5$-cycle and its complement), found by
listing all $115{,}975$ partitions with their orbits. So a circuit with at most $14$ bottom gates has, besides
constant gates, no orbit, one or two orbits of size $5$, one of size $10$, or one of size $12$. In each case the
relaxation over the $34$ isomorphism classes of $5$-vertex graphs, with the allowed orbits (if any) as real orbits and all
functions of $m$, is infeasible with an exact rational certificate; for the orbits of size $10$, with three level
sets, this is done one halfspace at a time over all $22{,}618$ halfspace dichotomies of that type.

\paragraph{$n=6$: $\ssym(\pISO_6)=31$.} For a pair $\{u,v\}$ let $a$ be the number of edges between $\{u,v\}$ and
the other four vertices, $b=[uv\in G]$ and $c$ the number of edges among the other four; for a partition of the
vertices into two sets $A,A'$ of $3$ vertices let $x$ be the number of edges between $A$ and $A'$ and $y=m-x$. The
bottom gates are $[5a+7b+c\ge7]$ for each of the $15$
pairs (it is $0$ exactly when $b=0$ and either $a=0$ or both $a=1$ and $c\le1$),
$[2x+y\ge4]$ for each of the $10$ bisections (it is $1$ exactly when $x\ge2$, or $x=1$
and $y\ge2$, or $x=0$ and $y\ge4$), and $[m-15d(v)\ge2]$ for each of the $6$ vertices ($v$ is isolated and
$m\ge2$), with top weights $12$, $-16$ and $10$ and output $[L\ge29]$. It was checked in exact integers on all
$2^{15}$ labeled graphs; the least value of $|L-29|$ is $1$; for example two disjoint edges give $L-29=72-64+20-29=-1$
and a triangle with three isolated vertices gives $144-144+30-29=1$.
Lower bound. The types of $S_6$ of index at most $41$ are exactly seven: index $1$ (gates that read only $m$), $6$ (a
vertex, $\mathrm V$), $10$ (a bisection into two $3$-sets, $\mathrm B$), $15$ (a pair, $\mathrm P$), $15$ (a perfect
matching, $\mathrm M$), $20$ (a $3$-set, $\mathrm S$) and $30$ (an ordered pair, $\mathrm Q$). For the sets
$\{\mathrm V,\mathrm P,\mathrm Q\}$ and $\{\mathrm V,\mathrm B,\mathrm M,\mathrm S\}$ an exact ray on $4$ of the $156$
isomorphism classes of $6$-vertex graphs shows that they are fooled. Every multiset of orbits of total index at most
$30$ lies in one of these two sets except two shapes: one $\mathrm B$-orbit and one $\mathrm P$-orbit (with at most
$5$ gates of index $1$), and one $\mathrm M$-orbit and one $\mathrm P$-orbit (with none). For these, a gate of type
$T$ is a halfspace dichotomy of the $T$-orbit counts; there are $3{,}044$ such dichotomies for $\mathrm B$,
$1{,}672$ for $\mathrm M$ and $244{,}588$ for $\mathrm P$ (the regions of the corresponding central hyperplane
arrangements). For every pair ($\mathrm B$-gate, $\mathrm P$-gate) and ($\mathrm M$-gate, $\mathrm P$-gate), with all
gates of index $1$ free, the relaxation is infeasible with an exact integer certificate, organized as a search tree
with $446$ and $293$ nodes (roots included); the certificates were re-read by a program that uses no linear-programming solver.

\paragraph{$n=7$: $\ssym(\pISO_7)=65$.} Gate families: $\mathrm D$ on $3$-sets, $\mathrm E$ on $2$-sets, $\mathrm V$ on
vertices; the type $a\mid b$ is that of the stabilizer of a $b$-set, whose complement has $a$ vertices, so $\mathrm D$
has the $4\mid3$ type and $\mathrm E$ the $5\mid2$ type. Upper bound: for a vertex set $W$, ``an edge touches $W$'' if it has an
endpoint in $W$. Gates: on each $3$-set $W$ ($35$ gates), with $a,b,c$ the numbers of edges inside $W$, between $W$
and the rest and inside the rest, $[8a+8b+2c\le13]$ (no edge touches $W$, or exactly one does and at most $2$ edges
lie away from $W$); on each $2$-set $W$ ($21$ gates), with $x$ the edges from $W$ to the rest, $y$ the edges among
the other $5$ vertices and $z$ the edge inside $W$, $[16x+2y+22z\le21]$; on each vertex $v$ ($7$ gates), with $u$
the edges away from $v$, $[2u+26d_G(v)\le31]$; and the gates $[m\ge3]$, $[m\ge4]$. Output: $1$ iff
$20\#\mathrm D-16\#\mathrm E+14\#\mathrm V-181+120[m\ge3]+48[m\ge4]>0$, where $\#\mathrm D,\#\mathrm E,\#\mathrm V$ count
the firing gates of the three orbits. Checked on all $2^{21}$ labeled graphs; the least $|$top sum$|$ is $1$.
Lower bound. The types of index at most $99$ and the fooled type sets show that a circuit with at most $64$
bottom gates has exactly one orbit $\mathrm D$ of the $4\mid3$ type ($35$ gates), at most one orbit $\mathrm E$ of the
$5\mid2$ type ($21$), vertex orbits and edge-count gates, and that without $\mathrm E$ it fails. With both:
(1) with every $5\mid2$, vertex and edge-count gate free, $1{,}164$ halfspaces for $\mathrm D$ (up to complement) are
not excluded by rays; (2) on single slices (where edge-count gates are constants), every pair of a $4\mid3$ cut and a
$5\mid2$ cut with the vertex type free was decided, and for all but $4$ of the $1{,}164$ choices of $\mathrm D$ some
slice admits no $\mathrm E$; the $4$ remaining choices leave $259$ pairs $(\mathrm D,\mathrm E)$; (3) none of the
$259$ works without a vertex orbit, whatever the edge-count gates (an exact sweep over the two top weights), which
excludes sizes $56$ to $62$; (4) with one vertex orbit, $10$ triples are not excluded, and each needs at least two
edge-count gates: with $j$ edge-count gates the function of $m$ has at most $j$ jumps, so the slices $0,\dots,21$ fall
into at most $j+1$ runs, each separated by one weight vector, and every split into two runs has a run with an exact
certificate. This excludes sizes $63$ and $64$.

\paragraph{$n=8$: $\ssym(\pISO_8)=163$.} Upper bound: one orbit each of the following gates. $\mathrm D$ on $3$-sets
$W$ ($56$), with $e_5$ the edges among the other $5$ vertices, $x$ the edges between $W$ and them, $e_3$ the edges
inside $W$: $[e_5+8x+11e_3\le10]$. $\mathrm S$ on pairs $\{u,v\}$ ($28$), with $e_6$ the edges among the other $6$, $x$ the
edges from the pair and $e_2=[uv\in G]$: $[e_6-12x-12e_2\ge4]$ ($u$ and $v$ isolated and $m\ge4$). $\mathrm V$ on
vertices ($8$): $[(m-d_G(v))-18d_G(v)\ge4]$ ($v$ isolated and $m\ge4$). $\mathrm F$ on ordered splits $(A,B)$ into two
$4$-sets ($70$), with $a$, $x$, $c$ the edges inside $A$, across and inside $B$: $[a+4x+4c\le6]$. And the gate
$[m\ge3]$. Output: $1$ iff $38\#\mathrm D-34\#\mathrm S+32\#\mathrm V-66\#\mathrm F-542[m\ge3]>-511$. Checked by direct
evaluation on one labeled copy of each of the $12{,}346$ isomorphism classes, which is a complete check because
the circuit is a union of $S_8$-orbits; the least value of $|L+511|$, with $L$ the left side, is $1$. Lower bound. The types of index at most $218$ are: vertex ($8$), $6\mid2$ ($28$), unordered $4\mid4$ ($35$),
$5\mid3$ ($56$), $6\mid1\mid1$ ($56$), ordered $4\mid4$ ($70$), perfect matching ($105$), $5\mid2\mid1$ ($168$) and
$4\mid2\mid2$ ($210$), besides the edge count. Every set of types of total index at most $218$ is fooled unless it
contains the $5\mid3$ and the ordered $4\mid4$ types, so a circuit with at most $162$ gates has one $\mathrm D$ orbit, one
$\mathrm F$ orbit and fewer than $37$ further gates: (a) vertex orbits only, (b) one unordered-$4\mid4$ orbit, or (c) one
$6\mid2$ orbit $\mathrm S$ and at most one vertex orbit. Case (a) is excluded with any number of $\mathrm F$ and vertex
orbits, and case (b) on single slices. In case (c) without a vertex orbit, all pairs of halfspaces for
$(\mathrm D,\mathrm S)$ that survive with $\mathrm F$ and the vertex type free (their traces on the slices $5$ to $11$ form
$25{,}368$ pairs, $6{,}342$ up to complementing either gate) are fooled with $\mathrm F$ alone, by
exact rays on single slices. This leaves size $162=56+28+8+70$ with no edge-count gate. A staged exclusion handles it:
the vertex gate is fixed by its halfspace on the slices $5$ to $11$ ($4{,}330$ triples survive), then the $\mathrm F$
gate on each slice and on the slices together, then the slices $0$ to $4$; every exclusion is an exact ray, and no
combination survives without an edge-count gate. The archive (Appendix~\ref{app:data}) holds the certificates of this
staged exclusion of $162$ gates; the steps that lead to it (the list of types, the fooled type sets, cases (a) and (b),
and case (c) without a vertex orbit) are exact computations whose rays are not in this version of the archive.

\paragraph{$n=9$: $381\le\ssym(\pISO_9)\le382$.} Gate families: $\mathrm V$ on vertices, $\mathrm P$ on pairs,
$\mathrm T$ on triples, $\mathrm Q$ on $4$-sets, $\mathrm F$ on $5$-sets. Upper bound: for a set $W$ let $(x,y,z)$ be the numbers of edges
inside $W$, between $W$ and the rest, and inside the rest. Gates: $[52y+2z\le57]$ on vertices ($9$),
$[44x+40y+2z\le43]$ on pairs ($36$), $[26x+28y+2z\le31]$ on triples ($84$), $[20x+18y+2z\le21]$ on $4$-sets
($126$), $[12x+8y+2z\le13]$ on $5$-sets ($126$), and $[m\ge4]$; output $1$ iff
$258\#\mathrm V-260\#\mathrm P+264\#\mathrm T-272\#\mathrm Q+288\#\mathrm F+h(m)>0$ with $h=-3653$ for $m\le3$ and
$-257$ for $m\ge4$. Checked by direct evaluation on one labeled copy of each of the $274{,}668$ isomorphism classes of $9$-vertex
graphs (complete, as for $n=8$); the least $|$top sum$|$ is $1$.
Lower bound, on the $108$ isomorphism classes with at most $6$ edges, counting the gates that are not edge-count
gates. The types of index at most $400$ have indices $9$, $36$, $72$, $84$, $126$, $252$, $280$, $315$ and $378$. The
relaxations (one $126$ orbit real, pools $9,36,72,84$), (pools $504,280,315$, where $504$ is the type of three
labeled vertices, whose pool contains those of the types $9,36,72,84,252$), (one real $378$ orbit), and, on the
$63$ classes with $6$ edges, (two real $126$ orbits, pools $9,36,72$), (real $126,126,84$, pool $9$), (real
$126,126,126$, pool $9$), (real $252,126$) and (real $126,126,84,36$) together cover every multiset of orbits of total
index at most $400$ except $(9,36,84,126,126)$, of total $381$, and six multisets, each of total at least $387$; each relaxation is infeasible,
by exact certificates organized as a branch-and-bound tree over the halfspaces of its real orbits. Hence every
circuit has at least $381$ gates that are not edge-count gates.

\section{Proof of the upper bound}\label{app:upper}

\paragraph{The gates.} For a $q$-set $W$ let $\alpha$, $\beta$, $\gamma$ be the numbers of edges inside $W$, between
$W$ and $V\setminus W$, and inside $V\setminus W$. For $s_a,s_b\in\{-1,0,1,2\}$ and $M=\binom n2+9$ the gate
\[
R_W(s_a,s_b)=[\,M\alpha+(M+s_a-s_b)\beta+\gamma\le M+s_a\,]
\]
fires exactly when $\alpha=\beta=0$, or $(\alpha,\beta)=(1,0)$ and $\gamma\le s_a$, or $(\alpha,\beta)=(0,1)$ and
$\gamma\le s_b$: for $\alpha+\beta\ge2$ the left side is at least $2(M-3)>M+2$. With $m=\alpha+\beta+\gamma$, the
two clauses read ``exactly one edge touches $W$, it lies inside $W$ (or crosses), and $m-1\le s_a$ (or $s_b$)''.
Summed over the $q$-sets $W$ this gives~\eqref{eq:Rsum}: the sets with no edge touching them are the $q$-sets of
isolated vertices; a set touched only by an edge inside it consists of a component $K_2$ and $q-2$ isolated
vertices; a set touched only by one crossing edge consists of a vertex of degree $1$ and $q-1$ isolated vertices.

\paragraph{Reduction to seven graphs.} Use one orbit of $R_W(s_a(q),s_b(q))$ on each level $q=1,\dots,n-4$, top
weights $\beta_q$, a top constant $\beta_0$ and a function $h(m)$ with $h(m)=0$ for $m\ge4$; such an $h$ is a
combination of the four gates $[m\ge j]$, $j=1,\dots,4$, and a constant. Put $P(I)=\beta_0+\sum_{q=1}^{n-4}\beta_q\binom Iq$,
a polynomial of degree at most $n-4$, and let the output be $[L>0]$. By Pascal's rule
$\sum_q\beta_q\binom I{q-1}=\Delta P(I)$ and $\sum_q\beta_q\binom I{q-2}=\Delta^2P(I)$, where $\Delta P(I)=P(I+1)-P(I)$,
when the clause is active on every level. Every $s\le2$, so the clauses are off when $m\ge4$; a graph with at least
$4$ edges has at least $4$ non-isolated vertices, and each $I\in\{0,\dots,n-4\}$ occurs with $m\ge4$. So the circuit
computes $\pISO_n$ if (a) $(-1)^{I+1}P(I)>0$ for $I=0,\dots,n-4$, and (b) the graphs with at most $3$ edges are right. Up to isolated
vertices these are: $m=0$, the empty graph; $m=1$, $K_2$; $m=2$, $P_3$ and $2K_2$; $m=3$, $K_3$, $P_4$, $K_{1,3}$,
$P_3+K_2$ and $3K_2$. For $m=0,1$ one value of $h$ each is free. Write $P(t)=(-1)^{t+1}u_t$ with $u_t>0$ for
$0\le t\le n-4$; then $\beta_q=\Delta^qP(0)=(-1)^{q+1}\sum_{t\le q}\binom qtu_t$, and since $\Delta^{n-3}P=0$,
$P(n-3)=(-1)^{n-3}\sum_{t\le n-4}\binom{n-3}tu_t$, whose sign is the wrong one for $I=n-3$.

\paragraph{The construction for $n\ge45$.} Let $p$ be the least integer with $p\ge2\log_2n$ and $n+p$ even. Take
$s_b(q)=2$ for every $q$, $s_a(q)=1$ for $q\ne p$ and $s_a(p)=2$, and $u_t=1$ for $t\le p$, $u_t=\varepsilon$ for
$p<t\le n-5$, $u_{n-4}=b$. Put $X=2^p\binom{n-6}{p-2}$, $X'=2^p\binom{n-5}{p-2}$, $S=\sum_{t\le p}\binom{n-3}t$ and
$\sigma=(-1)^n$, the sign required at $I=n-3$.
\begin{steps}
\item\label{U:1} $p\le(n-3)/3$ and $3X>S$.
  \pf $p\le2\log_2n+2\le(n-3)/3$ because $n-6\log_2n\ge9$ for $n\ge45$. For $t<p$,
  $\binom{n-3}{t+1}/\binom{n-3}t=(n-3-t)/(t+1)\ge2$, so $S<2\binom{n-3}p$. And
  $\binom{n-3}p/\binom{n-6}{p-2}=\frac{(n-3)(n-4)(n-5)}{p(p-1)(n-3-p)}\le\frac{3(n-4)(n-5)}{2p(p-1)}<\frac{3n^2}{2p(p-1)}$, so
  $S<3n^2\binom{n-6}{p-2}/(p(p-1))\le3X$, as $2^p\ge n^2$.
\item\label{U:2} At $\varepsilon=0$: $P(n-5)=P(n-6)=0$, $\sigma P(n-4)=-b$, $\sigma P(n-3)=-a$ with $a=S+(n-3)b$,
  and $\sigma\beta_p=-2^p$.
  \pf $p\le n-7$ by step~\ref{U:1}; the formulas of the reduction; $n+p$ even.
\item\label{U:3} $m=2$: a value $h(2)$ is right on $P_3$ ($I=n-3$, no $K_2$, two leaves) and on $2K_2$ ($I=n-4$, two
  $K_2$, four leaves) if and only if $a>b$.
  \pf Both clauses are active on every level at $m=2$. By the identities, the top sums are
  $h+2P(n-2)-P(n-3)$ and $h+2P(n-2)-P(n-4)$, which need $\sigma(h+2P(n-2))>\sigma P(n-3)=-a$ and
  $\sigma(h+2P(n-2))<\sigma P(n-4)=-b$.
\item\label{U:4} $m=3$: with $H=\sigma h(3)$, the five graphs are right if and only if $H>a$ ($K_3$), $H<2a-b$
  ($P_4$), $H<3a-2b$ ($K_{1,3}$), $H>X'+4b$ ($P_3+K_2$) and $H<3X$ ($3K_2$).
  \pf At $m=3$ the leaf clause is active on every level and the $K_2$ clause only on level $p$. The top sums are
  $P(n-3)$, $2P(n-3)-P(n-4)$, $3P(n-3)-2P(n-4)$, $P(n-5)+4\Delta P(n-5)+\beta_p\binom{n-5}{p-2}$ and
  $P(n-6)+6\Delta P(n-6)+3\beta_p\binom{n-6}{p-2}$, plus $h(3)$; insert step~\ref{U:2}. The first and fourth graph
  have $I\equiv n-3$, the others $I\equiv n-4\pmod2$.
\item\label{U:5} With $b=(3X-S)/(2(n-3))>0$ all these conditions hold at $\varepsilon=0$.
  \pf $a=(3X+S)/2$, so $b<a<3X$. With $r=X'/X=\frac{n-5}{n-3-p}<\frac32$ (step~\ref{U:1}):
  $X'+4b<\frac32X+\frac{6X}{n-3}<3X$, since $4b<\frac{6X}{n-3}$. The condition $X'+4b<2a-b=2S+(2n-7)b$ reads
  $X'<2S+(2n-11)b$, and $2S+(2n-11)b\ge3X\frac{2n-11}{2n-6}>\frac32X>X'$. Finally $3a-2b>2a-b$ as $a>b$.
\item\label{U:6} For every sufficiently small $\varepsilon>0$ (depending on $n$) the circuit computes $\pISO_n$.
  \pf (a) holds because every $u_t>0$. The quantities in steps~\ref{U:3}--\ref{U:5} are affine in
  $\varepsilon$ and the inequalities are strict, so they survive.
\qedstep \pf Step~\ref{U:1} shows that the $p$ chosen above satisfies the hypotheses used in
  steps~\ref{U:2}--\ref{U:5}, and step~\ref{U:6} gives the circuit.
\end{steps}
The circuit has $\sum_{q=1}^{n-4}\binom nq$ set gates and at most $4$ edge-count gates.

\paragraph{$10\le n\le44$.} For $11\le n\le44$ the circuit is the one of the construction above, with
$\varepsilon=10^{-9}$, at most four edge-count gates, and $p=3$ at $n=11$, $p=5$ for odd $13\le n\le41$, $p=7$ at
$n=43$, $p=4$ for even $12\le n\le22$ and $p=6$ for even $24\le n\le44$ (so $n+p$ is even). For each such $n$, exact
rational arithmetic gives an open interval of values $b>0$ on which conditions (a) and (b) of the reduction hold;
condition (b) is checked by evaluating every gate from its definition on the seven graphs. At $n=10$ the levels
$1,\dots,6$ use $(s_a,s_b)=(-1,-1),(-1,-1),(-1,-1),(2,2),(-1,2),(1,2)$ and
$u=(10^{-9},10^{-9},10^{-9},\frac{46}{45},1,1,1)$, with four edge-count gates, and pass the same exact check. For
$45\le n\le200$ the same exact check, with $\varepsilon=4^{-n}$ and the parameters of the construction, confirms
steps~\ref{U:2}--\ref{U:6}.

\section{Proofs for the order \texorpdfstring{$2^n$}{2 to the power n}}\label{app:order}

\begin{proof}[Proof of Lemma~\ref{lem:Zcube}]
\begin{steps}
\item\label{Zc:1} \emph{Edge form.} For $U\subseteq V(G)$, $x^{|U|}y^{D_G(U)}w^{e_G(U)}=x^{|U|}\prod_{uv\in E(G)}\varphi([u\in U],[v\in U])$ with
  $\varphi(0,0)=1$, $\varphi(1,0)=\varphi(0,1)=y$ and $\varphi(1,1)=y^2w$: an edge with one end in $U$ adds $1$ to $D_G(U)$, an edge
  with both ends in $U$ adds $2$ to $D_G(U)$ and $1$ to $e_G(U)$. For $i,j\in\{0,1\}$,
  $\varphi(i,j)=1-ai-aj+\beta ij$ (as $1-a=y$ and $1-2a+\beta=1-a-c=y^2w$).
\item\label{Zc:2} \emph{One vertex set.} Realize every $G_S$ on one vertex set: $R$, two \emph{slots} $t^1,t^2$ for each $t\in T$,
  and a set $Z_0$ of $I_0-|T|$ further vertices. In $G_S$, if $t\notin S$ the slot $t^1$ carries both edges $f^1_t,f^2_t$ and
  $t^2$ is isolated; if $t\in S$, $t^1$ carries $f^1_t$ and $t^2$ carries $f^2_t$. This is
  $\mathrm{Split}_S(H)\sqcup(I_0-|S|)K_1$, and the vertices of $Z_0$ are isolated in every $G_S$.
\item\label{Zc:3} Fix $U$ and $t\in T$, and put $u^1=[t^1\in U]$, $u^2=[t^2\in U]$, $s_t=[t\in S]$. The $t$-end of $f^1_t$ lies in
  $U$ if and only if $u^1=1$, whatever $s_t$ is; the $t$-end of $f^2_t$ lies in $U$ if and only if $u^1=1$ (when $s_t=0$) or
  $u^2=1$ (when $s_t=1$). Nothing else in the weight of $U$ depends on $s_t$.
\item\label{Zc:4} If $u^1=u^2$, the weight of $U$ does not depend on $s_t$, and $\sum_{s_t\in\{0,1\}}(-1)^{s_t}$ removes it.
  So only the sets $U$ that contain exactly one slot of every $t\in T$ survive the alternating sum; each contributes the
  factor $x^{|T|}$ from its slots.
\item\label{Zc:5} For such $U$ ($u^2=1-u^1$), the product $\prod\varphi$ is affine in the indicator of each edge end. So the
  alternating sum over $s_t$ is the value with the $f^2_t$-end at $u^1$ minus the value with it at $1-u^1$, that is
  $(2u^1-1)\,\partial_{(f^2_t,t)}$ of the product, where $\partial$ of an affine function of an indicator is its value at
  $1$ minus its value at $0$. The $f^1_t$-end still has the indicator $u^1$, and
  $\sum_{u^1\in\{0,1\}}(2u^1-1)g(u^1)=\partial_{(f^1_t,t)}g$. So the sum over $s_t$ and over the two admissible slot choices at
  $t$ is $\partial_{(f^1_t,t)}\partial_{(f^2_t,t)}$ applied to the product.
\item\label{Zc:6} Doing this for every $t\in T$ differentiates every edge end at a vertex of $T$ exactly once, since every
  $t\in T$ has exactly two edges. By step~\ref{Zc:1}, an edge inside $T$ gives $\partial_i\partial_j\varphi=\beta$; an edge $tu$
  with $u\in R$ gives $\partial_i\varphi(i,j)=-a+\beta j$, which is $-a$ if $u\notin U$ and $-c$ if $u\in U$; there are no edges
  inside $R$. Summing over $U\cap R$ and over $U\cap Z_0$ gives
  $(-1)^{e(T,R)}x^{|T|}\beta^{e(T,T)}(1+x)^{|Z_0|}\prod_{u\in R}(a^{\tau_u}+x\,c^{\tau_u})$, where $e(T,R)$ is the number of
  edges between $T$ and $R$, and $|Z_0|=I_0-|T|$. As every vertex of $T$ has degree $2$, $e(T,R)=2|T|-2e(T,T)$ is even.
\qedstep \pf Steps~\ref{Zc:4}--\ref{Zc:6} evaluate $\sum_S(-1)^{|S|}\Psi_{G_S}$ term by term.
\end{steps}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hub}]
\begin{steps}
\item\label{hub:1} \emph{Counts.} $H_J$ has $1+T+|J|$ vertices, none isolated. It is a simple graph: a cycle through $h$ has
  $r_i+1\ge3$ vertices, and two sites meet only in $h$. Site $i$ has $r_i+1$ edges, so $m(H_J)=\sum_i(r_i+1)=T+k=3k+t$. Every
  path vertex has degree $2$, and $I_0=T+k-|J|\ge T=|T_J|$. By Lemma~\ref{lem:Sgen}, $G_{J,S}$ has
  $1+T+|J|+I_0=2T+k+1=n$ vertices, $3k+t$ edges and $I_0-|S|=(k-|J|)+(T-|S|)$ isolated vertices.
\item\label{hub:2} \emph{(a).} By step~\ref{hub:1} the coefficient $(-1)^{k-|J|+|S|}$ of $\delta_{G_{J,S}}$ equals
  $(-1)^{T+I(G_{J,S})}$. As $I$ is an isomorphism invariant, all terms at one isomorphism class have the same sign, so they
  do not cancel and $(-1)^{T+I(G)}\sigma_{k,t}(G)\ge0$; and $\sigma_{k,t}\ne0$. For each $J$,
  $\sum_{S\subseteq T_J}(-1)^{|S|}=0$ since $T\ge2$, so the total mass is $0$.
\item\label{hub:3} \emph{(b).} For each $J$, Lemma~\ref{lem:Sgen} with $H_J$ and $T_J$ gives
  $\sum_{S\subseteq T_J}(-1)^{|S|}p_c(G_{J,S})=0$ for every $c\le T-1$; multiply by $(-1)^{k-|J|}$ and sum over $J$. By (a),
  $(-1)^{T+1}\sigma_{k,t}$ is positive exactly on graphs with $I$ odd and negative exactly on graphs with $I$ even, with
  equal nonzero masses, and all its graphs lie in the slice $3k+t$.
\item\label{hub:4} \emph{(c).} Lemma~\ref{lem:Zcube} applies to $(H_J,T_J)$: $R=\{h\}\cup\{\ell_i:i\in J\}$ has no edge inside
  it, since every path has a path vertex. With $j=|J|$: $\tau_h=j+2(k-j)=2k-j$, $\tau_{\ell_i}=1$,
  $e(T,T)=\sum_i(r_i-1)=T-k$ and $I_0-T=k-j$, so
  \[
  \sum_{S\subseteq T_J}(-1)^{|S|}\Psi_{G_{J,S}}=x^T\beta^{T-k}(1+x)^{k-j}(a+xc)^j\bigl(a^{2k-j}+x\,c^{2k-j}\bigr).
  \]
  Multiply by $(-1)^{k-j}$ and sum over $J$, that is, over $j$ with weight $\binom kj$. With $a^{2k-j}=a^k\,a^{k-j}$ and
  $c^{2k-j}=c^k\,c^{k-j}$,
  \[
  \sum_j\binom kj(a+xc)^j\bigl(-(1+x)a\bigr)^{k-j}a^k=a^k(a+xc-a-xa)^k=a^k(-x\beta)^k,
  \]
  \[
  \sum_j\binom kj(a+xc)^j\bigl(-(1+x)c\bigr)^{k-j}x\,c^k=x\,c^k(a+xc-c-xc)^k=x\,c^k\beta^k.
  \]
  So $\hat\Psi_{\sigma_{k,t}}=x^T\beta^{T-k}\beta^k\bigl((-x)^ka^k+x\,c^k\bigr)=x^{T+1}\beta^Tc^k+(-1)^kx^{T+k}\beta^Ta^k$. Since $a$, $c$
  and $\beta$ do not involve $x$, only the powers $x^{T+1}$ and $x^{T+k}$ occur, and $(T+1)+(T+k)=n$; for $k=1$ the two terms
  combine to $-x^{T+1}\beta^{T+1}\ne0$. Lemma~\ref{lem:Zlevel}(b) gives the zero levels.
\qedstep \pf Steps~\ref{hub:1}--\ref{hub:4}.
\end{steps}
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:F}]
Write $f$ for $f(\tau)$ and use three facts.
\begin{steps}
\item\label{F:W} \emph{Claim W.} For $s\ge2$, $\mu\ge2$ and $N=s\mu$, $(s!)^\mu\mu!\le2\lfloor N/2\rfloor!\lceil N/2\rceil!$.
  \pf At $\mu=2$ both sides are $2(s!)^2$. From $\mu$ to $\mu+1$ the left side is multiplied by $s!(\mu+1)$. Going from $N$ to
  $N+1$ multiplies $\lfloor N/2\rfloor!\lceil N/2\rceil!$ by $\lceil(N+1)/2\rceil$, so going from $N$ to $N+s$ multiplies the right
  side by $\prod_{i=1}^s\lceil(N+i)/2\rceil$. Here $\lceil(N+i)/2\rceil\ge(2s+i)/2\ge i$ for $2\le i\le s$, and
  $\lceil(N+1)/2\rceil\ge\lceil(2\mu+1)/2\rceil=\mu+1$; so the product is at least $(\mu+1)s!$.
\item\label{F:D} \emph{Claim D.} For $q\ge2$, $q!!\le2\lfloor q/2\rfloor!\lceil q/2\rceil!$.
  \pf For $q=2,3$: $2\le2$ and $3\le4$. From $q-2$ to $q$ the left side is multiplied by $q$ and the right side by
  $\lfloor q/2\rfloor\lceil q/2\rceil\ge q$ for $q\ge4$.
\item\label{F:P} \emph{Fact P.} Let $1\le lo\le h$ and $j\ge3$, and let $p_1,\dots,p_j$ be integers in $[lo,h]$ with sum $n$, where
  $r:=n-h-(j-2)\,lo$ satisfies $lo\le r\le h$. Then $\prod_ip_i!\le h!\,r!\,(lo!)^{j-2}$.
  \pf There are finitely many such tuples; take one with the largest product and, among those, the largest
  sum of the squares of the parts. If two parts $q\le p$ both lie strictly
  between $lo$ and $h$, replacing them by $p+1$ and $q-1$ does not decrease the product, since $p!\,q!\le(p+1)!\,(q-1)!$ when
  $q\le p+1$, and it increases the sum of the squares by $2(p-q+1)>0$; so the chosen tuple has at most one part strictly
  between $lo$ and $h$. If two parts equal $h$, the
  other $j-2\ge1$ parts sum to $n-2h\le1$, so $j=3$, $lo=1$, $n=2h+1$, the tuple is $(h,h,1)$ and $r=h$: the claimed shape. If
  no part equals $h$, all parts but at most one equal $lo$, and the remaining part is $n-(j-1)\,lo=r+h-lo\ge h$, so it equals
  $h$, a contradiction. So exactly one part equals $h$; the other $j-1$ parts are less than $h$, all but at most one equal
  $lo$, and their sum is $n-h$, so they are $r$ and $j-2$ copies of $lo$.
\qedstep \pf The three facts are proved.
\end{steps}
Group the parts of $\tau$ by size: a \emph{group} is the set of parts equal to one $s$; it is \emph{single} if it has one part
and \emph{multi} otherwise. Then $f$ is the product over the groups of $s!$ (single), $(s!)^{\mu_s}\mu_s!$ (multi, $s\ge2$) or
$\mu_1!!$ (multi, $s=1$).
\begin{steps}[resume]
\item\label{F:1} \emph{At least two groups.} A single group of size $s\le h$ contributes $s!$, one \emph{block} of size $s$. A
  multi group covers $N\le n-1$ points, and by Claims W and D it contributes at most $2$ times the product of two blocks of
  sizes $\lfloor N/2\rfloor$ and $\lceil N/2\rceil\le\lceil(n-1)/2\rceil=h$. Let $G_2$ be the number of multi groups and $j$ the
  number of blocks. Then $j\ge3$ (three single groups, or a multi group and one more group), $j\ge2G_2$, and $j$ is at most
  twice the number $d$ of distinct part sizes, where $d(d+1)/2\le n$; so $j<2\sqrt{2n}\le n/2-1$ for $n\ge40$. Fact P with
  $lo=1$ applies, as $r=n-h-j+2$ satisfies $3\le r\le n-h-1\le h$; so $f\le2^{G_2}h!\,(n-h-j+2)!$. If $G_2\le1$ this is at most
  $2h!\,(n-h-1)!$, as $j\ge3$. If $G_2\ge2$, then $(n-h-j+2)!=(n-h-1)!/\prod_{i=1}^{j-3}(n-h-i)$, a product of $j-3\ge2G_2-3$ factors,
  each at least $n-h-(j-3)\ge4$; and $2^{G_2}\le4^{2G_2-3}$, so $f\le h!\,(n-h-1)!$.
\item\label{F:2} \emph{One group.} Then all parts equal one $s$, and there are $n/s\ge3$ of them. If $s=1$, $f=n!!$: for even
  $n=2h$, $n!!=2^hh!\le2h!\,(h-1)!$, as $2^{h-1}\le(h-1)!$ for $h\ge5$; for odd $n=2h+1$, $n!!=(2h+1)!/(2^hh!)$, and
  $n!!\le2(h!)^2$ is $(2h+1)\binom{2h}h\le2^{h+1}h!$, which follows from $\binom{2h}h\le4^h$ and $(2h+1)2^{h-1}\le h!$
  (true for $h=7$, and the left side grows by a factor at most $3\le h+1$ from $h$ to $h+1$). If $s=2$, $n=2h$ and
  $f=2^hh!\le2h!\,(h-1)!$ as before. If $s\ge3$, with $\mu=n/s\ge3$, Claim W for $\mu-1\ge2$ gives
  $(s!)^\mu\mu!=s!\,\mu\,(s!)^{\mu-1}(\mu-1)!\le2\mu\,s!\,\lfloor(n-s)/2\rfloor!\,\lceil(n-s)/2\rceil!$, three blocks with sizes in
  $[3,h]$; Fact P with $lo=3$, $j=3$ and $r=n-h-3\in[3,h]$ bounds this by $12\mu\,h!\,(n-h-3)!$. As $\mu\le n/3$, this is at most
  $4n\,h!\,(n-h-1)!/((n-h-1)(n-h-2))\le2h!\,(n-h-1)!$, since $(n-h-1)(n-h-2)\ge(n/2-1)(n/2-2)\ge2n$ for $n\ge14$.
\qedstep \pf Steps~\ref{F:1} and~\ref{F:2} cover every $\tau$.
\end{steps}
For odd $n$, $f(h,h,1)=1!!\,(h!)^2\,2!=2h!\,(n-h-1)!$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:NS}]
Let $H=\Stab(a)$, let $C_1$ be a largest twin class, $\lambda_1=|C_1|$, $Q=V\setminus C_1$ and $q=|Q|=n-\lambda_1\ge n-M\ge5$.

\emph{Case $\lambda_1>n/2$.} $H$ permutes the twin classes (Lemma~\ref{lem:twin}(b)) and $C_1$ is the only class of its size, so
$H$ maps $C_1$ onto itself; $\Sym(C_1)\le H$, as the transpositions of twins fix $a$. Hence $H=\Sym(C_1)\times H_2$ with
$H_2=H\cap\Sym(Q)$. If $\Alt(Q)\le H_2$, then, as $\Alt(Q)$ is transitive on $Q$ and on the pairs inside $Q$ ($q\ge3$) and fixes
$C_1$ pointwise, $a$ is constant on the pairs inside $Q$ and $a(\{u,v\})=a(\{u',v\})$ for $u,u'\in Q$ and $v\in C_1$; then every
transposition of two vertices of $Q$ fixes $a$, so $Q$ lies in one twin class and $a$ has at most two classes, a contradiction.
A subgroup of $\Sym(Q)$ of index less than $q$ contains $\Alt(Q)$ when $q\ge5$ (the action on its cosets has a kernel of index
less than $q!$, a normal subgroup other than $1$). So $[\Sym(Q):H_2]\ge q$ and
$|\Orb(a)|=n!/(\lambda_1!\,|H_2|)=\binom nq[\Sym(Q):H_2]\ge q\binom nq$. As $n-M\le q<n/2$ and $q\mapsto q\binom nq$ is
nondecreasing for $q\le n/2$, $|\Orb(a)|\ge(n-M)\binom n{n-M}$.

\emph{Case $\lambda_1\le h=\lfloor n/2\rfloor$.} By Lemma~\ref{lem:ORB}, $|H|\le f(\tau)$, where $\tau$ is the multiset of the sizes of
the twin classes: at least three parts, all at most $h$, with sum $n$. By Lemma~\ref{lem:F},
$|\Orb(a)|\ge n!/(2h!\,(n-h-1)!)=(n-h)\binom nh/2=\lceil n/2\rceil\binom n{\lfloor n/2\rfloor}/2$.

The two cases cover every integer $\lambda_1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:order}]
$\ssym(\pISO_n)\ge\Lambda(n)$ is Theorem~\ref{thm:forced}(b). By the symmetry $\binom nL=\binom n{n-L}$,
\[
\sum_{L=0}^{\lfloor(n-1)/2\rfloor}\binom nL+[n\text{ even}]\,\tfrac12\binom n{n/2}=2^{n-1},
\]
so $\Lambda(n)\le A\le2^{n-1}$ for every $L_0$. Fix $\lambda>0$, let $j=\lceil\lambda\sqrt n\rceil$ and $L_0=\lfloor n/2\rfloor-j+1$, which is
admissible for all large $n$ (it needs $j\ge2$ for even $n$, and $j\le\lfloor n/2\rfloor-\lceil(2n+3)/5\rceil+1$).
\begin{steps}
\item\label{co:A} $2^{n-1}-A$ is the sum of $\binom nL$ over $L\le\lfloor n/2\rfloor-j\le n/2-j$. With $X$ binomial with parameters $n$ and
  $\frac12$, this sum is $2^n\Pr[X\le n/2-j]=2^{n-1}\Pr[|X-n/2|\ge j]\le2^{n-1}\,\frac{n/4}{j^2}\le\frac{2^{n-1}}{4\lambda^2}$ by symmetry
  and Chebyshev's inequality. So $A\ge2^{n-1}(1-1/(4\lambda^2))$.
\item\label{co:B} For $j\le n/8$, each factor of
  $\binom n{\lfloor n/2\rfloor-j}\big/\binom n{\lfloor n/2\rfloor}=\prod_{i=1}^j\frac{\lfloor n/2\rfloor-i+1}{\lceil n/2\rceil+i}$ is at least
  $1-4i/n\ge e^{-8i/n}$ (as $1-x\ge e^{-2x}$ for $0\le x\le\frac12$), so the ratio is at least $e^{-4j(j+1)/n}$. By
  Lemma~\ref{lem:central}, $\binom n{\lfloor n/2\rfloor}\ge2^n/\sqrt{2(n+1)}$. So
  $B\ge(\lfloor n/2\rfloor-j)\,e^{-4j(j+1)/n}\,2^n/\sqrt{2(n+1)}$; as $j(j+1)/n\to\lambda^2$, $B/2^{n-1}\to\infty$.
\item\label{co:C} $C\ge\lceil n/2\rceil\,2^n/(2\sqrt{2(n+1)})\ge2^{n-1}$ for $n\ge9$, as $\lceil n/2\rceil\ge\sqrt{2(n+1)}$ there.
\qedstep \pf Steps~\ref{co:A}--\ref{co:C} bound $A$, $B$ and $C$ from below.
\end{steps}
So $\Lambda(n)\ge\min(A,B,C)\ge2^{n-1}(1-1/(4\lambda^2))$ for all large $n$; as $\lambda$ is arbitrary and $\Lambda(n)\le2^{n-1}$,
$\Lambda(n)/2^{n-1}\to1$, and $\liminf\ssym(\pISO_n)/2^{n-1}\ge1$. With Theorem~\ref{thm:upper}, $\ssym(\pISO_n)=\Theta(2^n)$; with
$\binom n{\lfloor n/2\rfloor}\ge2^n/\sqrt{2(n+1)}$ and Stirling's formula $\binom n{\lfloor n/2\rfloor}\sim2^n\sqrt{2/(\pi n)}$,
$\ssym(\pISO_n)/\binom n{\lfloor n/2\rfloor}=\Theta(\sqrt n)$. The two numerical bounds for $40\le n\le2000$ are an exact integer and
rational computation of $\Lambda(n)$ over every admissible $L_0$ (Appendix~\ref{app:data}).
\end{proof}

\section{Data}\label{app:data}

All certificates are exact (integers or rationals), and each is accompanied by a checking program written
separately from the program that found it. The data are:
\begin{itemize}[leftmargin=1.5em,itemsep=0pt]
\item the measures $\sigma_9$, $\sigma_{10}$, $\sigma_{11}$, $\eta_{11}$, $\eta_{13}$, $\zeta_{12},\dots,\zeta_{15}$
  of Appendix~\ref{app:forced}, as graphs in graph6 form with rational weights; the checker recomputes $p_c$ and
  every $\mathcal L_q$ and tests the stated zero levels;
\item the numerical conditions of the orbit lemmas of Appendix~\ref{app:orbit} for every $n\le401$, recomputed in
  exact integers;
\item the subgroup lists of $S_n$ for $n=6,\dots,9$, $11$, $13$, $15$ (GAP);
\item the rays and cap certificates of Appendix~\ref{app:comp2}, in the format described there, with a checker
  that recomputes the caps;
\item the circuits and lower-bound certificates of Appendix~\ref{app:small} for $n=5,\dots,9$, with a checker that
  evaluates each circuit on one labeled graph of every isomorphism class and re-checks each ray and each
  certificate tree; for $n=8$ the data hold all four stages of the staged exclusion of $162$ gates;
\item the exact checks of the construction of Appendix~\ref{app:upper} for $10\le n\le200$.
\end{itemize}
They are deposited in version~1.2 of the archive~\cite{Code26} (its Lean files formalize results of~\cite{P1}, among them, for $n\ge10$,
the orbit bound of~\cite[Corollary~6.4]{P1} used in Lemma~\ref{lem:O}; no theorem of this note is formalized), whose file \texttt{README\_isolated\_vertices.md}
lists each file, the statement it supports and the command that checks it; the checking programs are in the folder
\texttt{isolated\_vertices/}, the data in \texttt{data/isolated\_vertices/}, and the driver, the Python program
\texttt{verify\_isolated\_vertices} in the top folder, runs them. Table~\ref{tab:sha} gives digests of the
certificate files of Appendix~\ref{app:small} (the lower bounds for $n=7$ and $n=9$ rest on them, and for $n=8$ the staged exclusion of $162$ gates) and of the programs that
check them; the driver's items \texttt{circuits}, \texttt{small567}, \texttt{small8} and \texttt{small9} re-check
these certificates.

The two numerical bounds of Corollary~\ref{cor:order} for $40\le n\le2000$ rest on the Python program in the folder
\texttt{anc/computations} of the source package of version~2 of this note (also in its Zenodo copy), whose file
\texttt{README.md} lists its commands and whose output is stored beside it. It computes $\Lambda(n)$ in exact integer and
rational arithmetic over every admissible $L_0$. With the arguments \texttt{scan 40 2000} it prints the least values of
$\Lambda(n)/2^{n-1}$ and of $\Lambda(n)/\binom n{\lfloor n/2\rfloor}$ over the range, and of the ratios of $\Lambda(n)$ to
the bounds of Theorems~\ref{thm:main} and~\ref{thm:2mid}, each rounded down; with \texttt{table} and a list of $n$ it
prints the values of Section~\ref{sec:order}; with \texttt{shapes} and one $n$ it tests Lemma~\ref{lem:F} on every
multiset. It uses the standard library of Python~3 only.

\begin{table}[ht]
\centering\scriptsize
\begin{tabular}{@{}lrl@{}}
folder or file & files & SHA-256 digest\\\hline
\texttt{data/isolated\_vertices/circuits/} & 1 & \texttt{e85925c5f869c7372fe5e0a6deaaf8e1c7d4541330c34f66ef2fceb6492bdd11}\\
\texttt{data/isolated\_vertices/small567/} & 3 & \texttt{29a736b6d21074e782cf7530441526e0bfe1c0f0bca08024a8485f42c9a02426}\\
\texttt{data/isolated\_vertices/small8/} & 13 & \texttt{3e0eb244a3495d441f4623cbb77830d0bd1f4c51981a707852c2c0935975cba8}\\
\texttt{data/isolated\_vertices/small9/} & 20 & \texttt{eb9ee7380cff320a9e31f42185d5e828e99126719bc08b70c17845ba01144e91}\\
\texttt{isolated\_vertices/\char`\*.py} & 15 & \texttt{5a3565c89ed0e8208b6bcd3a53312a629d407758ed549cec63de9d9bb83d576b}\\
driver & 1 & \texttt{3de7abc6037e47d774fbaf8b2925cb4e8ceb60fbb6f8c1935efb5663767917b1}\\
\end{tabular}
\caption{Digests of the certificate files of Appendix~\ref{app:small}, of the $15$ programs in \texttt{isolated\_vertices/} (the checkers and their helpers) and of the driver, in version~1.2 of the archive~\cite{Code26}. For a folder, the digest is the SHA-256 of the output of \texttt{LC\_ALL=C sha256sum *} (for the programs, \texttt{sha256sum *.py}) run inside it; for the driver it is the SHA-256 of the file.}\label{tab:sha}
\end{table}

\section*{Status}

This is version~2 (December 2026) of a record on the preprint server Hexagon (hexagonmath.org), whose identifier is
hexagon:2612.05222. Version~1, hexagon:2612.05222v1, was posted on 21 December 2026. Each version also has a copy on
Zenodo. Version~2 adds Theorem~\ref{thm:order} (Section~\ref{sec:order} and Appendix~\ref{app:order}) with the program
behind its numerical constant (Appendix~\ref{app:data}), a justification in Section~\ref{sec:relax} of the step that
replaces a gate by its complement, and a cross-reference in the proof of Lemma~\ref{lem:B4odd}; the other statements and
proofs are those of version~1. The computer-assisted parts are exact computations, each re-checked by a separately
written program (Appendix~\ref{app:data}); no machine-checked formal proof accompanies this version (the Lean files of~\cite{Code26} formalize results
of~\cite{P1}; no theorem of this note is formalized, Appendix~\ref{app:data}). Corrections are
posted as new versions of this Hexagon record.

\section*{Use of AI tools}

AI systems are not authors. The author directed the work and is responsible for this note. Anthropic's Claude models,
through Claude Code, produced the results, proofs, computations and text: Claude Opus 5.5 found and proved
Theorems~\ref{thm:main}, \ref{thm:2mid}, \ref{thm:upper} and~\ref{thm:small}, wrote the programs and the text, and
Claude Fable 5.2 found and proved Theorem~\ref{thm:order}; separate Claude Opus 5.5 and Claude Sonnet 5.5 instances
re-derived the proofs and re-checked the computations with their own programs. An OpenAI model, through Codex, checked
the version~1 draft and the proof of Theorem~\ref{thm:order}; the confirmed items were repaired. It also computed $44$ of
the archived $n=7$ certificate vectors. Google's Gemini read version~1; the two clarifications of version~2 come from that
read. These checks are not peer review.

\end{document}